\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Cycles of Luce Permutations Along a Temperature Path},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem*{remarkun}{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PD}{\mathrm{PD}(1)}
\newcommand{\GEM}{\mathrm{GEM}(1)}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\eps}{\varepsilon}

\title[Cycles of Luce permutations along a temperature path]{Cycles of Luce Permutations\\ Along a Temperature Path}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status. The paper's page, with an interactive explainer and a reading edition that sets each numbered result beside its Lean statement, is at \href{https://learnedresponselabs.github.io/papers/luce_cycles_temperature_path.html}{\mbox{\nolinkurl{https://learnedresponselabs.github.io/papers/luce_cycles_temperature_path.html}}}.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
A Luce (Plackett--Luce) random permutation ranks independent exponential
clocks $T_i\sim\Exp(\theta_i)$ and sends each label to its finishing
position. For the rates $\theta_i=e^{\pm\beta i/n}$ and every sequence
$\beta_n>0$, the ranked cycle lengths divided by $n$ converge to
Poisson--Dirichlet$(1)$ exactly when $\beta_n=o(\sqrt n)$. This answers the
growth-regime part of a question of C.~D.~Long.
In the critical window $\beta\sim\varkappa\sqrt n$, macroscopic cycles persist with
positive probability, and for every $\varkappa>0$ the expected sum of the squared
normalised cycle lengths stays strictly below its Poisson--Dirichlet value
$1/2$. There is no dust there: the expected fraction of labels in cycles of
length at most $\eps n$ is at most $C_\varkappa\eps^a$ for all large $n$, for both
signs. The rates
$\theta_i=e^{\beta i/n}$ put the fast labels last (the labels with large
index have the largest rates and tend to finish first), and
$\theta_i=e^{-\beta i/n}$ put them first; the inverse temperature $\beta$ is
the Luce counterpart of the Mallows parameter $q=e^{-\beta/n}$. Write
$d=\beta/n$, with $d\in(0,1]$ unless stated otherwise. For both
arrangements, the expected length of the
cycle through any label $s$ is of order $\min(d^{-2},n)$, with absolute
constants, uniformly in $s$, $n$ and $d$. When $nd^2\to0$, the normalised length of the cycle through any
specified label also converges to the uniform law on $[0,1]$; when
$nd^2\to\infty$, the largest cycle is $o(n)$ in probability. With the fast labels last and $d$
fixed, the expected number of points in odd cycles stays bounded, and along
odd and along even $n$ the number of odd cycles and the number of points in
them converge jointly in total variation, exponentially fast in $n$, to
two laws with disjoint supports; the rate is uniform in $d\le1$ on the scale
$nd^2$, up to a logarithm. These are
the Luce analogues of Gladkich and Peled's theorems for Mallows permutations.
For $d\ge1$ the largest cycle has length $O(\log n)$ in probability, uniformly in
$d$, and complete freezing occurs at $\beta=n\log n$, with a Gumbel
profile. A companion paper treats a conditional formula and numerical evidence for
the critical window, and a companion note two other scales of the same path,
total variation to uniform at $\beta\sim n^{-1/2}$ and local excedances at
$\beta\sim n$.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The model and the temperature path}\label{ss:model}
Let $\theta_1,\dots,\theta_n>0$ and let $T_1,\dots,T_n$ be independent with
$T_i\sim\Exp(\theta_i)$. With probability one the clocks are distinct, and we
put
\[
\sigma(i)=1+\#\{j:T_j<T_i\},
\]
the finishing position of label $i$. The finishing order
$\pi=\sigma^{-1}$ has the Plackett--Luce law
\[
\Pr(\pi_1,\dots,\pi_n)=\prod_{k=1}^{n}\frac{\theta_{\pi_k}}{\sum_{j\ge k}\theta_{\pi_j}},
\]
which is why $\sigma$ is called a Luce permutation~\cite{Luce,Plackett}. Since $\sigma$ and
$\sigma^{-1}$ have the same cycles, all cycle statements below are
insensitive to this choice of convention; we use the item-to-position map
$\sigma$ throughout, as Long does~\cite{Long}.

Fix values $a(i)\in[0,1]$ and set $\theta_i=e^{\beta a(i)}$, with $\beta\ge0$
an inverse temperature. We consider the two monotone arrangements
\[
\text{fast labels last: } a(i)=i/n,\qquad
\text{fast labels first: } a(i)=1-i/n .
\]
At $\beta=0$ the permutation is uniform. As $\beta$ grows it freezes: to the
reversal $i\mapsto n+1-i$ when the fast labels come last, and to the identity
when they come first. With the exponential noise fixed, the log-rates move on
a straight line in $\beta$, so each pair of labels swaps its order at most
once along the path. We call this one-parameter family the \emph{temperature
path}. Figure~\ref{fig:path} (top) shows one sample of it, with the fast
labels first, at four values of $\beta$, and Figure~\ref{fig:snapshots} the
same noise with the fast labels last. Figure~\ref{fig:gallery} follows one
small sample through every swap.

With $a(i)=i/n$ the weights are geometric, $\theta_i=q^{-i}$ with
$q=e^{-\beta/n}$, which is the scaling $n(1-q)\approx\beta$ of a Mallows
permutation~\cite{Mallows} with parameter $q$. The two laws are different (already for
$n=3$), but the analogy guides everything below. Throughout we write
\[
d=\beta/n,\qquad w=1/d .
\]
The parameter $w$ sets the scale of pairwise comparisons. For two labels $h$
apart, the probability of reversing their frozen order is $1/(1+e^{dh})$,
which is $1/(1+e)$ when $h=w$. A fixed number of labels of diameter $o(w)$
therefore have asymptotically uniform relative order, and each specified pair
with $h/w\to\infty$ keeps its frozen order with probability tending to one.
This does not hold for all such pairs at once: for fixed $d$, about $n/2$
disjoint pairs at separation $\lfloor(\log n)/(2d)\rfloor$ reverse
independently, each with probability of order $n^{-1/2}$, so with probability
tending to one some of them reverse.

The central result is an exact Poisson--Dirichlet criterion. Let
$L_1\ge L_2\ge\cdots$ be the cycle lengths of $\sigma$, and $\PD$ the
Poisson--Dirichlet law with parameter one, the limit law of the ranked
normalised cycle lengths of a uniform random permutation. For either
arrangement and every sequence $\beta_n>0$,
\[
(L_j/n)_{j\ge1}\Rightarrow\PD
\quad\Longleftrightarrow\quad
\beta_n=o(\sqrt n),\ \text{that is},\ nd_n^2\to0
\]
(Corollary~\ref{cor:pd-regime}). At the threshold, when
$\beta_n\sim\varkappa\sqrt n$, macroscopic cycles persist with probability
bounded below but no subsequential limit is $\PD$; above it, when
$\beta_n/\sqrt n\to\infty$, the largest cycle is $o(n)$ in probability.

\subsection{Four scales on one path}
Four useful regimes occur at different scales of $\beta$ (Figure~\ref{fig:path}).%
\footnote{An interactive explainer of the temperature path, showing the
permutation, its cycles and the curves of Figure~\ref{fig:path} as $\beta$
moves, is at
\url{https://learnedresponselabs.github.io/explainers/luce-temperature-path/index.html}.}
The total-variation and excedance profiles are treated in the companion
note~\cite{TVExc}; the critical cycle-window profile remains conjectural.
These regimes are not all first departures from uniform behaviour: the
excedance fraction already changes when $\beta$ is fixed and nonzero.
\begin{itemize}[leftmargin=2em]
\item \emph{Total variation to uniform, $\beta\sim n^{-1/2}$.} The
companion note~\cite[Theorem~2.1]{TVExc} gives the profile $2\Phi(\beta\sqrt n/(4\sqrt3))-1$. It follows from local
asymptotic normality: the log-likelihood ratio against the uniform law is
asymptotically Gaussian. The same function appears in Bayer and Diaconis's
riffle-shuffle cutoff~\cite[Theorem~2]{BD}, as an analogy rather than a structural
link.
\item \emph{Permuton, $\beta\sim1$.} For fixed $\beta$ the permuton limit is
non-uniform with an explicit density (Borga, Chatterjee and
Diaconis~\cite[Theorem~2.1 and Proposition~2.2]{BCD}).
\item \emph{Cycles, $\beta\sim\sqrt n$.} This is the main subject of the
paper.
\item \emph{Fast-first local excedances near freezing, $\beta\sim n$.}
The companion note gives the limit profile in $d=\beta/n$.
\end{itemize}
Beyond these, local near-freezing at $\beta\sim n$ is followed by complete
freezing at $\beta=n\log n$, a fifth scale: at $\beta=n(\log n+x)$ the
probability that the permutation is frozen tends to $\exp(-e^{-x})$
(Proposition~\ref{prop:frozen}(d)).

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/path_scales.pdf}
\caption{Four scales along one temperature path, fast labels first, $n=4000$.
Top: one sample, with the exponential noise held fixed, at
$\beta=n^{-1/2},1,\sqrt n,n$; each dot is a point $(i,\sigma(i))$, the
largest cycle is orange and its normalised length is printed below each
panel. Bottom, on a logarithmic $\beta$ axis: Monte Carlo means over $400$
permutations at each of $56$ values of $\beta$ of $L_1/n$, of the number of
cycles divided by $n$, and of the excedance fraction; and total variation to
uniform at $n=4000$, estimated from $2400$ exact likelihood ratios at each
value (dots). The smooth purple curve is the asymptotic profile
$2\Phi(\beta\sqrt n/(4\sqrt3))-1$ of the companion note~\cite{TVExc}, a limit
as $\beta\sqrt n$ converges, drawn as a reference, not the finite-$n$
distance. The dashed blue curve is the fixed-$\beta$
excedance limit (shown for $\beta\le n/10$): the excedance fraction already
moves at $\beta\sim1$, where the permuton changes, and rises to the plateau
$\exp(-e^{-\gamma})$. The dash-dotted curve is the profile $f(\beta/n)$ of the companion
note, which describes the local near-freezing scale
$\beta\sim n$; complete freezing comes later, at $\beta=n\log n$ (about
$3.3\cdot10^4$ here). The dotted grey line at $0.624$ is $\E L_1/n$ under
$\PD$; the largest cycle leaves it at the scale $\sqrt n$. Total variation
makes its transition on the scale $n^{-1/2}$ and tends to one when
$\beta\sqrt n\to\infty$.}
\label{fig:path}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/gallery.pdf}
\caption{One frozen-noise path for $n=6$, fast labels first
($a(i)=1-i/n$), from a single sample of $E_1,\dots,E_6$. (A) The lines
$\log E_i-\beta a(i)$; $\sigma_\beta(i)$ is the rank of label $i$ among them,
and every crossing (marked) is a swap of two adjacent ranks, so the path
passes through a reduced gallery of the braid arrangement and ends at the
identity. (B) $H_2=\sum_j(L_j/n)^2$ along the same path: each swap merges two
cycles, raising $H_2$ by $2ab$ (orange circles), or splits one, lowering it
by $2ab$ (blue squares), where $an$ and $bn$ are the lengths of the two
cycles involved. The script that draws the figure checks both facts at every
crossing.}
\label{fig:gallery}
\end{figure}

\subsection{The Mallows theorem}
The direct antecedent of this paper is the work of Gladkich and
Peled~\cite[Theorems~1.1--1.2]{GP} on the cycle structure of Mallows permutations. They show
that the expected length of the cycle through any point is of order
$\min((1-q)^{-2},n)$, uniformly in the point, and that when $n(1-q)^2\to0$
the ranked cycle lengths are asymptotically $\PD$ and the cycle through a
given point has asymptotically uniform normalised length. Their proof exposes
the permutation along the diagonal, uses an exact independence of the Mallows
sampler and the symmetries of the Mallows law under inversion and reversal,
and finishes with a near-uniform matching of small open paths. For reversed
Mallows permutations ($q>1$), He, M\"uller and Verstraaten~\cite[Theorems~1.2--1.3]{HMV} find a
distinction between even and odd cycles: odd cycles are few, with
parity-dependent limits.

\subsection{Long's theorem and question}
Long~\cite[Theorem~1.1]{Long} proves that Luce permutations have Poisson--Dirichlet
cycles under a very weak hypothesis. Normalise the rates by their maximum,
$r_{n,i}=\theta_{n,i}/\max_j\theta_{n,j}$, and let $\nu_n$ be their
empirical law. If $\nu_n\Rightarrow\nu$ with $\nu(\{0\})=0$, then the ranked
cycle lengths divided by $n$ converge to $\PD$, the size-biased cycle lengths
converge to $\GEM$, and the normalised length of the cycle through a uniformly
chosen label is asymptotically uniform. The limit does not depend on how the
rates are assigned to labels. On the temperature path with
$\beta_n\to\infty$ the normalised spectrum collapses to an atom at zero, and
Long asks (his Question~9.5, ``Growing log-linear spectra'') for rates
$\theta_{n,i}=\exp(\beta_n i/n)$ with $\beta_n\to\infty$ to determine ``the
largest-cycle scale and the maximal growth regime of $\beta_n$ for which the
$\mathrm{PD}(1)$ limit persists'', and whether there is a sharp transition
between macroscopic and submacroscopic cycles. His Corollary~10.5 gives
$\PD$ under every placement of these rates when
$\limsup\beta_n/\log n\le1/2$. Long's rates are the fast-last
arrangement. His Conjecture~9.6 concerns a positive atom at zero after
normalisation by the largest rate scale, assuming that further rescaling
of the vanishing-rate sector yields nontrivial limits. It proposes a
hierarchy of $\PD$ partitions, with a continuum-scale analogue when the
logarithmic spectrum does not separate into finitely many levels.
Theorem~\ref{thm:pd} shows that along the temperature path a single $\PD$
limit persists as long as $\beta_n=o(\sqrt n)$. Apart from
Lemma~\ref{lem:cond-assign}, which is Long's conditional matching reproved
here, no proof in this paper uses Long's results; his question is the
motivation.

None of the Mallows-specific tools survives for Luce. The Luce sampler has no
independent relative-rank representation, the law is not invariant under
reversal, and, as Remark~\ref{rem:rank-threshold} shows, even conditioning on
the time of a single rank destroys the independence of the clocks' selection
indicators. The arguments here replace these tools by two exposures of the
clocks adapted to the Luce law. The first is built on Long's conditional
permanental matching~\cite{Long,LongMeso}, and the second follows Gladkich
and Peled; the deadline device of the critical window is, as far as we know,
new.

\subsection{Results}
Section~\ref{sec:results} states the results precisely. In brief, for both
arrangements and $0<d\le1$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $\E|C_s|\asymp\min(d^{-2},n)$ with absolute constants, uniformly in the
label $s$, in $n$ and in $d$ (Theorem~\ref{thm:scale});
\item if $nd^2\to0$, the ranked cycle lengths over $n$ converge to $\PD$ and
the cycle through any deterministic label has asymptotically uniform
normalised length (Theorem~\ref{thm:pd});
\item if $nd^2\to\infty$, the largest cycle is $o_{\Pr}(n)$
(Theorem~\ref{thm:micro});
\item with the fast labels last and $d$ fixed, the expected number of points
in odd cycles is bounded in $n$ (Theorem~\ref{thm:odd}); along odd and along
even $n$ the number of odd cycles and the number of points in them converge
jointly in total variation, to two laws with disjoint supports, and the
complete collection of odd cycles is eventually constant under a coupling
through one bi-infinite family of clocks, with an exponential rate in $n$
that is uniform in $d$ on the scale $nd^2$, up to a logarithm
(Theorem~\ref{thm:parity}); the
number of points in odd cycles has an exponential tail on the scale $d^{-2}$
(Corollary~\ref{cor:odd-tail});
\item if $nd^2\to\varkappa^2\in(0,\infty)$, macroscopic cycles persist with
probability bounded below (Corollary~\ref{cor:window}), and
$\limsup\E\sum_j(L_j/n)^2<1/2$, so no subsequential limit is $\PD$
(Theorem~\ref{thm:window}), and there is no dust: the expected fraction of
labels in cycles shorter than $\eps n$ vanishes as $\eps\to0$, uniformly
in large $n$, so every subsequential limit has total mass one
(Theorem~\ref{thm:nodust});
\item the length of the cycle through any label has an exponential tail on
the scale $d^{-2}$, uniformly in the label, in $n$ and in $d$
(Theorem~\ref{thm:tail});
\item if $nd^2\to\infty$, then $L_1\le Cd^{-2}\log(nd^2)$ and $L_1\ge
ad^{-2}$ with probability tending to one, and $L_1\ge a(d_0)d^{-2}\log(nd^2)$
with probability tending to one when $d\ge d_0>0$
(Theorem~\ref{thm:largest}).
\end{enumerate}
Beyond $d=1$, that is $\beta>n$, the permutation is frozen with high
probability once $d-\log n\to\infty$, with an exact Gumbel profile in
$d-\log n$, and for every $d\ge1$ the largest
cycle has an exponential tail that gives $L_1=O(\log n)$ uniformly in $d$
(Proposition~\ref{prop:frozen}). Together these give the criterion of
Section~\ref{ss:model}, with no upper restriction on $\beta_n$
(Corollary~\ref{cor:pd-regime}). Above the threshold and for $d\le1$, the
largest cycle has length of order $d^{-2}\log(nd^2)$ when $d$ is bounded
below, and at most of this order in general. With $b=\min(d,1)$, this upper
bound and Proposition~\ref{prop:frozen} give $L_1=O_{\Pr}(b^{-2}\log(nb^2))$
whenever $nd^2\to\infty$, with no upper restriction on $d$ (see after
Theorem~\ref{thm:largest}). Whether the logarithm is
present when $\beta_n=o(n)$ remains open, and we reduce it to a local estimate
(Hypothesis~\ref{hyp:local} and Proposition~\ref{prop:reduction}). The limit
law in the window also remains open; the companion paper~\cite{Window}
gives a conjecture for it.

\subsection{Status of the results}
Every statement labelled Theorem, Proposition, Corollary or Lemma below comes
with a complete written proof; the note on process at the end gives their
review status. Hypothesis~\ref{hyp:local}
is not established; it is used only in the conditional
Proposition~\ref{prop:reduction}, and no other statement depends on it.
A companion paper~\cite{Window} derives the second moment in the critical
window under an averaging hypothesis, and reports the numerical evidence on
the window and on the largest cycle; no proof here uses it.

\subsection{Strategy}
The proof uses two exposures of the clocks.

The first exposure conditions on the ordered clock values and on which of a
family of deterministic time intervals each clock falls in. Given this, the
assignment of labels to ranks inside each interval is an explicit random
matching whose swap ratios are bounded (Lemma~\ref{lem:cond-assign}; this is
Long's conditional permanental matching with hereditary flatness,
\cite[Lemmas~3.2--3.4]{Long} and \cite[Lemmas~5.1--5.2]{LongMeso}). A
forward exploration then bounds the probability that a given open path
closes, or that two given paths merge, while an interval is completed, by a
constant over the number of available ``external'' rank slots
(Lemma~\ref{lem:block}). The intervals are chosen so that each has of order
$w$ such slots, there are about $D=d(n-1)$ intervals of unit log-length, and
the closure bounds therefore sum to about $D/w\approx nd^2$
(Proposition~\ref{prop:central}). This is where $\sqrt n$ enters. When
$nd^2\to0$ the last interval is completed by a nearly uniform matching of
many small open paths, and the Poisson--Dirichlet limit follows as in
Gladkich and Peled's weighted-completion argument (Lemma~\ref{lem:weighted});
a quantitative version is \cite[Lemma~10.3]{Long}.
The same exposure, run on bands of log-length about $w$, gives the lower
bound on $\E|C_s|$ (Section~\ref{sec:lower}).

The second exposure reveals the permutation inside a growing square of labels
and ranks, as Gladkich and Peled do. The conditional law of the assignments
crossing the edge of the square is again explicit (Lemma~\ref{lem:holes}),
and two endpoint estimates (Lemma~\ref{lem:encounters}) show that an open
path closes at each step with probability at least $c/w^2$, except at a small
fraction of irregular steps (Lemma~\ref{lem:irregular}). This bounds the
forward extent of a cycle and gives the upper bound for fast labels first.
With the fast labels last the relevant square is folded at the middle; we
compare the permutation with a bipartite ``two-colour'' permutation built
from two independent fast-first permutations of the two halves
(Lemmas~\ref{lem:twocolour} and~\ref{lem:comparison}). The bipartite
comparison also shows that odd cycles are confined to a set of bounded
expected size when $d$ is fixed. For the parity limits we place the clocks
on all of $\mathbb Z$: almost surely there are arbitrarily large symmetric
pairs of cuts that no clock crosses, and between such a pair the
permutation of every larger centred interval is the same, while outside it
every cycle alternates between the two sides and is even.

Two further devices handle the critical window and the tails. In the window
we attach to every clock a second, independent exponential time of the same
rate. Given the second times and the ordered clock values, the permutation
is a uniformly random bijection subject to rank deadlines
(Lemma~\ref{lem:deadlines}). This is close in spirit to Long's common-rate
thinning~\cite[Lemma~6.1]{LongModP}, \cite[Lemma~10.2]{Long}, which also
produces an exactly uniform permutation of paths. When two marked open paths have free heads that
may take every remaining rank, exchanging their images shows that the marks
end in the same cycle with probability exactly $1/2$
(Lemma~\ref{lem:switch}). Exposing the ranks from the top down, two marks far
apart reach such a switch unless a marked path closes first
(Lemma~\ref{lem:twopaths}), and for a positive fraction of pairs the path of
the upper mark closes early with probability bounded below; so two uniform labels share a
cycle with probability bounded away from $1/2$. For the tails we sharpen the
frequency bound for irregular steps to an exponential bound
(Lemma~\ref{lem:freq}), which turns the survival estimates of the diagonal
exposure into exponential tails; counting the labels in large cycles then
bounds the largest cycle, and independent local trials give the lower
bounds.

\subsection{Organisation}
Section~\ref{sec:results} states the results and derives the first window
corollary from Theorem~\ref{thm:scale}. Section~\ref{sec:prelim} collects conventions and elementary
estimates and explains why conditioning on a rank time fails.
Section~\ref{sec:matching} contains the conditional matching lemmas,
Section~\ref{sec:pd} the time bins and the Poisson--Dirichlet side,
Section~\ref{sec:diagonal} the diagonal exposure and the fast-first upper
bound, Section~\ref{sec:lower} the lower bounds, Section~\ref{sec:fastlast}
the fast-last upper bound, and Section~\ref{sec:assembly} the bounded-width
range, odd cycles, their parity limits and the assembly.
Section~\ref{sec:window} treats the critical window; Section~\ref{sec:tails} the exponential tails, the
largest cycle above the threshold and the range $d\ge1$, and
Section~\ref{sec:open} discusses open problems. Figure~\ref{fig:deps} shows
which sections each result of Section~\ref{sec:results} rests on.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/dependency_map.pdf}
\caption{Dependencies among the results of Section~\ref{sec:results} (upper
boxes) and the sections that carry their arguments (lower boxes). An arrow points
from what is used to what uses it. The conventions and matching lemmas of
Sections~\ref{sec:prelim} and~\ref{sec:matching} are used throughout.}
\label{fig:deps}
\end{figure}

\section{Main results}\label{sec:results}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/snapshots.pdf}
\caption{The sample of Figure~\ref{fig:path}, with the same exponential noise and
the same values of $\beta$, for the fast labels last ($n=4000$); the
largest cycle is orange. The permutation freezes to the reversal, and at
$\beta=\sqrt n$ its largest cycle uses both halves of the labels. A single sample, computed with the
implementation of the interactive explainer cited in Section~\ref{sec:intro}.}
\label{fig:snapshots}
\end{figure}

Fix $n\ge1$ and $0<d\le1$. Let $\sigma$ be the Luce permutation with rates
$e^{-d i}$ (fast labels first) or $e^{d i}$ (fast labels last); multiplying
all rates by a common constant does not change the law. For a label $s$ let
$C_s$ be the cycle of $\sigma$ containing $s$, and let
$L_1\ge L_2\ge\cdots$ be the cycle lengths of $\sigma$, padded with zeros.
Write
\[
\nabla=\Bigl\{x=(x_1,x_2,\dots):x_1\ge x_2\ge\dots\ge0,\ \sum_j x_j=1\Bigr\}
\]
with the $\ell^1$ metric, and $\PD$ for the Poisson--Dirichlet law with
parameter one on $\nabla$, the decreasing rearrangement of the stick-breaking
sequence $U_1,(1-U_1)U_2,\dots$ with independent uniform $U_j$.

\begin{theorem}[Cycle scale]\label{thm:scale}
There are absolute constants $0<a\le A<\infty$ such that, for both
arrangements, all $n\ge1$, all $0<d\le1$ and all $1\le s\le n$,
\[
a\min(d^{-2},n)\le\E|C_s|\le A\min(d^{-2},n).
\]
\end{theorem}

\begin{theorem}[Poisson--Dirichlet side]\label{thm:pd}
Let $0<d_n\le1$ with $nd_n^2\to0$. For either arrangement,
\[
\Bigl(\frac{L_1}{n},\frac{L_2}{n},\dots\Bigr)\Longrightarrow\PD
\quad\text{in }\nabla,
\]
and for every deterministic sequence of labels $s_n\in[n]$,
$|C_{s_n}|/n\Rightarrow\mathrm{Uniform}[0,1]$.
\end{theorem}

\begin{theorem}[Microscopic side]\label{thm:micro}
For both arrangements, all $n$, all $0<d\le1$ and all $\eps>0$,
\[
\Pr(L_1>\eps n)\le\frac{A}{\eps^2 nd^2},
\]
with $A$ from Theorem~\ref{thm:scale}. In particular, if $nd_n^2\to\infty$
then $L_1/n\to0$ in probability.
\end{theorem}

\begin{theorem}[Odd cycles with the fast labels last]\label{thm:odd}
Let $\sigma$ have the fast labels last and let $d\in(0,1]$ be fixed. The
expected number of points of $[n]$ lying in odd cycles of $\sigma$ is bounded
by a constant depending only on $d$. Consequently the number of odd cycles is
tight as $n\to\infty$. Moreover there are absolute constants $C,d_*>0$ such
that for all $n$ and all $0<d\le d_*$ the expected number of points in odd
cycles is at most $Cd^{-2}$, and the fraction of points in odd cycles tends
to zero in probability whenever $nd_n^2\to\infty$.
\end{theorem}

For every permutation of $[n]$ the number of odd cycles has the parity of
$n$, since the cycle lengths sum to $n$, and so does the number of points in
odd cycles. This identity holds for every permutation, whatever its law:
along even and along odd $n$ any subsequential limits of these two
statistics live on disjoint sets. The content of Theorem~\ref{thm:odd} is
that the odd mass is bounded, and the next theorem shows that the limits
exist.

\begin{theorem}[Parity limits with the fast labels last]\label{thm:parity}
Let $d\in(0,1]$ be fixed and take the fast labels last. Let $O_n$ be the
number of odd cycles of $\sigma$ and $\Omega_n$ the number of points of
$[n]$ in odd cycles. There are probability laws $\mu_{\rm odd}(d)$ and
$\mu_{\rm even}(d)$ on $\{0,1,2,\dots\}^2$ such that
\[
\TV\bigl(\mathcal L(O_n,\Omega_n),\mu_{\rm odd}(d)\bigr)\to0
\quad(n\text{ odd}),\qquad
\TV\bigl(\mathcal L(O_n,\Omega_n),\mu_{\rm even}(d)\bigr)\to0
\quad(n\text{ even}).
\]
Moreover:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item there is a coupling of the permutations of all sizes $n$ through one
family $(E_i)_{i\in\mathbb Z}$ of independent standard exponential variables
under which, with the labels centred at the middle of $[n]$, the complete
collection of odd cycles is eventually constant, almost surely, along the
odd $n$ and along the even $n$;
\item under $\mu_{\rm odd}(d)$ both coordinates are odd almost surely, and
under $\mu_{\rm even}(d)$ both are even, so the two laws have disjoint
supports;
\item with $Y_i=di+\log E_i$, the map
\[
S_d(i)=i+\#\{j>i:Y_j<Y_i\}-\#\{j<i:Y_j>Y_i\}
\]
is almost surely a bijection of $\mathbb Z$, the bijections $S_d\circ r_0$
and $S_d\circ r_{1/2}$, where $r_a(i)=2a-i$, have only finite cycles and
finitely many odd ones, and $\mu_{\rm odd}(d)$ and $\mu_{\rm even}(d)$ are
the laws of the number of odd cycles and the number of points in odd cycles
of $S_d\circ r_0$ and of $S_d\circ r_{1/2}$ respectively;
\item the convergence is exponentially fast: under the coupling of (a), for
every $n$ the probability that the collection of odd cycles at size $n$, or
at any larger size of the same parity, differs from the collection of odd
cycles of $S_d\circ r_0$ ($n$ odd) or $S_d\circ r_{1/2}$ ($n$ even) is at
most $5e^{-c_dn}$, for a constant $c_d>0$ depending only on $d$; in
particular both total-variation distances above are at most $5e^{-c_dn}$;
\item the rate is uniform on the scale $nd^2$, up to a logarithm: there are
absolute constants $C,c>0$ such that for all $n\ge1$ and all $0<d\le1$ the
probability in~(d) is at most
\[
C\exp\Bigl(-\frac{cnd^2}{\log(e/d)}\Bigr)\le Ce^{-cnd^3},
\]
and so are both total-variation distances.
\end{enumerate}
\end{theorem}

Theorems~\ref{thm:odd} and~\ref{thm:parity} are a Luce counterpart of the
even--odd distinction that He, M\"uller and Verstraaten find for reversed
Mallows permutations~\cite[Theorems~1.2--1.3]{HMV}, whose parity laws they describe through two
reflections of a bi-infinite Mallows permutation. Part (c) is the Luce
analogue of that description; the proof (Section~\ref{ss:parity}) works
directly with the exponential clocks and uses no Mallows result. The map
$S_d$ itself is not new: by the exponential-clock construction of
size-biased order, its inverse is the two-sided geometric$(1-e^{-d})$-biased
permutation of Pitman and Tang~\cite[Proposition~1.7(ii)]{PitmanTang}, who
show that the one-sided version is regenerative and positive recurrent and
construct the stationary version on $\mathbb Z$. The identification
follows from the uniqueness in their Theorem~3.2: the clock construction is
invariant under shifts of the labels, since adding $d$ to every $Y_i$ does
not change their order, and given a split at $z$ the memorylessness of the
clocks makes the order above $z$ a copy of the one-sided order: conditionally
on the clocks below $z$, with $t$ the largest of them, the clocks above $z$
are conditioned to exceed $t$, so their residual times are independent
exponentials with the original rates, and their order is a fresh one-sided
copy, independent of the order below. Our proof that $S_d$ is a
bijection with finite blocks is a direct version of that fact; the
reflections $S_d\circ r_a$, their odd cycles and the coupling with finite
$n$ are what part (c) adds. The proof also
works for every fixed $d>0$, with $\min(d,1)$ in place of $d$. Its constant
$c_d$, exponentially small in $1/d$ (Section~\ref{ss:parity}), reflects the proof of (d), which waits for a pair of full cuts, an event of probability
exponentially small in $1/d$; part (e) shows that this is not the
convergence scale. Its proof (Section~\ref{ss:parity-uniform}) localizes the
odd cycles near the centre and compares two sizes there, without waiting
for cuts. Whether the logarithm in (e) can be removed, giving
$Ce^{-cnd^2}$, is open (Section~\ref{sec:open}). We give no closed form for
either limit law.
The odd mass has an exponential tail on the scale $d^{-2}$, uniformly.

\begin{corollary}[The odd mass]\label{cor:odd-tail}
There are absolute constants $a,C>0$ such that, with the fast labels last,
for all $n\ge1$, all $0<d\le1$ and all $x\ge1$,
\[
\Pr\bigl(\Omega_n>xd^{-2}\bigr)\le Ce^{-ax}.
\]
For fixed $d\in(0,1]$ the same bound holds for the second coordinate under
$\mu_{\rm odd}(d)$ and under $\mu_{\rm even}(d)$; in particular both laws
have finite moments of all orders.
\end{corollary}

The two regimes of Theorems~\ref{thm:pd} and~\ref{thm:micro} leave the window
$nd^2\to\varkappa^2\in(0,\infty)$, that is $\beta_n\sim\varkappa\sqrt n$. Theorem~\ref{thm:scale}
alone already says something there.

\begin{corollary}[The critical window]\label{cor:window}
Let $0<d_n\le1$ with $nd_n^2\to\varkappa^2\in(0,\infty)$, and either arrangement.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=2.6em]
\item There is $\eps=\eps(\varkappa)>0$ such that $\Pr(L_1\ge\eps n)\ge\eps$ for
all sufficiently large $n$.
\item There is an absolute constant $\varkappa_0$ such that if $\varkappa>\varkappa_0$, no
subsequential distributional limit of $(L_j/n)_{j\ge1}$ in $\nabla$ is
$\PD$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $U$ be a uniformly random label independent of $\sigma$. Since each cycle
of length $L_j$ contains $L_j$ labels,
\begin{equation}\label{eq:sum-squares}
\sum_{s=1}^n|C_s|=\sum_j L_j^2,
\qquad\text{so}\qquad
\E\sum_j\Bigl(\frac{L_j}{n}\Bigr)^2=\frac1n\E|C_U|=\frac1{n^2}\sum_{s}\E|C_s|.
\end{equation}

(D1) By Theorem~\ref{thm:scale}, $\E|C_U|\ge a\min(d_n^{-2},n)$. Since
$d_n^{-2}=n/(nd_n^2)$ and $nd_n^2\to\varkappa^2$, for large $n$
\[
\E\sum_j(L_j/n)^2\ge\tfrac12 a\min(1,\varkappa^{-2})=:2\eps .
\]
On the other hand $\sum_j(L_j/n)^2\le(L_1/n)\sum_j L_j/n=L_1/n$, and
$L_1/n\le1$, so
\[
2\eps\le\E[L_1/n]\le\eps+\Pr(L_1\ge\eps n).
\]
Hence $\Pr(L_1\ge\eps n)\ge\eps$.

(D2) By Theorem~\ref{thm:scale} and~\eqref{eq:sum-squares},
$\E\sum_j(L_j/n)^2\le A\min(d_n^{-2},n)/n\le A/(nd_n^2)\to A/\varkappa^2$. Put
$\varkappa_0=2\sqrt{A}$; if $\varkappa>\varkappa_0$ then $\limsup_n\E\sum_j(L_j/n)^2\le A/\varkappa^2<1/4$.
The function $\Psi(x)=\sum_j x_j^2$ is bounded by one and continuous on
$\nabla$: on ranked sequences summing to one, coordinatewise convergence
implies convergence in $\ell^1$, since the tails $\sum_{j>k}x_j=1-\sum_{j\le
k}x_j$ converge too, and
$|\Psi(x)-\Psi(y)|\le\sum_j|x_j-y_j|(x_j+y_j)\le2\|x-y\|_1$.
Under $\PD$, $\E\Psi$ equals the expected size-biased first part, which is
$\E U_1=1/2$. If a subsequence converged in distribution to $\PD$, then
$\E\Psi(L/n)\to1/2$ along it, contradicting the bound $<1/4$. (The
coordinate $x_1^2\le\Psi(x)$ would also do: its mean under $\PD$ is at least
$\E U_1^2=1/3$.)
\end{proof}

Part (D2) uses only the upper bound of Theorem~\ref{thm:scale} and needs $\varkappa$
large. The following theorem removes that restriction; its proof
(Section~\ref{sec:window}) is of a different nature.

\begin{theorem}[No Poisson--Dirichlet limit in the window]\label{thm:window}
Let $0<d_n\le1$ with $nd_n^2\to\varkappa^2$ for some $\varkappa\in(0,\infty)$. For either
arrangement there is $\Delta(\varkappa)>0$ such that
\[
\limsup_{n\to\infty}\E\sum_j\Bigl(\frac{L_j}{n}\Bigr)^2\le\frac12-\Delta(\varkappa).
\]
Consequently no subsequential distributional limit of $(L_j/n)_{j\ge1}$ in
$\nabla$ is $\PD$.
\end{theorem}

The second statement follows from the first exactly as in the proof of
(D2), since $\Psi(x)=\sum_jx_j^2$ is bounded and continuous on $\nabla$ with
mean $1/2$ under $\PD$. For $\varkappa>\varkappa_0$, (D2) with its explicit bound $A/\varkappa^2$ is
the special case already proved. Together with Theorems~\ref{thm:pd}
and~\ref{thm:micro}, and with Proposition~\ref{prop:frozen} below for
$d>1$, Theorem~\ref{thm:window} locates the Poisson--Dirichlet regime.

\begin{corollary}[The Poisson--Dirichlet regime]\label{cor:pd-regime}
Let $\beta_n>0$ be any sequence, put $d_n=\beta_n/n$, with no upper
restriction on $d_n$, and take either arrangement. Then
$(L_j/n)_{j\ge1}\Rightarrow\PD$ in $\nabla$ if and only if
$\beta_n=o(\sqrt n)$, that is, if and only if $nd_n^2\to0$.
\end{corollary}

\begin{proof}
If $\beta_n=o(\sqrt n)$, then $d_n\to0$, so $d_n\le1$ for all large $n$,
and $nd_n^2=\beta_n^2/n\to0$; Theorem~\ref{thm:pd} applies, since finitely
many initial terms do not matter. Otherwise there are $\eps>0$ and a
subsequence along which $nd_n^2\ge\eps$, and a further subsequence along
which $\lambda_n=nd_n^2$ converges to some $\lambda\in[\eps,\infty]$; this
uses only the compactness of $[\eps,\infty]$, not any convergence of the
whole sequence $\beta_n/\sqrt n$. Theorems~\ref{thm:micro}
and~\ref{thm:window} concern a sequence of sizes tending to infinity, and
their proofs apply verbatim along any such subsequence; equivalently, a
subsequence can be extended to a full sequence of slopes in $(0,1]$ with the
same limit of $nd_n^2$, to which the theorems apply (fill the missing sizes
with $\min(\sqrt{\lambda/n},1)$ if $\lambda<\infty$, and with slope $1$ if
$\lambda=\infty$, keeping only the selected terms with $d_n\le1$). If $\lambda<\infty$, then
$d_n=(\lambda_n/n)^{1/2}\to0$, so $d_n\le1$ eventually, and
Theorem~\ref{thm:window} shows that along the subsequence no further
subsequence converges to $\PD$. If $\lambda=\infty$, split the subsequence
into the terms with $d_n\le1$ and those with $d_n>1$. Along the first part,
if it is infinite, Theorem~\ref{thm:micro} gives $L_1/n\to0$ in probability;
along the second, if it is infinite, Proposition~\ref{prop:frozen}(c) gives
the same, uniformly in $d_n\ge1$. Hence $L_1/n\to0$ in probability along the
whole subsequence. The first coordinate is continuous on $\nabla$ and almost
surely positive under $\PD$, so again the limit along it is not $\PD$. In
either case the whole sequence does not converge to $\PD$.
\end{proof}

Figure~\ref{fig:pd-distribution} illustrates the largest-cycle marginal along
one sequence in the Poisson--Dirichlet regime.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/pd_distribution.pdf}
\caption{Largest-cycle distributions along $\beta_n=n^{1/4}$, for which
$\lambda_n=\beta_n^2/n=n^{-1/2}\to0$.
At each $n\in\{32,64,128,256,512,1024\}$, $8192$ seeded exponential-clock
samples are used for each arrangement, with the same clocks paired across
arrangements. (A) Empirical CDFs of $L_1/n$ at $n=1024$, against the numerical
PD(1) largest-component CDF $F(x)=\rho(1/x)$, where $\rho$ is Dickman's
function~\cite[Proposition~3.1]{Holst}. (B) The empirical Kolmogorov distances
$\widehat D_n=\sup_x|\widehat F_n(x)-F(x)|$, evaluated on both sides of every
empirical jump; horizontal offsets separate the two arrangements visually.
Shading in (A) and error bars in (B) use radius
$r=\sqrt{\log(24/0.05)/(2\cdot8192)}\simeq0.0194$, a simultaneous $95\%$
sampling guide from the Dvoretzky--Kiefer--Wolfowitz inequality and a union
bound over the twelve CDFs under an iid sampling model. The dotted horizontal
line in (B) marks $r$. This guide does not include numerical-reference error
or certify a fixed pseudorandom sequence. The reference uses a method-of-steps
grid of width $1/2048$; halving the width changes the checked CDF values by
less than $2.3\cdot10^{-8}$, a refinement diagnostic rather than a rigorous
error bound. These finite-sample plots compare only the largest marginal;
they do not establish convergence of the ranked cycle law.}
\label{fig:pd-distribution}
\end{figure}

Theorem~\ref{thm:window} says that the window is not Poisson--Dirichlet. The
next result says that no mass is lost there: the cycles of length $o(n)$
carry a vanishing fraction of the labels. For $\eps>0$ let
\[
M_n(\eps)=\frac1n\sum_{C}|C|\,\one_{|C|\le\eps n},
\]
the sum running over the cycles $C$ of the permutation, be the fraction of
labels in cycles of length at most $\eps n$.

\begin{theorem}[No dust in the critical window]\label{thm:nodust}
Let $0<d_n\le1$ with $nd_n^2\to\varkappa^2$ for some
$\varkappa\in(0,\infty)$, and take either arrangement. Then
\[
\lim_{\eps\downarrow0}\limsup_{n\to\infty}\E M_n(\eps)=0 .
\]
More precisely, there are an absolute constant $a>0$ (the proof gives $a=1/(64(e^8-1))$, with no attempt at optimisation), $C_\varkappa<\infty$ and $n_0$, depending on the sequence $(d_n)$, such that $\E M_n(\eps)\le C_\varkappa\eps^{a}$ for all $n\ge n_0$ and
all $0<\eps\le1$. Consequently every subsequential distributional limit of
$(L_j/n)_{j\ge1}$ in
$\overline\nabla=\{x_1\ge x_2\ge\dots\ge0:\sum_jx_j\le1\}$, with
coordinatewise convergence, satisfies $\sum_jx_j=1$ almost surely. In
particular $\Pr(L_1\le\eps n)\le C_\varkappa\eps^a$ for $n\ge n_0$, and the
vectors $(L_j/n)_{j\ge1}$ are tight in $\ell^1$.
\end{theorem}

The last two statements are immediate. On $\{L_1\le\eps n\}$ every cycle has
length at most $\eps n$, so $M_n(\eps)=1$, and Markov's inequality gives the
bound; thus $L_1/n$ is bounded away from zero in probability, which
strengthens the persistence in Corollary~\ref{cor:window}. At most $1/\eps$
cycles are longer than $\eps n$, so $\sum_{j>\lceil1/\eps\rceil}L_j/n\le
M_n(\eps)$, which gives tightness in $\ell^1$; along a subsequence the
coordinatewise and the $\ell^1$ limits then agree.

With the fast labels last this includes the short odd cycles near the
centre of Theorem~\ref{thm:parity}, without determining their limiting total
mass. The exponent $a\approx5.2\times10^{-6}$ is far from the exponent $1/2$
suggested by a random-walk heuristic for the cycle through a label, and the
theorem does not identify the limit law or establish its uniqueness. Its
proof is in Section~\ref{ss:nodust}.

\begin{remarkun}[Beyond $d=1$]
The cycle results in this section, except Corollary~\ref{cor:pd-regime},
are stated for $0<d\le1$, that is $\beta\le n$. Proposition~\ref{prop:frozen}, stated later, has a wider domain.
For $d\ge1$, Proposition~\ref{prop:frozen} (Section~\ref{ss:frozen}) shows
that the fast-first permutation is the identity, and the fast-last
permutation is the reversal $i\mapsto n+1-i$, with probability at least
$1-ne^{-d}/(1-e^{-d})$, so that both freeze in probability when
$d-\log n\to\infty$. The exact probability is $1/[n]_q!$ with $q=e^{-d}$,
the Mallows probability of the identity, and it tends to $\exp(-e^{-x})$
when $d=\log n+x$: complete freezing happens at $\beta=n\log n$, with a
Gumbel profile, a scale beyond the local near-freezing at $\beta\sim n$.
Moreover throughout $d\ge1$ the largest cycle has an
exponential tail, $\Pr(L_1>t)\le Ane^{-at}$ with absolute constants, so that
$L_1=O(\log n)$ in probability, uniformly in $d$. Cycle length is not
monotone in $d$; the proof uses instead the monotonicity in $d$ of the
events that a cut is preserved, with the exponential noise held fixed.
\end{remarkun}

We return to $0<d\le1$. Above the threshold, the cycle lengths have
exponential tails on the scale $d^{-2}$, and the largest cycle is at most
logarithmically longer than a typical one.

\begin{theorem}[Exponential tail]\label{thm:tail}
There are absolute constants $a,C>0$ such that for both arrangements, all
$n\ge1$, all $0<d\le1$, all labels $s$ and all $x\ge1$,
\[
\Pr\bigl(|C_s|>xd^{-2}\bigr)\le Ce^{-ax}.
\]
\end{theorem}

\begin{theorem}[The largest cycle above the threshold]\label{thm:largest}
Let $0<d_n\le1$ with $nd_n^2\to\infty$, and either arrangement.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an absolute constant $C$ such that
$\Pr\bigl(L_1\le Cd_n^{-2}\log(nd_n^2)\bigr)\to1$.
\item For every $d_0\in(0,1]$ there is $a(d_0)>0$ such that, if $d_n\ge d_0$
for all $n$, then $\Pr\bigl(L_1\ge a(d_0)d_n^{-2}\log(nd_n^2)\bigr)\to1$.
\item There is an absolute constant $a_0>0$ such that
$\Pr(L_1\ge a_0d_n^{-2})\to1$.
\end{enumerate}
\end{theorem}

Part (a) sharpens Theorem~\ref{thm:micro}, since
$d^{-2}\log(nd^2)=n\log(nd^2)/(nd^2)=o(n)$. Parts (a) and (b) together give
$L_1$ of order $d^{-2}\log(nd^2)$ when $d$ is bounded below, that is when
$\beta$ is of order $n$.

The restriction $d_n\le1$ matters: at $d=n$ the expression
$d^{-2}\log(nd^2)$ tends to zero, although $L_1\ge1$. For unrestricted
$d_n>0$ with $nd_n^2\to\infty$, put $b_n=\min(d_n,1)$. Then there is an
absolute constant $C$ with
\[
\Pr\bigl(L_1\le Cb_n^{-2}\log(nb_n^2)\bigr)\to1 .
\]
Indeed, along the terms with $d_n\le1$ this is part (a), which applies along
any subsequence as in the proof of Corollary~\ref{cor:pd-regime}; along the
terms with $d_n>1$ we have $b_n=1$, and it is
Proposition~\ref{prop:frozen}(c).

\begin{remark}[What remains open]\label{rem:window-open}
Theorem~\ref{thm:window} does not identify the limit law in the window, nor
show that one exists. The companion paper~\cite{Window} gives numerical
evidence that the window has a universal one-parameter family of limits. Above the
threshold, when $d_n\to0$, Theorem~\ref{thm:largest} places $L_1$ between
order $d^{-2}$ and order $d^{-2}\log(nd^2)$, and the numerics suggest the
upper order. Section~\ref{sec:tails} reduces the logarithmic lower bound to
a local estimate on long cycles in a box of $O(xd^{-2})$ consecutive labels
(Hypothesis~\ref{hyp:local} and Proposition~\ref{prop:reduction}).
\end{remark}

\section{Conventions, exposure and elementary estimates}\label{sec:prelim}

\subsection{Coordinates}
Throughout, $n\ge2$, $0<d\le1$, $w=1/d$ and $D=d(n-1)$. (For $n=1$ the
only cycle has length one, so Theorem~\ref{thm:scale} holds there with
$a\le1\le A$, and in Theorem~\ref{thm:tail} the probability is zero, since
$xd^{-2}\ge1$.) For label $i\in[n]$ put
\[
\eta_i=d(i-1)\ \ \text{(fast labels first)},\qquad
\eta_i=d(n-i)\ \ \text{(fast labels last)},
\]
and let
\[
T_i=e^{\eta_i}E_i,\qquad \theta_i=e^{-\eta_i},
\]
with $E_1,\dots,E_n$ independent standard exponential variables, so that
$T_i\sim\Exp(\theta_i)$. The rates differ from $e^{\mp di}$ by a common
factor, which only rescales time. We write $G_i=\log E_i$, so that
$\log T_i=\eta_i+G_i$; the variable $-G_i$ is standard Gumbel, and
\begin{equation}\label{eq:gumbel-tails}
\Pr(G<-v)=1-e^{-e^{-v}}\le e^{-v},\qquad \Pr(G>v)=\exp(-e^{v}),\qquad v\ge0 .
\end{equation}
We call $\log T_i$ the \emph{log-time} of label $i$. All logarithms are natural.
Constants $c,C,C',\dots$ are absolute and may change from line to line unless
a dependence is indicated. All constants are qualitative and unoptimised, and
some are astronomically large: for example, the switch bound
$(\log(n+3))^R$ with $R=e^{20}$ in the proof of
Proposition~\ref{prop:central}.

Let $r(i)=n+1-i$. Since $d(n-i)=d(r(i)-1)$, the fast-last clocks
$(T_i)$ have the same joint law as the fast-first clocks $(T_{r(i)})$.
Hence, if $\sigma$ is the fast-first permutation,
\begin{equation}\label{eq:reflection}
\sigma_{\mathrm{last}}\overset{d}{=}\sigma\circ r .
\end{equation}
The cycles of $\sigma\circ r$ are in general different from those of $\sigma$,
which is why the fast-last arrangement needs its own upper bound argument.

\subsection{Graph language}
We view $\sigma$ as the directed graph on $[n]$ with edges $i\to\sigma(i)$.
The tail of an edge is a \emph{label}, and its head is a \emph{rank} (or
\emph{rank slot}); rank $j$ carries the time $T_{(j)}$, the $j$-th smallest
clock. We say that label $i$ \emph{owns} rank $\sigma(i)$.

A set of revealed edges forms a partial permutation, which is a vertex-disjoint
union of directed paths and cycles. In a path, the first vertex (no revealed
incoming edge) is its \emph{tail}, and the last vertex (no revealed outgoing
edge) is its \emph{head}; a vertex with no revealed edges is a singleton path
and is both. A tail is thus a rank whose owner is not yet revealed, a
\emph{free slot}, and a head is a label whose rank is not yet revealed, a
\emph{free label}. Paths are \emph{open}; cycles are \emph{closed}. A
component \emph{closes} when an edge from its head to its own tail is
revealed, and two components \emph{merge} when they come to lie in the same
component.

\subsection{Exposure of the race}

\begin{lemma}[Exposure]\label{lem:exposure}
Condition on the identities of the first $k$ finishers, in order. The
$(k+1)$-st finisher is then a label $i$ among the remaining ones with
probability proportional to $\theta_i$. If in addition the time $T_{(k)}$ is
revealed, the clocks still running have, conditionally, independent residual
laws $T_i-T_{(k)}\sim\Exp(\theta_i)$.
\end{lemma}

\begin{proof}
On the event that labels $i_1,\dots,i_k$ finish first, in this order, at times
$t_1<\dots<t_k$, and all other clocks exceed $t_k$, the joint density factors
as
\[
\prod_{m=1}^{k}\theta_{i_m}e^{-\theta_{i_m}t_m}\cdot
\prod_{i\notin\{i_1,\dots,i_k\}}e^{-\theta_i t_k}\cdot
\prod_{i\notin\{i_1,\dots,i_k\}}\theta_ie^{-\theta_i(T_i-t_k)} .
\]
The last product is the density of independent residual exponential clocks,
which gives the second claim, and the first follows since the minimum of
independent exponentials is attained by $i$ with probability $\theta_i$
divided by the total rate. Iterating gives the Plackett--Luce product formula
of the introduction.
\end{proof}

\begin{remark}[Conditioning on a rank time alone]\label{rem:rank-threshold}
Lemma~\ref{lem:exposure} conditions on the selected labels together with the
threshold time. Conditioning on a rank time alone does not make selection
events independent. For $n=2$ with rates $1$ and $1/2$, conditionally on the
value of the minimum $T_{(1)}$, the probability that a given clock attains it
is its rate divided by $3/2$, that is $2/3$ and $1/3$. The two events are
disjoint, yet both conditional probabilities are nonzero, so the selection
indicators are not conditionally independent given the threshold. The
Mallows proof~\cite[Lemmas~3.1 and~3.15]{GP} rests on an exact independence of relative ranks along
the diagonal; no analogue of it is available here, and the arguments below
instead condition on deterministic time intervals.
\end{remark}

\subsection{Sums of independent indicators}

\begin{lemma}\label{lem:bernoulli}
Let $Y$ be a sum of independent indicator variables, with mean $\mu$ and
variance $v$. There is an absolute constant $c>0$ such that for $a>0$
\[
\Pr(|Y-\mu|\ge a)\le2\exp\bigl(-c\min(a,a^2/v)\bigr),
\]
where for $v=0$ the bound is read as $0$, and for $u>\mu$
\[
\Pr(Y\ge u)\le(e\mu/u)^u .
\]
\end{lemma}

\begin{proof}
Let $X$ be a centred indicator. Since $|X|\le1$, $\E|X|^j\le\E X^2$ for $j\ge2$,
so for $|t|\le1$
\[
\E e^{tX}\le1+\E X^2\sum_{j\ge2}\frac{|t|^j}{j!}\le1+Ct^2\E X^2\le\exp(Ct^2\E X^2).
\]
Multiplying over the summands, $\E e^{t(Y-\mu)}\le\exp(Ct^2v)$ for $|t|\le1$.
Exponential Markov with $|t|=\min(1/2,a/(4Cv))$ gives
$\Pr(\pm(Y-\mu)\ge a)\le\exp(-ta+Ct^2v)\le\exp(-c\min(a,a^2/v))$. For the
second bound, $\E e^{tY}\le\exp(\mu(e^t-1))$ for $t\ge0$ by $1+z\le e^z$; for
$\mu>0$ take $t=\log(u/\mu)$, and for $\mu=0$ the bound holds because $Y=0$
almost surely and $u>0$. Neither argument uses identical distributions.
\end{proof}

\subsection{Rank centring}

For $u\in\R$ let
\begin{equation}\label{eq:F}
F(u)=\sum_{i=1}^{n}\Pr(T_i\le e^u)=\sum_{i=1}^{n}\bigl[1-\exp(-e^{u-\eta_i})\bigr],
\end{equation}
the expected number of clocks finished by log-time $u$. It depends only on
the set $\{\eta_i\}=\{0,d,\dots,(n-1)d\}$, so it is the same for both
arrangements.

\begin{lemma}[Rank centring]\label{lem:centring}
There is an absolute constant $A_0$ such that for all $n$, all $0<d\le1$ and
$0\le u\le D$,
\[
|F(u)-u/d|\le A_0w,\qquad
\Var\#\{i:T_i\le e^u\}\le A_0w .
\]
\end{lemma}

\begin{proof}
The number of $i$ with $\eta_i\le u$ lies in $[u/d,u/d+1]$. The excess of $F(u)$
over this count is at most $\sum_{\eta_i>u}e^{u-\eta_i}$, and the deficit is
at most $\sum_{\eta_i\le u}\exp(-e^{u-\eta_i})$. Split the differences
$\eta_i-u$ into unit intervals; each contains at most $w+1$ values $\eta_i$.
A value with $\eta_i-u\in(m,m+1]$, $m\ge0$, contributes at most $e^{-m}$ to
the excess, and a value with $u-\eta_i\in[m,m+1)$ contributes at most
$\exp(-e^{m})$ to the deficit. So the two sums are at most
$(w+1)\sum_{m\ge0}e^{-m}$ and $(w+1)\sum_{m\ge0}\exp(-e^{m})$, both $O(w)$. The variance of the count
is $\sum_ip_i(1-p_i)\le\sum_i\min(p_i,1-p_i)$, which is bounded by the same
two sums.
\end{proof}

\subsection{The lag is not of order \texorpdfstring{$1/d$}{1/d}}
For the fast-first permutation, the label ranked $k$ is typically near $k$.
Gladkich and Peled control the corresponding Mallows quantities exactly. One
might hope that the smallest label not yet finished at rank $k$ lies within
$O(1/d)$ of $k$, uniformly, with Gaussian-type tails. This fails even at a
single rank.

\begin{proposition}\label{prop:lag}
Let $j\to\infty$ and take $d=1/j$, $w=j$, $n=j^2$, $k=\lfloor n/2\rfloor$,
fast labels first. Let $\ell_k=\min\{i:\sigma(i)>k\}$ be the smallest label
not among the first $k$ finishers. Then $d(k-\ell_k)\to\infty$ in probability.
\end{proposition}

\begin{proof}
Fix $b>A_0+3$ and $u=d(k-1)+b$. By Lemma~\ref{lem:centring},
$F(u)\ge u/d-A_0w\ge k+(b-A_0-1)w$, and the count at $e^u$ has variance
$O(w)$, so by Chebyshev $\Pr(T_{(k)}\le e^u)\to1$. Fix $M>0$. The labels $i$
with $k-(M+2)w\le i\le k-(M+1)w$ number about $w$, and each has
$u-\eta_i\le b+M+3$, so
\[
\Pr(T_i>e^u)=\exp(-e^{u-\eta_i})\ge\exp(-e^{b+M+4}),
\]
independently. With probability tending to one at least one of them is still
running at $e^u\ge T_{(k)}$, hence is not among the first $k$ finishers. On
this event $d(k-\ell_k)\ge M+1$. As $M$ is arbitrary, the claim follows.
\end{proof}

\begin{remark}\label{rem:race-max}
On the same sequence, let $W$ be the total rate of the labels not among the
first $k$ finishers. The single-cut estimate in the proof of
Lemma~\ref{lem:irregular} below gives $W\le Cwe^{-d(k-1)}$ with probability
tending to one, while Proposition~\ref{prop:lag} gives a label with rate at
least $e^{-d(\ell_k-1)}$ among them. Hence $w\max_i\theta_i/W\to\infty$ in
probability: the largest one-step race probability among the open heads is
not $O(d)$. This concerns the maximum over all heads; it says nothing about
the head carrying a predetermined marked vertex. It is the reason the
arguments below avoid any pointwise upper bound on race probabilities, and
work instead with whole conditional matchings (Section~\ref{sec:matching}) and
with lower bounds on endpoint encounters (Section~\ref{sec:diagonal}). A
pointwise bound would lose a factor that grows with $w$: a heuristic
estimate, which we do not use, puts the lag $d(k-\ell_k)$ at order
$\log\log w$ and the ratio $w\max_i\theta_i/W$ at order $\log w$. A loss of
this kind in every closure bound would destroy the sharp order
$\min(d^{-2},n)$ of Theorem~\ref{thm:scale}.
\end{remark}

\section{Conditional matching lemmas}\label{sec:matching}

Lemma~\ref{lem:cond-assign} is the conditional permanental matching of
Long~\cite[Lemmas~3.2--3.4]{Long}, \cite[Lemmas~5.1--5.2]{LongMeso}, stated
in the form used below; we include the short proof.

\begin{lemma}[Conditional assignments]\label{lem:cond-assign}
Partition $(0,\infty)$ into deterministic disjoint intervals. Reveal all
ordered clock values $T_{(1)}<\dots<T_{(n)}$ and, separately, for each label
the interval containing its clock. Then, in each interval, reveal the ranks
of some labels, where the set of labels so revealed is a function of the
interval memberships and the rates. Conditionally on all of this, the
assignments in different intervals are independent, and in each interval the
matching $i\mapsto j(i)$ of its still free labels to its still free rank slots
has probability proportional to
\begin{equation}\label{eq:matching-weight}
\prod_i\exp\bigl(-\theta_iT_{(j(i))}\bigr).
\end{equation}
The matchings keep this form when further assignments are revealed. If all
still free labels of an interval $[a,b]$ satisfy $\theta_i(b-a)\le H$, then
exchanging the slots of any two of them changes~\eqref{eq:matching-weight}
by a factor in $[e^{-H},e^{H}]$. Consequently, conditionally on any partial
matching in that interval, the probabilities of two possible slots for one
free label, or of two possible owners of one free slot, differ by a factor
of at most $K=e^H$.
\end{lemma}

\begin{proof}
Given the ordered values $t_1<\dots<t_n$, an assignment of labels to the
values has density $\prod_i\theta_ie^{-\theta_it_{j(i)}}$. The factor
$\prod_i\theta_i$ is the same for all assignments, and the interval
memberships restrict the assignment separately in each interval, so the
conditional law is the product over intervals of the
weights~\eqref{eq:matching-weight}. Revealing coordinates of a product-form
law that are chosen as a function of the conditioning leaves the remaining
coordinates in product form, restricted to the consistent matchings.
Exchanging the slots of labels $i,i'$ at times $t,t'$ multiplies the weight by
$\exp(\pm(\theta_i-\theta_{i'})(t-t'))$, and
$|(\theta_i-\theta_{i'})(t-t')|\le\max(\theta_i,\theta_{i'})(b-a)\le H$.
For the last statement, pair the completions in which the label takes slot
$s$ with those in which it takes $s'$ by a single exchange.
\end{proof}

We say a block of free slots has \emph{switch bound $K$} if the last
statement of Lemma~\ref{lem:cond-assign} holds for it with constant $K$,
also after any partial exposure of the block.

\begin{lemma}[Completing a block with external paths]\label{lem:block}
Suppose a block of free slots, with its set $\Lambda$ of free labels, is about
to be completely exposed, and has switch bound $K$. Call a free slot of the
block \emph{external} if the path of which it is the tail has its head outside
$\Lambda$, and suppose at least $b\ge1$ of the block's slots are external.
Conditionally on all revealed edges and conditioning data:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the probability that a specified open component closes during the
block is at most $K/b$;
\item the probability that two specified distinct open components merge
during the block is at most $2K/b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Contract every current path to a single arrow from its tail to its head. A
path can gain an outgoing edge during the block only if its head lies in
$\Lambda$.

(a) Let $P$ be the specified path, with tail $\tau_P$ and head $h_0$. If
$h_0\notin\Lambda$ then $P$ cannot close in this block. Otherwise run the
forward exploration: reveal the slot of $h_0$; if it is $\tau_P$, an
external slot, or no longer exists, stop; otherwise it is the tail of another
path whose head $h_1$ lies in $\Lambda$, and we reveal the slot of $h_1$,
and so on. The exploration stops after finitely many queries. Until it
stops, no external slot has been used, so at every query all $b$ external
slots are still free (if $\tau_P$ is itself external, count it among them).
By the switch bound, at each query $r$
\[
\Pr(\text{query $r$ hits }\tau_P\mid\cdot)\le\frac Kb\,
\Pr(\text{query $r$ hits an external slot}\mid\cdot).
\]
Multiply by the probability that query $r$ is reached and sum over $r$. On the
right, the events ``query $r$ is reached and hits an external slot'' are
disjoint, so their probabilities sum to at most one, and the closure
probability is at most $K/b$.

(b) In the graph of contracted paths, the edges revealed during the block
form forward chains, and two distinct components end on the same path or
cycle only if the forward exploration from one of them reaches the tail of
the other. Run the exploration of (a) from each of the two paths, with target
the tail of the other, each in the complete matching of the block. Each stops
at its target or at an external slot, all $b$ external slots are free at
every one of its queries, and so each hits its target with probability at
most $K/b$, as in (a). A merger requires one of the two hits. Closed
components have no free ends and cannot merge.
\end{proof}

\begin{lemma}[Holding back slots]\label{lem:holdback}
Suppose $m$ free slots remain in a single interval with switch bound $K$, and
no other matching remains to be exposed. Fix $k\ge1$ of these slots, leave
them untouched, and expose the owners of the other $m-k$ slots, in any order.
For any marked open component, the conditional probability that it closes
during this phase is at most $K/k$, and the probability that two marked
components that are distinct at the start of the phase merge during it is at
most
\[
R(K,k)=\frac{2K}{k}.
\]
\end{lemma}

\begin{proof}
The $k$ held slots stay free throughout the phase, and whether a component
closes, or two merge, during the phase depends only on the matching of the
exposed slots, not on the order of exposure. If the marked component closes
during the phase, then the forward exploration of Lemma~\ref{lem:block}(a)
from its head, run in the complete matching, reaches its own tail before any
held slot. At each query no held slot has yet been reached, so by the switch bound
the probability of hitting the tail is at most $K/k$ times that of hitting a
held slot; the events ``query $r$ is reached and hits a held slot'' are
disjoint, so the closure probability is at most $K/k$. A merger of two marked
components requires the exploration from one of them to reach the other's
tail first, which has probability at most $K/k$ for each, giving $2K/k$.
\end{proof}

\begin{lemma}[The final matching]\label{lem:final}
Suppose all missing edges are to be revealed in one matching of $k$ free
labels to $k$ free slots.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the probabilities of any two complete matchings differ by a factor
of at most $e^{\epsilon}$, the conditional law of the matching is within
total variation $1-e^{-\epsilon}$ of the uniform law.
\item If the matching has switch bound $K$, then any two specified distinct
open paths end in the same cycle with conditional probability at least
$1/(1+K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The smallest matching probability is at least $e^{-\epsilon}$ times the
mean probability $1/k!$, so the law and the uniform law share mass at least
$e^{-\epsilon}$.

(b) Start at the head of the first path and repeatedly reveal the slot of the
current head. The two targets, the first path's own tail and the second
path's tail, remain free until one of them is hit, and the exploration must
hit one of them, since it cannot continue forever in a finite matching. At
each query, by an exchange, the probability of hitting the second path's tail
is at least $1/K$ times that of hitting the first path's tail. On the event
that the second is hit first, the two paths lie in the same cycle. Hence the
probability is at least $1/(1+K)$.
\end{proof}

Part (b) uses only the switch bound $K$, not a comparison of complete
matchings, which may differ by much more.

\begin{lemma}[Weighted uniform completion]\label{lem:weighted}
For each $n$, suppose a graph on $[n]$ has been revealed, consisting of
closed cycles and $k$ open paths, that the unexposed edges form one matching
of the $k$ heads to the $k$ tails, and that this matching is conditionally
uniform. Suppose that as $n\to\infty$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $k\to\infty$ in probability;
\item the fraction $\rho$ of vertices in closed components tends to zero in
probability;
\item the largest open path has $o_{\Pr}(n)$ vertices.
\end{enumerate}
Then the ranked cycle lengths of the completed permutation divided by $n$
converge in distribution to $\PD$ in $\nabla$. If moreover a deterministic
sequence of labels $s_n$ lies in an open path with probability tending to
one, then $|C_{s_n}|/n\Rightarrow\mathrm{Uniform}[0,1]$. Both conclusions
remain true if, instead of being uniform, the matching has conditional total
variation distance to uniform tending to zero in probability.
\end{lemma}

\begin{proof}
\emph{The uniform permutation.} Let $\tau$ be a uniform permutation of $k$
elements. The cycle through a fixed element has length uniform on
$\{1,\dots,k\}$: for each length $j$, the number of choices of the ordered
other $j-1$ cycle members times the number of permutations of the remaining
$k-j$ elements is $(k-1)!$. After deleting this cycle the rest is uniform on
the remaining elements. Repeating with the least remaining element lists the
cycle lengths in size-biased order $V_1,V_2,\dots$, with $V_1$ uniform on
$\{1,\dots,k\}$, $V_2$ uniform on $\{1,\dots,k-V_1\}$, and so on. Coupling
with independent uniforms $U_m$ (for instance
$V_1=\lceil kU_1\rceil$, and so on) gives convergence of each coordinate of
$(V_m/k)$ to the stick-breaking sequence. At each deletion the expected
remaining mass is at most half its previous value, so after $h$ deletions it
has expectation at most $2^{-h}$, for the discrete and the continuous
sequences alike. Hence $(V_m/k)_m$ converges to $\GEM$ in $\ell^1$, and since
sorting is a contraction for the $\ell^1$ distance (an inverted pair can be
swapped without increasing the sum of absolute errors), the sorted vector
$Y^{\downarrow}$ of $\tau$'s normalised cycle lengths converges to $\PD$ in
$\nabla$.

\emph{Comparison.} Let $x_a=|a|/n$ for the open paths $a$, so
$\sum_ax_a=1-\rho$, and put $z_a=x_a-1/k$. A matching of heads to tails is
the same as a permutation $\tau$ of the paths, and it is uniform. For a cycle
$\gamma$ of $\tau$ put $X_\gamma=\sum_{a\in\gamma}x_a$, the normalised length
of the corresponding cycle of $\sigma$, and $Y_\gamma=|\gamma|/k$. In a
uniform permutation two distinct elements lie in the same cycle with
probability $1/2$, so
\[
\E\Bigl[\sum_\gamma(X_\gamma-Y_\gamma)^2\Bigm|\text{revealed}\Bigr]
=\sum_az_a^2+\tfrac12\sum_{a\ne b}z_az_b
=\tfrac12\Bigl(\sum_az_a\Bigr)^2+\tfrac12\sum_az_a^2 .
\]
The first term is $\rho^2/2$. The second is at most
$\sum_ax_a^2+1/k\le\max_ax_a+1/k$. By (i)--(iii) both tend to zero in
probability, and since the expression is bounded,
$\E\sum_\gamma(X_\gamma-Y_\gamma)^2\to0$.

Pairing two vectors in sorted order minimises the squared error, because
swapping an inverted pair decreases it; so the sorted vector $X^\downarrow$
satisfies $\|X^\downarrow-Y^\downarrow\|_2\to0$ in probability. Let $Z$ be
the sorted vector of all normalised cycle lengths of $\sigma$, closed cycles
included. Adding parts of total mass $\rho$ moves a sorted vector by at most
$\rho$ in $\ell^1$, so $\|Z-X^\downarrow\|_1\le\rho$. Fix $j$. Then
\[
\sum_{i\le j}|Z_i-Y^\downarrow_i|\le\rho+\sqrt j\,\|X^\downarrow-Y^\downarrow\|_2\to0 .
\]
Both $Z$ and $Y^\downarrow$ have total mass one, so
$\sum_{i>j}Z_i\le\sum_{i>j}Y^\downarrow_i+\sum_{i\le j}|Z_i-Y^\downarrow_i|$,
and hence
\[
\|Z-Y^\downarrow\|_1\le2\sum_{i\le j}|Z_i-Y^\downarrow_i|+2\sum_{i>j}Y^\downarrow_i .
\]
The last sum is at most the mass remaining after $j$ size-biased deletions,
of expectation at most $2^{-j}$. Letting $n\to\infty$ and then $j\to\infty$
gives $\|Z-Y^\downarrow\|_1\to0$ in probability, and the $\PD$ limit follows.

\emph{Marked labels.} On the event that $s_n$ lies in an open path $a$, let
$\gamma$ be the cycle of $\tau$ through $a$. Then $|C_{s_n}|/n=X_\gamma$ and
$|X_\gamma-Y_\gamma|^2\le\sum_{\gamma'}(X_{\gamma'}-Y_{\gamma'})^2\to0$ in
probability, while $Y_\gamma$ is uniform on $\{1/k,\dots,1\}$ given the
revealed graph, because the path $a$ is determined by it. With (i) this gives
the uniform limit.

\emph{Near-uniform matchings.} Conditionally on the revealed graph, couple the
actual matching with a uniform one so that they agree except with probability
equal to their total variation distance. The conclusions transfer.
\end{proof}

\section{Time bins and the Poisson--Dirichlet side}\label{sec:pd}

In this section $D\ge20$ and $w\to\infty$ (the threshold $20$ is a convenient choice, not an optimised one), except in the last part of the
proof of Proposition~\ref{prop:central}. We use the following deterministic
\emph{bins} of clock time, the same for both arrangements.
\begin{itemize}[leftmargin=2em]
\item The \emph{early bin} $[0,1]$, that is log-time at most $0$.
\item \emph{Log bins} $[e^{h},e^{h'}]$ with $0\le h<h'\le D$ and either
$h'-h=1$ (\emph{unit bins}) or $h'-h\in[6,8]$; we describe them by their
log-time interval $[h,h']$.
\item \emph{Late bins} $[xe^{D},(x+1)e^{D}]$ for integers $1\le x<X$, where
$X=\lfloor(\log w)/2\rfloor$, and the \emph{extreme suffix}
$[Xe^{D},\infty)$.
\end{itemize}
For a bin $I$ let $m_I$ be the expected number of clocks in $I$, and let the
\emph{rank slots of $I$} be the ranks $j$ with $T_{(j)}\in I$. Given $H>0$,
call a label $i$ whose clock lies in a bin $[a,b]$ \emph{exceptional} if
$\theta_i(b-a)>H$.

\begin{lemma}[Bin estimates]\label{lem:bins}
Let $D\ge20$. There are absolute constants $c,C,A_1$ such that for $w$
sufficiently large:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the early bin and every log bin have $cw\le m_I\le Cw$;
\item the late bin $x$ has $cwe^{-x}/x\le m_I\le Cwe^{-x}/x$; in particular
every late bin with $x<X$ has $m_I\ge c\sqrt w/\log w$, and the expected
number of clocks in the extreme suffix is at most $Cwe^{-X}/X$.
\end{enumerate}
For each early, unit or late bin $I$ there is a deterministic interval $J_I$
of rank indices with $|J_I|\ge cm_I$ which is contained in the set of rank
slots of $I$ except with probability at most $Ce^{-cm_I}$. Every $j\in J_I$
satisfies $|d(j-1)-h|\le A_1$ if $I$ is the unit bin $[h,h+1]$,
$d(j-1)\le A_1$ if $I$ is the early bin, and $d(j-1)\ge D-A_1$ if $I$ is a
late bin. The same holds for log bins of length in $[6,8]$, with $h$ their
left end.

Concerning exceptions, for $H\ge1$: there is an absolute $c_1>0$ such that,
for each label, the probability that its clock lies in a non-suffix bin and the label
is exceptional there is at most $e^{-c_1H}$ (an unconditional probability,
not one conditional on the bin; every label in the extreme suffix is
exceptional); the early bin has no exceptional labels; and the expected
fraction of all labels that are exceptional or lie in the extreme suffix is at
most $e^{-c_1H}+Cwe^{-X}/(Xn)$. For each fixed $\delta>0$ and all $H$ larger
than a constant depending on $\delta$, every non-suffix bin $I$ has more than
$\delta m_I$ exceptional labels with probability at most
$C_\delta e^{-c_\delta m_I}$.
\end{lemma}

\begin{proof}
\emph{Means.} For the early bin, $m_I=F(0)$, which is of order $w$ by
Lemma~\ref{lem:centring} and because at least $w/2$ labels have
$\eta_i\le1$. For a log bin $[h,h']$, $m_I=F(h')-F(h)$ and
\[
F'(u)=\sum_ie^{u-\eta_i}\exp(-e^{u-\eta_i}).
\]
The unit-interval summation of Lemma~\ref{lem:centring} bounds $F'(u)$ above
by $Cw$, and for $u\in[0,D]$ at least $w/2$ indices have $|u-\eta_i|\le1$, so
$F'(u)\ge cw$.

For the late bins, note that $\{D-\eta_i\}=\{d\ell:0\le\ell\le n-1\}$ in both
arrangements, and put
\[
Q(x)=\sum_{\ell=0}^{n-1}\exp(-xe^{d\ell}),
\]
the expected number of clocks exceeding $xe^{D}$. For $1\le x\le X+1$ the
terms with $\ell\le w/x$ have $xe^{d\ell}\le xe^{1/x}\le x+2$, and there are
at least $w/x$ of them, so $Q(x)\ge cwe^{-x}/x$. Conversely
$e^{d\ell}\ge1+d\ell$ gives $Q(x)\le e^{-x}/(1-e^{-x/w})\le Cwe^{-x}/x$,
using $x/w\le1$; this upper bound also holds for $1/2\le x\le w$. The late bin $x$
has mean $Q(x)-Q(x+1)$, which lies between $(1-e^{-1})Q(x)$ and $Q(x)$
because each term of $Q(x+1)$ is at most $e^{-1}$ times the corresponding term
of $Q(x)$. For $x\le X-1$ this is at least
$cwe^{-X}/X\ge c\sqrt w/\log w$. The suffix has mean $Q(X)$.

\emph{Rank intervals.} The rank slots of a bin $[s,t]$ are the ranks in
$(N(s),N(t)]$, where $N(t)=\#\{i:T_i\le t\}$. Let $J_I$ be the middle third
of the interval between $\E N(s)$ and $\E N(t)$, rounded inward to integers;
it has at least $m_I/3-2\ge cm_I$ elements. For the early and unit bins the
endpoint counts have variance at most $A_0w\le Cm_I$ by
Lemma~\ref{lem:centring}; for a late bin the survivor counts $n-N(t)$ at its
endpoints have variance at most $Q(x)\le Cm_I$. By Lemma~\ref{lem:bernoulli}
each endpoint count deviates from its mean by $m_I/4$ or more with probability
at most $Ce^{-cm_I}$, and otherwise $J_I$ lies inside the rank slots. The
distance assertions follow from $|F(u)-u/d|\le A_0w$ for unit and early bins,
and from $Q(1)\le Cw$ for late bins.

\emph{Exceptions.} Let $H\ge1$. In the early bin $\theta_i\le1=b-a$, so
there is no exception. (The restriction on $H$ is necessary: at $H=1/2$,
with the fast labels first, label $1$ has $\theta_1=1$ and is exceptional
whenever its clock lies in the union of the non-suffix bins. This event has
probability $1-\exp(-Xe^D)$, which tends to one as $D\to\infty$ at fixed
sufficiently large $w$, contradicting a uniform bound $e^{-c_1/2}$ for any
$c_1>0$.) Every other bin has $b/a\le e^8$. If label $i$ is
exceptional in such a bin then $\theta_i\ge H/(b-a)\ge H/((e^8-1)a)$ and
$T_i\ge a$, so $E_i=\theta_iT_i\ge H/(e^8-1)$. This has probability at most
$e^{-c_1H}$ with $c_1=1/(e^8-1)$, whatever the bin. Summing over labels and
adding the suffix gives the bound on the expected fraction.

For a single log bin $[a,b]=[e^h,e^{h'}]$ put $z_i=a\theta_i$; an exceptional
label in it has $z_i\ge c_1H$ and lies in the bin with probability at most
$\Pr(T_i\ge a)=e^{-z_i}$. Since each unit interval of $\log z_i$ contains at
most $w+1$ labels, the expected number of exceptional labels is at most
$(w+1)\sum_{m\ge0}\exp(-c_1He^{m})\le Cwe^{-c_1H/2}$. In the late bin $x$ an
exceptional label has $\theta_ie^{D}=e^{d\ell}>H$, and lies in the bin with
probability at most $\exp(-xe^{d\ell})$; summing over such $\ell$ gives at
most $e^{-xH/2}Q(x/2)\le Cwe^{-xH/2}e^{-x/2}/x$, which relative to $m_I$ is at
most $C\exp(-x(H-1)/2)$. In each case the number of exceptional labels in a
deterministic bin is a sum of independent indicators. Once its mean is at most
$\delta m_I/e^2$, which holds for $H$ large depending on $\delta$, the second
bound of Lemma~\ref{lem:bernoulli} gives probability at most
$e^{-\delta m_I}$ for more than $\delta m_I$ exceptions.
\end{proof}

\subsection{The exposure order and external slots}
Let $b_0=\lfloor(D-6)/2\rfloor$. Partition time into the early bin, the unit
bins $[h,h+1]$ and $[D-h-1,D-h]$ for $0\le h<b_0$, the \emph{central
interval} with log-time $[b_0,D-b_0]$, whose length lies in $[6,8)$, the late
bins and the extreme suffix. We first reveal the ordered clock values, the
bin of every label, the assignments of all labels in the extreme suffix and
the assignments of all exceptional labels. We then expose the remaining
matchings in this order:
\begin{enumerate}[label=(\alph*)]
\item the late bins, in decreasing order of $x$;
\item the early bin;
\item for $h=0,1,\dots,b_0-1$, the two unit bins $[h,h+1]$ and
$[D-h-1,D-h]$, in either order;
\item the central interval.
\end{enumerate}
The bins exposed in (a)--(c) are called \emph{noncentral}; the extreme
suffix, revealed in advance, is neither noncentral nor central.
Figure~\ref{fig:bins} shows the bins and the exposure order.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/time_bins.pdf}
\caption{The bins of Section~\ref{sec:pd} on the log-time axis, drawn for $D=20$,
so $b_0=7$ and the central interval is $[7,13]$; the late bins and the
extreme suffix lie beyond log-time $D$, and the early bin is clock time at
most one. The circled numbers give the order of exposure: the late bins,
the early bin, the unit bins in pairs $[h,h+1]$, $[D-h-1,D-h]$, and the
central interval last. The thin red strip is the set of held-back slots in
the proof of Proposition~\ref{prop:central}. Each arrow joins a bin to the
witness window of Lemma~\ref{lem:external} (fast labels first): a rank of
the bin's interval $J_I$ is an external slot when its label's clock lies in
the window, which is exposed later.}
\label{fig:bins}
\end{figure}

\begin{lemma}[Abundant external slots]\label{lem:external}
Let $D\ge20$ and let $H$ exceed a suitable absolute constant. There is an
absolute $c>0$ and an event $\Gamma$, determined by the bin memberships, the
ordered clock values and the revealed exceptional assignments, such that on
$\Gamma$ every noncentral bin $I$ has at least $cm_I$ external slots, in the
sense of Lemma~\ref{lem:block}, at the moment it is exposed. If $nd^2\to0$,
then $\Pr(\Gamma)\to1$, for both arrangements, uniformly in $H$ above that
constant; in particular $H$ may depend on $n$.
\end{lemma}

\begin{proof}
\emph{The good event.} For a noncentral bin $I$ consider the ranks $j$ such
that $T_{(j)}\in I$, rank $j$ is not owned by an exceptional label, and
label $j$ is not exceptional and has its clock in a bin exposed after $I$
(possibly the central interval). Let $\Gamma$ be the event that for every
noncentral $I$ there are at least $cm_I$ such $j$. It is a function of the
bin memberships, the ordered values and the exceptional assignments, so
conditioning on it preserves the law of Lemma~\ref{lem:cond-assign}. When $I$
is about to be exposed, such a vertex $j$ is isolated: its rank slot lies in
$I$, whose slots are matched only when $I$ is exposed or by exceptional
labels; and its own outgoing edge belongs to a later bin. So $j$ is a
singleton path whose head is outside the free labels of $I$, that is, an
external slot.

\emph{Witness windows.} It remains to bound $\Pr(\Gamma^c)$. Work with the
rank interval $J_I$ of Lemma~\ref{lem:bins}, and require of a rank $j\in J_I$
that the log-time of label $j$ lie in a \emph{witness window} chosen as
follows.
\begin{itemize}[leftmargin=2em]
\item Late bin: $[D-2,D-1]$ for fast first, $[-2,-1]$ for fast last.
\item Early bin: $[1,2]$ for fast first, $[D-2,D-1]$ for fast last.
\item Unit bin of the pair $h$: $[h+2,h+3]$ if $\eta_j$ is within distance
$A_1+3$ of $h$, and $[D-h-3,D-h-2]$ if $\eta_j$ is within that distance of
$D-h$.
\end{itemize}
In each case the window lies in a bin exposed after $I$: for the late bins,
in the unit bins near $D$ (fast first) or in the early bin (fast last); for
the early bin, in the unit bins of the pair $h=1$; for the pair $h$, in a
unit bin of the pair $h+2$ or in the central interval, since $2h+4\le D-4$.
By Lemma~\ref{lem:bins}, a rank $j\in J_I$ has $d(j-1)$ within $A_1$ of the
log position of $I$. Since $\eta_j=d(j-1)$ for fast first and
$\eta_j=D-d(j-1)$ for fast last, in both arrangements $\eta_j$ is within a
bounded distance of the window. So the window has probability at least a
fixed $p>0$ for label $j$'s clock, and on it $E_j\le C_0$ for an absolute
$C_0$. Such a label is not exceptional in the bin of its window once
$H\ge C_0(e^8-1)$, since that bin has $b/a\le e^8$ or is the early bin.

The window events for different $j$ are independent. By
Lemma~\ref{lem:bernoulli} at least $p|J_I|/2$ ranks of $J_I$ meet their
window, except with probability $Ce^{-cm_I}$. Removing the ranks of $I$
owned by exceptional labels, at most $\delta m_I$ except with probability
$C_\delta e^{-c_\delta m_I}$, with $\delta$ a small fixed fraction of
$p\min_I|J_I|/m_I$, leaves at least $cm_I$. Each witness implies the
membership condition in the definition of $\Gamma$, so these bounds control
$\Pr(\Gamma^c)$. The set of exceptional labels decreases as $H$ grows, so
every bound here, proved at the threshold value of $H$, holds for all larger
$H$ at once.

\emph{Union bound.} There are at most $D+2+X$ noncentral bins. If $nd^2\le1$
then $D\le nd\le w$, and the smallest $m_I$ is at least $c\sqrt w/\log w$, so
\[
\Pr(\Gamma^c)\le C(D+2)e^{-cw}+CXe^{-c\sqrt w/\log w}\longrightarrow0 .
\qedhere
\]
\end{proof}

\subsection{The central reduction}

\begin{proposition}\label{prop:central}
Let $0<d_n\le1$ with $nd_n^2\to0$, and either arrangement. There is an
exposure of $\sigma$ after which the revealed graph satisfies the hypotheses
(i)--(iii) of Lemma~\ref{lem:weighted}, the remaining edges form one
matching of its heads to its tails whose conditional law given the revealed
graph has total variation distance to uniform tending to zero in
probability, and every deterministic sequence of labels lies in an open path
with probability tending to one.
\end{proposition}

\begin{proof}
It suffices to treat sequences with $D\ge20$ throughout and sequences with
$D\le20$ throughout; an arbitrary sequence splits into two such
subsequences.

\emph{Case $D\ge20$.} Then $nd^2\to0$ forces $w\to\infty$. Choose
$H=H_n\to\infty$ so slowly that
\begin{equation}\label{eq:H-choice}
e^{H}\bigl(nd^2+w^{-1/8}\bigr)\longrightarrow0;
\end{equation}
for example $H$ equal to half the logarithm of the reciprocal of
$nd^2+w^{-1/8}$. In particular $H=O(\log w)$. Perform the initial revelation
and the exposure order of the previous subsection.

\emph{Initial closures.} A marked label $s$ can be in a closed component
after the initial revelation only if its own edge was revealed, that is if
$s$ is exceptional or lies in the extreme suffix, which has probability at
most $e^{-c_1H}+e^{-X}$ by Lemma~\ref{lem:bins} and
$\Pr(T_s\ge Xe^{D})\le e^{-X}$. Let $e_0$ be the number of initially revealed
edges. Every initial component has at most $1+e_0$ vertices, and
$\E e_0/n\to0$ by Lemma~\ref{lem:bins}.

\emph{The held-back slots.} Let $a=e^{b_0}$, so that the central interval is
$[a,ae^{D-2b_0}]$. Let the held-back set consist of the free central slots
whose ordered times lie in $[ae^2,ae^2+aw^{-3/4}]$, and let $k$ be their
number. At least $cw$ labels have $\theta_ia$ between two positive absolute
constants. For $H$ large such labels are not exceptional when their clocks
lie in the central interval, and each has probability at least $cw^{-3/4}$
of having its clock in the window. By the upper bound on $F'$, the expected
total number of clocks in the window, exceptional or not, is at most
$Cw^{1/4}$. By independence and Lemma~\ref{lem:bernoulli},
$cw^{1/4}\le k\le Cw^{1/4}$ with probability tending to one. The held-back
slots are determined by the ordered times and the exceptional assignments, both revealed in the initial conditioning, so the set of free central slots and the held-back set among them are fixed before any central edge is exposed; the identity of the labels that will occupy them is not revealed.

\emph{Noncentral blocks.} Every free label of a noncentral bin is not
exceptional, so each bin has switch bound $K=e^H$ by
Lemma~\ref{lem:cond-assign}. On $\Gamma$, by Lemma~\ref{lem:block}, the
conditional probability that a marked component closes, or that two marked
distinct components merge, during bin $I$ is at most $Ce^{H}/m_I$. By
Lemma~\ref{lem:bins} the sum over noncentral bins is
\begin{equation}\label{eq:block-sum}
Ce^H\sum_I\frac1{m_I}\le Ce^H\Bigl(\frac{D}{w}+\frac1w+\sum_{x<X}\frac{xe^{x}}{w}\Bigr)
\le Ce^H\Bigl(nd^2+\frac1w+\frac{\log w}{\sqrt w}\Bigr)\longrightarrow0,
\end{equation}
using $D/w=d^2(n-1)\le nd^2$, $\sum_{x<X}xe^x\le CXe^X\le C\sqrt w\log w$,
and~\eqref{eq:H-choice}. Since $\Gamma$ is measurable at the initial
conditioning, these bounds hold conditionally on $\Gamma$, and $\Gamma^c$
costs $o(1)$ by Lemma~\ref{lem:external}.

\emph{The central interval.} Expose the free central slots other than the
held-back ones. The central free labels are not
exceptional, so the switch bound is $e^H$, and by Lemma~\ref{lem:holdback}
closure of a marked component, or merging of two marked components, has
conditional probability at most $R(e^H,k)\le Ce^H/w^{1/4}\to0$ (for closure alone the
bound is $e^H/k$) on the event $k\ge cw^{1/4}$, by
\eqref{eq:H-choice}. Now every open path has its tail among the $k$
held-back slots and its head among the $k$ remaining free labels. Each
remaining label satisfies $\theta_i\le H/(a(e^{D-2b_0}-1))\le CH/a$, and the
held-back times lie in an interval of length $aw^{-3/4}$. For two complete
matchings of these slots, the logarithm of the ratio of their
weights~\eqref{eq:matching-weight} is therefore at most
\[
k\max_i\theta_i\,aw^{-3/4}\le CkHw^{-3/4}\le CHw^{-1/2}\longrightarrow0,
\]
and Lemma~\ref{lem:final}(a) gives conditional total variation distance to
uniform tending to zero.

\emph{Hypotheses of Lemma~\ref{lem:weighted}.} (i) holds since
$k\ge cw^{1/4}$ with probability tending to one. For (ii), the closure
bounds above are uniform in the marked label, so the expected fraction of
labels in closed components tends to zero. For (iii), let $U,V$ be
independent uniform labels. The probability that they are in the same
component before the final matching is at most the probability that they are
in the same initial component, at most $\E(1+e_0)/n\to0$, plus the
probability that two distinct components containing them merge later, which
is $o(1)$ by the merger bounds. This probability equals
$\E\sum_{\text{components }Q}|Q|^2/n^2$, so the largest component, closed or
open, is $o_{\Pr}(n)$. Finally, a deterministic label lies in an open path
with probability tending to one by the closure bounds.

\emph{Case $D\le20$.} Multiply all rates by $e^{20}$ (dividing times by the
same factor) so that all rates lie in $[1,R]$ with $R=e^{20}$. Let
$L=\log\log(n+3)$, take $n$ large enough that $L>2$, so that the interval $[1,1+n^{-3/4}]$
used below lies in $[0,L]$, and use the two
intervals $[0,L]$ and $(L,\infty)$.
Reveal first the assignments of all labels with clocks above $L$; each label
is among them with probability at most $e^{-L}=1/\log(n+3)$. The remaining
labels form one matching with switch bound $e^{RL}=(\log(n+3))^R$. Hold back
the free slots with times in $[1,1+n^{-3/4}]$; since every rate lies in
$[1,R]$, their number $k$ has mean of order $n^{1/4}$, with constants
depending on $R$, and concentrates by Lemma~\ref{lem:bernoulli}. The log-ratio
of any two complete matchings of the held-back slots is at most
$Rkn^{-3/4}\to0$. Lemma~\ref{lem:holdback} bounds the closure and merger
probabilities in that phase by
$C(\log(n+3))^R/n^{1/4}\to0$. The initial edge count and the two-label
argument above apply verbatim, and Lemmas~\ref{lem:final}
and~\ref{lem:weighted} complete this case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pd}]
Combine Proposition~\ref{prop:central} with Lemma~\ref{lem:weighted}.
\end{proof}

\section{Diagonal exposure and the fast-first upper bound}\label{sec:diagonal}

In this section we work with an auxiliary fast-first Luce permutation
$\sigma$ of $[m]$: rates $\theta_i=e^{-d(i-1)}$, ordered times $T_{(j)}$. For
the fast-first permutation of $[n]$ take $m=n$; Section~\ref{sec:fastlast}
uses two independent copies.

\subsection{Early and late squares}
For $1\le k<m$, the \emph{early square at $k$} keeps the label and rank
indices $[k]$, and the \emph{late square at $k$} keeps the indices
$[k+1,m]$ in both coordinates. Observing a square means revealing the ordered
times of the kept ranks and the edges $i\to\sigma(i)$ with both $i$ and
$\sigma(i)$ kept. A kept rank whose owner is not kept is a \emph{hole}; a
kept label whose rank is not kept is a \emph{head}. The numbers of holes and
heads agree. Early squares increase with $k$, late squares increase as $k$
decreases, and the observations form filtrations along these orders. For two
independent maps we use independent copies and the joint filtration.
Figure~\ref{fig:squares} (left) shows an early square and one closing step.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/squares.pdf}
\caption{Left: the early square $[k]\times[k]$ in the label--rank plane (label
across, rank up). An open path $t\to a\to b$ has its tail at a hole $t$, a
kept rank whose owner is a label above $k$, and its head at a kept label $b$
whose rank is above $k$. One enlargement adds the new label and the new rank
$k+1$; the path closes when the new label owns the hole and the head owns
the new rank (circled), the event bounded below in the proof of
Lemma~\ref{lem:forward}. Right: the fast-last permutation (dark band near
the antidiagonal) and the two-colour coupling of Lemma~\ref{lem:comparison}.
Side $A$ is the lower half of the labels and side $B$ the upper half; the
auxiliary permutation sends $B$ to the lowest $m$ ranks through $U$ and $A$
to the highest $m$ ranks through $V$. The two permutations can differ only
in the shaded band of the innermost $M$ layers.}
\label{fig:squares}
\end{figure}

Enlarging the early square from $[k]$ to $[k+1]$ adds the \emph{new label}
$k+1$ and the \emph{new rank} $k+1$; enlarging the late square from
$[k+1,m]$ to $[k,m]$ adds the new label $k$ and the new rank $k$. A step from
$k$ is \emph{in the bulk} if $Bw\le k\le m-Bw$, where $B$ is a large absolute
constant fixed below. Throughout this section $w$ is larger than a suitable
absolute constant.

\begin{lemma}[Conditional hole assignments]\label{lem:holes}
\emph{Early square.} Given the observation of the early square at $k$, with
$\tau=T_{(k)}$, the injection assigning to each hole $j$ (of known time $t_j$)
its owner $i>k$ has conditional probability proportional to the product of
\[
a_{ij}=\theta_i\exp\bigl(\theta_i(\tau-t_j)\bigr).
\]
Given the injection as well, the clocks not owning kept ranks are independent
with residual laws $T_i-\tau\sim\Exp(\theta_i)$.

\emph{Late square.} Given the observation of the late square at $k$, with
$\tau=T_{(k+1)}$, the injection assigning to each hole its owner $i\le k$ has
probability proportional to the product of
\[
b_{ij}=\frac{\theta_ie^{-\theta_it_j}}{1-e^{-\theta_i\tau}}
=\frac{g(\theta_i\tau)}{\tau}\exp\bigl(-\theta_i(t_j-\tau)\bigr),
\qquad g(z)=\frac{z}{e^{z}-1},\ g(0)=1 .
\]
Given the injection as well, the clocks not owning kept ranks are independent
and distributed as $T_i$ conditioned on $T_i<\tau$, with distribution function
$F_i(x)/F_i(\tau)$ on $[0,\tau]$, where $F_i(x)=1-e^{-\theta_ix}$.
Here and below, conditional laws given an observation are regular versions,
and the statements hold for almost every value of the observation.
\end{lemma}

\begin{proof}
A proposed injection specifies exactly which unkept labels have clocks at the
known hole times. The joint density of the observation together with the
injection is the product of the clock densities $\theta_ie^{-\theta_it_j}$ of
the hole owners, the fixed densities of the kept labels with kept ranks, and,
for every other unkept label, the probability $e^{-\theta_i\tau}$ that it
exceeds $\tau$ (early square) or $1-e^{-\theta_i\tau}$ that it is below
$\tau$ (late square). Dividing by the product of these last factors over all
unkept labels, which does not depend on the injection, leaves the displayed
weights; in the late case
$\theta_ie^{-\theta_it_j}/(1-e^{-\theta_i\tau})
=\tau^{-1}g(\theta_i\tau)e^{-\theta_i(t_j-\tau)}$. The constraints on kept
labels are fixed by the observation, and passing to sorted time coordinates
has the same Jacobian for every injection. The factorisation of the density
also shows the conditional independence of the remaining clocks.
\end{proof}

\subsection{Encounters with the new vertex}
Fix constants $0<a<A$, a large $C$, a small $\epsilon>0$ and a small
$\rho>0$ with $e^{\rho}-1<\epsilon$. For the early square at $k$ consider the
condition
\begin{equation}\label{eq:E}
a\le\theta_k\tau\le A,\qquad
\#\text{holes}\le Cw,\qquad
\sum_{i\text{ kept head}}\theta_i\le Cw\theta_k,
\tag{E}
\end{equation}
and for the late square at $k$ the condition
\begin{equation}\label{eq:L}
a\le\theta_k\tau\le A,\qquad
\sum_{j\text{ hole}}\exp(\epsilon\theta_kt_j)\le Cw .
\tag{L}
\end{equation}
For the late square put
\[
Z_k=\#\bigl\{i:k-\lfloor\rho w\rfloor\le i<k,\ T_i<\tau\bigr\},
\]
the number of labels in the window just below $k$ which do not own a hole. A
step is \emph{regular} if the applicable condition holds and, for a late
square, in addition $\Pr(Z_k<c_Zw\mid\text{observation})\le1/4$, where
$c_Z>0$ is a small constant fixed in Lemma~\ref{lem:irregular}. In the
joint filtration of an early observation of one map at $j$ and a late
observation of an independent map at $m-j$, with the cuts synchronized as in
the proof of Lemma~\ref{lem:twocolour}, a step is regular if both components
are regular at their own indices.

\begin{lemma}[Encounters with a new vertex]\label{lem:encounters}
There is $c>0$, depending only on the constants above, such that at every
regular bulk step, conditionally on the observation:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item every kept head is the owner of the new rank with probability at least
$c/w$, and this remains true conditionally on the hole injection;
\item for every hole, its owner is the new label with probability at least
$c/w$;
\item with probability at least $c$, the new label does not own a hole and
its rank lies outside the enlarged square.
\end{enumerate}
Moreover the probability that the new label owns no hole is at least $c$.
\end{lemma}

\begin{proof}
\emph{Early square.} Let $u=k+1$ be the new label. Given any injection, the
clocks not owning kept ranks are independent residual exponentials, so the
new rank $k+1$ goes to label $i$ with probability $\theta_i/W$, where $W$ is
their total rate. By~\eqref{eq:E} and the geometric sum over labels $i>k$,
$W\le Cw\theta_k+\theta_k/(1-e^{-d})\le C'w\theta_k$. A kept head has
$\theta_i\ge\theta_k$, which gives~(1) uniformly in the injection.

To bound $\Pr(u\text{ unused})$ below, where unused means owning no hole,
consider an injection in which $u$ owns hole $j$, and replace $u$ at $j$ by
any label $i\in(k+1,k+1+C'w]$ that owns no hole. There are at least
$C'w-Cw\ge w$ such labels if $C'\ge C+1$. Since $0\le\tau-t_j\le\tau$,
$\theta_i\tau\le A$ and $\theta_i/\theta_u\in[e^{-C'},1]$, the weights
$a_{ij}$ and $a_{uj}$ are within a constant factor. For fixed $j$ the
original injection is recovered from the new one, because $i$ is the owner
of $j$ there. Hence, for each hole $j$,
$\Pr(u\text{ owns }j)\le(C''/w)\Pr(u\text{ unused})$, and summing over the at
most $Cw$ holes gives $\Pr(u\text{ used})\le C'''\Pr(u\text{ unused})$, so
$\Pr(u\text{ unused})\ge c$.

For (2), start from an injection with $u$ unused and insert $u$ at a given
hole $j$, displacing its owner $i$. The new injection has preimages indexed
by the displaced label $i>k$, and the ratio of preimage weight to image
weight is $a_{ij}/a_{uj}\le C'\theta_i/\theta_u$. Summing over $i>k$ gives a
total ratio at most $C'\sum_{i>k}\theta_i/\theta_u\le C''w$. Hence
$\Pr(u\text{ unused})\le C''w\Pr(u\text{ owns }j)$, which gives~(2).

For (3), given an injection with $u$ unused, at least $w$ labels among the
next $C'w$ are also unused, with rates within a constant factor of
$\theta_u$; so $u$ owns the new rank with probability at most $C/w$. The
probability in~(3) is at least $\Pr(u\text{ unused})-C/w\ge c/2$ for $w$
large.

\emph{Late square.} Now the new label is $k$. Let $U$ be the event that $k$
owns no hole, that is $T_k<\tau$. Consider an injection in which $k$ owns
hole $j$ and $Z_k\ge c_Zw$, and replace $k$ at $j$ by one of the $Z_k$
unused labels $i$ of the window below $k$. In the window
$0\le\theta_i-\theta_k\le(e^{\rho}-1)\theta_k\le\epsilon\theta_k$, $\theta_k\tau$
is bounded, and the factors $g(\theta_i\tau)$, $g(\theta_k\tau)$ are
comparable; so the ratio of preimage weight to image weight is
\[
\frac{b_{kj}}{b_{ij}}\le C'\exp\bigl((\theta_i-\theta_k)(t_j-\tau)\bigr)
\le C'\exp(\epsilon\theta_kt_j).
\]
For fixed $j$ the preimage is unique. Summing over the choices of $i$ and
then over the holes, and using~\eqref{eq:L},
\[
\Pr(k\text{ used},\ Z_k\ge c_Zw\mid\text{observation})
\le\sum_j\frac{C'e^{\epsilon\theta_kt_j}}{c_Zw}\Pr(U\mid\text{observation})
\le C''\Pr(U\mid\text{observation}).
\]
Since $\Pr(Z_k<c_Zw\mid\text{observation})\le1/4$ at a regular step,
$1-\Pr(U)\le1/4+C''\Pr(U)$, so $\Pr(U)\ge c$.

For (2), insert $k$ at a given hole $j$, displacing its owner $i<k$. Since
$\theta_i\ge\theta_k$ and $t_j\ge\tau$, the ratio
$b_{ij}/b_{kj}\le g(\theta_i\tau)/g(\theta_k\tau)\le C'g(\theta_i\tau)$. As
$\theta_i\tau\ge ae^{d(k-i)}$ and $g(z)\le(1+z)e^{-z}$, the sum of
$g(\theta_i\tau)$ over $i\le k$ is $O(w)$. Hence
$\Pr(U)\le Cw\Pr(k\text{ owns }j)$, which gives~(2).

For (1) and (3), fix an injection. The clocks not owning kept ranks are the
kept heads (labels $>k$ whose ranks are $\le k$) and the unused labels
$\le k$; they are independent and truncated below $\tau$, and the new rank
$k$ goes to the largest of them. With the reverse hazards
$\lambda_i(x)=F_i'(x)/F_i(x)=g(\theta_ix)/x$ and
\[
G_{\max}(x)=\prod_j\frac{F_j(x)}{F_j(\tau)}
=\exp\Bigl(-\int_x^\tau\sum_j\lambda_j(y)\dd y\Bigr),
\]
the probability that label $i$ is the largest is
$\int_0^\tau\lambda_i(x)G_{\max}(x)\dd x$, and these integrals sum to one.
For $x\in[\tau/2,\tau]$ the unused labels $\le k$ contribute at most
$(2/\tau)\sum_{i\le k}g(\theta_i\tau/2)\le C'w/\tau$, by the same geometric
bound. There are at most $Cw$ kept heads (by~\eqref{eq:L}, each hole
contributing at least one), each with reverse hazard at most $1/x\le2/\tau$.
Each kept head has $\theta_i\le\theta_k$, so $\theta_ix\le A$ and its reverse
hazard is at least $g(A)/\tau$. On the terminal interval
$[\tau-\tau/(2w),\tau]$ the total reverse hazard is at most $C''w/\tau$, so
$G_{\max}\ge e^{-C''/2}$ there. Integrating over this interval gives~(1),
uniformly in the injection. For (3), on $U$ there are at least $w$ unused
labels within $C'w$ below $k$, since there are at most $Cw$ holes and the
step is in the bulk. Their rates lie within a fixed factor of $\theta_k$, and
since $\theta_kx\le A$ for $x\le\tau$, their reverse hazards are within a
fixed factor of $\lambda_k(x)$ for all $0<x\le\tau$. Hence the probability
that $k$ is the largest is at most
$(C/w)\int_0^\tau\sum_i\lambda_i G_{\max}\dd x\le C/w$, and the probability
in~(3) is at least $\Pr(U)-C/w\ge c/2$.
\end{proof}

\subsection{Irregular steps are rare}

\begin{lemma}[Frequency of irregular steps]\label{lem:irregular}
The constants of Lemma~\ref{lem:encounters} and $B$ can be chosen so that
the following holds. Consider $N$ consecutive bulk steps of the early
filtration, or of the late filtration, or of the joint filtration of an early
and a late observation of two independent maps. Let $J_N$ be the number of
these steps that are not regular. For every fixed $\delta>0$ there exist
$w_0(\delta)\ge1$ and $C_\delta<\infty$ such that for every $w\ge w_0(\delta)$
there are nonnegative numbers $p_w(N)$ with
\begin{equation}\label{eq:envelope}
\Pr(J_N>\delta N/w)\le p_w(N),\qquad
\sum_{N\ge1}\ \sup_{M\in[N/2,N]}p_w(M)\le C_\delta w^2,
\end{equation}
uniformly in $m$ and in the position of the interval within the bulk.
\end{lemma}

\begin{proof}
\emph{Choice of constants.} Let $A_0$ be the constant of
Lemma~\ref{lem:centring}. Set $a=e^{-A_0-4}$, $A=e^{A_0+4}$, fix an integer
$p\ge12$, choose $\epsilon$ with $2p\epsilon\le1/2$, then $\rho$ with
$e^\rho-1<\epsilon$, then $c_Z$ small and $C$ large as required below, and
finally $B$ larger than $\rho+3$, at least $C+3$ (so that the windows of
$(C+1)w$ labels next to $k$ used in the proof of Lemma~\ref{lem:encounters}
lie in $[1,m]$ for every bulk $k$), and large enough that the thresholds
$t_-=a/\theta_k$ and $t_+=A/\theta_k$ lie in the range of
Lemma~\ref{lem:centring} for every bulk $k$.

\emph{Deterministic proxies.} The thresholds $t_\pm$ have log-times
$d(k-1)\pm(A_0+4)$, so by Lemma~\ref{lem:centring} the expected counts
$\E N(t_-)\le k-3w$ and $\E N(t_+)\ge k+3w$, with variances $O(w)$. Except
with probability $Ce^{-cw}$ (Lemma~\ref{lem:bernoulli}) both $T_{(k)}$ and
$T_{(k+1)}$ lie in $[t_-,t_+]$, so $a\le\theta_k\tau\le A$ for both squares.
On this event:
\begin{align*}
\#\{\text{early holes}\}&\le S_1:=\sum_{i>k}\ind{T_i\le t_+},\\
\theta_k^{-1}\sum_{\text{early kept heads}}\theta_i&\le S_2:=\sum_{i\le k}\frac{\theta_i}{\theta_k}\ind{T_i>t_-},\\
\sum_{\text{late holes}}e^{\epsilon\theta_kt_j}&\le S_3:=\sum_{i\le k}e^{\epsilon\theta_kT_i}\ind{T_i\ge t_-},
\end{align*}
since early holes are owned by labels $i>k$ with $T_i\le T_{(k)}$, early kept
heads are labels $i\le k$ with $T_i>T_{(k)}$, and late holes are owned by
labels $i\le k$ with $T_i\ge T_{(k+1)}$. Each $S_l$ is a sum of independent
terms. Their means are $O(w)$, and the sums over $i$ of the $q$-th moments
of the summands, $q\le2p$, are $O_p(w)$: for $S_1$ this is the geometric sum
$\sum_{i>k}Ae^{-d(i-k)}$; for $S_2$ the factor $z=\theta_i/\theta_k=e^{d(k-i)}$
is geometric and $\Pr(T_i>t_-)=e^{-az}$; for $S_3$, with $Y=\theta_kT_i\sim\Exp(z)$,
$z\ge1$ and $q\epsilon\le1/2$,
\[
\E\bigl[e^{q\epsilon Y}\ind{Y\ge a}\bigr]=\frac{z}{z-q\epsilon}e^{-(z-q\epsilon)a}\le2e^{-az/2},
\]
again summable geometrically. In the expansion of the centred $2p$-th moment
of each $S_l$, only terms in which every index occurs at least twice survive;
grouping them by the number $r\le p$ of distinct indices gives a bound
$C_pw^p$. Choosing $C$ larger than the means divided by $w$ plus one, each
of the three conditions fails with probability at most $C_pw^{-p}$. We call
the union of these failures and of the threshold failure the \emph{proxy
failure} at $k$; off it,~\eqref{eq:E} and~\eqref{eq:L} hold.

\emph{Short intervals.} For $N\le w^3$ the union bound gives
$\Pr(\text{some proxy failure})\le C_pNw^{-p}$.

\emph{Long intervals.} Let $N>w^3$ and $R=\lceil C_Rw\log(N+w+2)\rceil$. In
the proxies at cut $k$ replace the contribution of every label with
$|i-k|>R$ by its typical value: indicators $\ind{T_i\le t_\pm}$ by $0$ for
$i>k+R$ and by $1$ for $i<k-R$, and the indicators $\ind{T_i>t_-}$,
$\ind{T_i\ge t_-}$ by $0$ for $i<k-R$. This changes nothing unless a far clock
lies on the wrong side of a threshold. By~\eqref{eq:gumbel-tails}, the
probability of that is at most $\sum_{i>k+R}Ae^{-d(i-k)}+\sum_{i<k-R}\exp(-ae^{d(k-i)})\le Cwe^{-cR/w}$
per cut. Choosing $C_R$ large makes the total over the interval at most
$(N+w)^{-4}$. The truncated proxy at $k$ depends only on the clocks with
$|i-k|\le R$, so within one residue class modulo $h_R=2R+1$ the truncated
proxy failures are independent, each of probability at most $C_pw^{-p}$
after adjusting constants. If more than $\delta N/(2w)$ truncated failures
occur, some class has at least $\delta N/(2wh_R)$ of them among at most
$2N/h_R$ cuts. By Lemma~\ref{lem:bernoulli} (second bound) and a union over
the $h_R$ classes, the probability that more than $\delta N/(2w)$ proxy
failures occur is at most
\begin{equation}\label{eq:long1}
Cw\log(N+w+2)\exp\Bigl(-\frac{c_\delta N\log w}{w^2\log(N+w+2)}\Bigr)+(N+w)^{-4}.
\end{equation}

\emph{The conditional condition on $Z_k$.} Let $B_k$ be the event
$\{Z_k<c_Zw\}\cap\{\tau\ge a/\theta_k\}$. If $\tau\ge a/\theta_k$ and $E_i<a$
for a label $i$ of the window, then $T_i=E_i/\theta_i<a/\theta_k\le\tau$, so
$i$ is counted in $Z_k$. Hence $B_k\subset D_k$, where $D_k$ is the event
that fewer than $c_Zw$ of the $\lfloor\rho w\rfloor$ independent variables
$E_i$ of the window are below $a$. For $c_Z$ small, $\Pr(D_k)\le e^{-cw}$,
and events $D_k$ with disjoint windows are independent. The event $B_k$ is
observed after at most $h_0=\lceil\rho w\rceil+2$ further enlargements of the
late square: by then the window lies inside the square, and for each of its
labels it is known whether it owned a rank of the original square; not
owning one is the event $T_i<\tau$, since equality holds only for the owner
of rank $k+1$, which is kept. The condition $\tau\ge a/\theta_k$ is already
observed at $k$. Let $b_k=\E(\one_{B_k}\mid\text{observation at }k)$. Off the
proxy failure at $k$, the condition on $Z_k$ fails exactly when $b_k>1/4$.
By Markov's inequality $\Pr(b_k>1/4)\le4e^{-cw}$, so the short-interval
union bound applies to these failures as well.

For $N>w^3$ split the steps into residue classes modulo $h_0$ in the order
of enlargement. If more than $\delta N/(2w)$ steps have $b_k>1/4$, some
class has $\sum b_k\ge u:=\delta N/(8wh_0)$. Along a class, $\one_{B_k}$ is
observed before the next $b$ is evaluated, and with $\gamma_0=1-e^{-1}$,
\[
\E\bigl[e^{\gamma_0b_k-\one_{B_k}}\bigm|\text{observation at }k\bigr]
=e^{\gamma_0b_k}\bigl(1-\gamma_0b_k\bigr)\le1,
\]
so the products form a supermartingale. Hence the probability that
$\sum b_k\ge u$ while $\sum\one_{B_k}\le\gamma_0u/2$ is at most
$e^{-\gamma_0u/2}$. The probability that $\sum\one_{B_k}>\gamma_0u/2$ is at
most that of the same event for the independent indicators $\one_{D_k}$,
which have means at most $e^{-cw}$; by Lemma~\ref{lem:bernoulli} this is at
most $e^{-c_\delta u}$ for $w$ large. A union over the $h_0$ classes gives
\begin{equation}\label{eq:long2}
Cw\exp(-c_\delta N/w^2).
\end{equation}
The enlargements needed to observe $B_k$ exist because $B>\rho+3$. For the
joint filtration of two independent maps, given both observations each copy's
clocks have almost surely the conditional law given that copy's own
observation, independently of the other copy. A joint step is irregular only
if one of its components is, so $J_N>\delta N/w$ forces more than
$\delta N/(2w)$ irregular steps in one component; the bounds above, applied
to each component with $\delta/2$ in place of $\delta$, give the same
estimates with $p_w$ doubled.

\emph{Summation.} Let $p_w(N)=C_pNw^{-p}$ for $N\le w^3$ and the sum of
\eqref{eq:long1} and~\eqref{eq:long2} for $N>w^3$. The short range
contributes $O(w^{6-p})$. For $N>w^3$ put $x=N/w^2\ge w$; then
$\log(N+w+2)\le C(\log w+\log x)$, the prefactor in~\eqref{eq:long1} is at
most $Cx(1+\log x)$, and its exponent is at least $c_\delta\sqrt x$ in
absolute value; \eqref{eq:long2} is at most $Cxe^{-c_\delta x}$. These are
integrable in $x$ on $[1,\infty)$, and summing over $N$ with spacing
$1/w^2$ in $x$ gives $O_\delta(w^2)$. Replacing $N$ by $M\in[N/2,N]$ only
changes constants, treating $N$ within a factor two of $w^3$ by both
estimates.
\end{proof}

\subsection{Forward survival}

\begin{lemma}[Forward survival, fast first]\label{lem:forward}
Let $\sigma$ be the fast-first permutation of $[n]$, $w$ larger than a
suitable constant, and $M_s=\max C_s$. There are numbers $\phi_w(L)$,
depending only on $w$ and $L$, with
\[
\Pr(M_s-s\ge L)\le\phi_w(L)\quad\text{for all }n\text{ and }s\text{, with }d=1/w,
\qquad\sum_{L\ge1}\phi_w(L)\le Cw^2 .
\]
Consequently $\E|C_s|\le Cw^2$ for all $n$ and $s$.
\end{lemma}

\begin{proof}
In the early square $[k]$ with $k\ge s$, the path containing $s$, if open,
has a kept head and its tail is a hole: following edges backwards from $s$
inside the square ends at a kept rank whose owner is not kept. At a regular
bulk step the path closes when the new label $k+1$ owns its tail hole and its
head owns the new rank $k+1$. By Lemma~\ref{lem:encounters}(2) the first has
conditional probability at least $c/w$; conditionally on the injection, which
decides the first event, the second has probability at least $c/w$ by
Lemma~\ref{lem:encounters}(1). So the closure probability is at least
$c'/w^2$. Closed paths stay closed.

Start at the first bulk step $k_0\ge s$. Let $O_k$ be the indicator that the
path of $s$ is open in the square $[k]$, and let $f_k=1-c'/w^2$ if step $k$
is regular and $f_k=1$ otherwise; $f_k$ is determined by the observation at
$k$. Then $\E(O_{k+1}\mid\text{observation at }k)\le f_kO_k$, so
$O_k/\prod_{k_0\le l<k}f_l$ is a nonnegative supermartingale with initial
value at most one. Fix $\delta=\frac12$ in Lemma~\ref{lem:irregular}; the
section's cutoff on $w$ is taken at least $w_0(\frac12)$. Over $N$ bulk
steps, on the event $J_N\le\delta N/w$ the
product is at most $(1-c'/w^2)^{N(1-\delta/w)}\le e^{-c''N/w^2}$, so
\[
\Pr(\text{open after }N\text{ bulk steps})\le e^{-c''N/w^2}+p_w(N).
\]
If $M_s\ge s+L$ (and $s+L\le n$), the path of $s$ is still open in the square
$[s+L-1]$. At most $2Bw+O(1)$ steps between $s$ and $s+L-1$ are outside the
bulk. For $L>4Bw+O(1)$ this leaves a run of $N\in[L/2,L]$ consecutive bulk
steps, and we may take
$\phi_w(L)=e^{-c''L/(2w^2)}+\sup_{M\in[L/2,L]}p_w(M)$; for smaller $L$ take
$\phi_w(L)=1$. The sum over $L$ is $O(w^2)$ by Lemma~\ref{lem:irregular}.

For the expectation, the labels $i\ge s$ in $C_s$ number at most
$M_s-s+1$. A label $i<s$ in $C_s$ has $M_i-i\ge s-i$. Hence
$\E|C_s|\le1+\sum_{L\ge1}\phi_w(L)+\sum_{i<s}\phi_w(s-i)\le Cw^2$.
\end{proof}

\section{Lower bounds}\label{sec:lower}

\begin{lemma}[Bounded spectrum]\label{lem:bounded-spectrum}
For every $D_0<\infty$ there is $c(D_0)>0$ such that $\E|C_s|\ge c(D_0)n$ for
all $s$, both arrangements, and all $n,d$ with $D\le D_0$.
\end{lemma}

\begin{proof}
Rescale time so that all rates lie in $[1,e^{D_0}]$. Fix an absolute $L$ with
$e^{-L}<1/8$ and use the two intervals $[0,L]$ and $(L,\infty)$. Reveal the
ordered times, the memberships, and the assignments of all labels with
clocks above $L$; then $[0,L]$ is a single matching with switch bound
$K=\exp(Le^{D_0})$. A label is in a closed component after the first stage
only if its own edge was revealed, which has probability at most $e^{-L}$.
So for any labels $s,t$, both lie in open paths with probability at least
$3/4$. If their paths coincide they end in the same cycle; otherwise
Lemma~\ref{lem:final}(b) joins them with conditional probability at least
$1/(1+K)$. Hence $\Pr(t\in C_s)\ge3/(4(1+K))$ for every $t$, and summing
over $t$ gives the claim.
\end{proof}

\begin{lemma}[Local bands]\label{lem:bands}
There are absolute constants $c>0$ and $W_0<\infty$ such that for all
$w\ge W_0$, $D\ge20$ and every label $s$, in either arrangement, there are at
least $c\min(n,w^2)$ labels $t$ with $\Pr(t\in C_s)\ge c$.
\end{lemma}

\begin{proof}
The idea is to run the exposure of Section~\ref{sec:pd} on a band of
log-times of length about $\gamma w$ around the relevant coordinates of $s$,
with everything outside the band revealed first. The closure bounds then sum
to about $e^{H}\gamma$, which is small for small $\gamma$, and the final core
joins $s$ with any $t$ of the band with probability bounded below.

\emph{Constants.} Fix $H$ an absolute constant large enough that the witness
and exception estimates of Lemmas~\ref{lem:bins} and~\ref{lem:external} hold,
and that $e^{-c_1H}<1/32$. These estimates apply equally to unit bins and to
bins of log-length in $[6,8)$ translated anywhere in $[0,D]$. Then fix a
small $\gamma>0$, depending only on $H$, as specified at the end, and put
$L=\lfloor\gamma w\rfloor$. Increase $W_0$ so that $L$ exceeds every fixed
margin needed below.

\emph{Choice of bands.} Each vertex $v$ has two log-time coordinates: its
rank coordinate $d(v-1)$, near which the time of its incoming edge lies, and
its clock coordinate $\eta_v$, near which its own clock lies. For fast first
both equal $d(v-1)$; for fast last they are $d(v-1)$ and $D-d(v-1)$.

If $D\le8L$, use the full band $[0,D]$ with the early and late bins
attached, as in Section~\ref{sec:pd}, finishing with its central interval.
Every label $t$ is admissible.

If $D>8L$, put $v=d(s-1)$.
\begin{itemize}[leftmargin=2em]
\item \emph{Fast first.} Use the single band $[a_0,a_0+2L]$ with
$a_0=\max(0,\min(v-L,D-2L))$. Attach the early bin if $a_0=0$, and the late
bins and extreme suffix if $a_0+2L=D$. Admissible labels $t$ have $d(t-1)$
in the middle half of the band. Then $s$ is at log-distance at least $L$ from
every endpoint of the band that is not $0$ or $D$ (an \emph{artificial}
endpoint), and each admissible $t$ is at distance at least $L/2$.
\item \emph{Fast last.} Let $u=\min(v,D-v)$.
\begin{itemize}
\item If $u\le L$, use $[0,2L]$ and its reflection $[D-2L,D]$, with both
attachments; admissible $t$ have $d(t-1)\in[L/2,L]$.
\item If $L<u<D/2-L$, use $[u-L/2,u+L/2]$ and its reflection
$[D-u-L/2,D-u+L/2]$ about $D/2$; admissible $t$ have
$d(t-1)\in[u-L/4,u+L/4]$.
\item If $u\ge D/2-L$, use the single central band $[D/2-2L,D/2+2L]$;
admissible $t$ have $d(t-1)\in[D/2-L,D/2+L]$.
\end{itemize}
Since reflection exchanges the two coordinates of a vertex, both
coordinates of $s$ and of every admissible $t$ lie in the chosen bands, at
log-distance at least $L/4$ from their artificial endpoints.
\end{itemize}
When $D>8L$ the admissible set has at least $cwL\ge c\gamma w^2/2$ elements;
when $D\le8L$ it has $n$. Since $\gamma$ is an absolute constant, in either
case there are at least $c'\min(n,w^2)$ admissible labels.

\emph{Initial revelation.} Reveal the ordered times and memberships, the
assignments of all clocks outside the chosen bands and their attachments, the
extreme suffix when the late attachment is used, and the exceptional
assignments in the remaining bins. For $s$ and for each admissible $t$, the
probability that its own edge is revealed at this stage is at most
\[
e^{-L/4}+e^{-\exp(L/4)}+e^{-X}+e^{-c_1H}.
\]
Indeed, at an artificial endpoint the margin is at least $L/4$ in log-time,
and $G=\log E$ has the tails~\eqref{eq:gumbel-tails}; at a physical endpoint
the attachment contains the whole tail of times except the extreme suffix,
of probability at most $e^{-X}$; and exceptions have probability at most
$e^{-c_1H}$. A label is initially in a closed component only if its own edge
is revealed.

\emph{Order of exposure.} Expose the late attachment from high times down,
then the early attachment if present. In each band, remove unit bins in
pairs from its two ends, as in Section~\ref{sec:pd}, until a central log span
of length in $[6,8)$, the \emph{core}, remains. With two reflected bands,
proceed one layer of four bins at a time (the two end bins of each band), in
any order within a layer. Each bin has the deterministic rank interval $J_I$
of Lemma~\ref{lem:bins}. A rank $j\in J_I$ serves as a witness if its label's
clock lies in a unit window in the still unexposed interior after the current
layer, at log-distance between one and three inward from the corresponding
boundary bin: for fast first on the same side of the same band; for fast
last on the reflected side, which with two bands is the inward side of the
reflected boundary bin in the other band. All four windows of a layer lie
outside the four bins being exposed and inside the retained interior. For the
attachments use the windows of Lemma~\ref{lem:external}: for example, for a
late attachment with fast last the window $[-2,-1]$ lies in the early
attachment, which is still unexposed; for an early attachment with fast last
the window $[D-2,D-1]$ lies in the retained high band; the fast-first windows
lie in the retained adjoining band. The rank placement, witness
probabilities, removal of exceptional targets and the measurable good event
are then exactly as in Lemmas~\ref{lem:bins} and~\ref{lem:external}. The
number of bins involved is $O(L+\log w)$, so the union of the failure
probabilities tends to zero as $w\to\infty$, uniformly in $n$, $d$ and $s$.

\emph{Two cores.} With two reflected bands, expose the higher-time core as a
block before completing the lower one. For its ranks use the deterministic
interval $J_I$ of Lemma~\ref{lem:bins} for a log bin of length in $[6,8)$.
The labels of these ranks have clock coordinates at bounded log-distance from
every time of the lower core, so requiring the clock to lie in a fixed
interior unit interval of the lower core has probability bounded below and
gives bounded $E_j$. This yields at least $cw$ external slots for the upper
core. With one core this step is absent.

\emph{Closure bounds.} There are at most $C(L+1)$ unit bins, with
$\sum1/m_I\le C(L+1)/w$, and the attachments add at most
$C\log w/\sqrt w$; an upper core adds $C/w$. These constants do not depend
on $\gamma$. (The threshold $W_0$ does: the witness and exception estimates
are summed over $O(L+\log w)$ bins with $L=\lfloor\gamma w\rfloor$. This is
consistent with the order of choice $H$, then $\gamma$, then $W_0$.) By Lemma~\ref{lem:block} with $K=e^H$, on the good event the
probability that the path of a marked label closes after the initial
revelation and before the last core is completed is at most
\[
Ce^{H}\Bigl(\frac{L+1}{w}+\frac{\log w}{\sqrt w}\Bigr)\le
Ce^H\Bigl(\gamma+\frac2w+\frac{\log w}{\sqrt w}\Bigr).
\]
Choose $\gamma$ so that $Ce^H\gamma<1/32$, and increase $W_0$ so that the
total failure probability for $s$ and $t$ together, including the initial
closures and the failure of the good event, is below $1/2$.

\emph{Joining.} Conditionally on both paths being open when the last core is
reached, the last core is a single block with switch bound $e^H$. If the
paths of $s$ and $t$ are distinct, Lemma~\ref{lem:final}(b) puts them in the
same cycle with conditional probability at least $1/(1+e^H)$; if they
coincide this is automatic. Hence $\Pr(t\in C_s)\ge1/(2(1+e^H))$ for every
admissible $t$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:scale}]
If $D\le20$, Lemma~\ref{lem:bounded-spectrum} gives
$\E|C_s|\ge c(20)n\ge c(20)\min(d^{-2},n)$. If $D>20$ and $w\ge W_0$,
Lemma~\ref{lem:bands} gives $\E|C_s|\ge c^2\min(n,w^2)$. If $w<W_0$, then
$\min(d^{-2},n)\le W_0^2$, and $|C_s|\ge1$.
\end{proof}

\section{The fast-last upper bound}\label{sec:fastlast}

\subsection{A two-colour permutation}
The construction of this section is drawn in Figure~\ref{fig:squares}
(right).

\begin{lemma}[The two-colour law]\label{lem:twocolour}
Consider $2m$ vertices $(A,i),(B,i)$, $1\le i\le m$, the \emph{layer} of
both being $i$. Let $U,V$ be independent fast-first Luce permutations of
$[m]$ with the same $d$, and put the edges
\[
(B,i)\longmapsto(A,U(i)),\qquad(A,i)\longmapsto(B,r_mVr_m(i)),\qquad r_m(i)=m+1-i .
\]
For a marked vertex $s$ in layer $i$ let $M^{\mathrm{aux}}_s$ be the largest
layer in its cycle. For $w$ larger than a suitable constant there are numbers
$\psi_w(L)$ with
\[
\Pr(M^{\mathrm{aux}}_s-i\ge L)\le\psi_w(L)\quad\text{for all }m,\ d,\ s,
\qquad\sum_{L\ge1}\psi_w(L)\le Cw^2,
\]
and $\E|C^{\mathrm{aux}}_s|\le Cw^2$.
\end{lemma}

\begin{proof}
\emph{The filtration.} Grow the kept set by whole layers: after $j$ steps the
kept vertices are the layers $[j]$ on both sides. The observation of $U$ is
then its early square at $j$. In its own indices, $V$ maps
$r_m(i)\mapsto V(r_m(i))$, and layers $[j]$ correspond to indices
$[m-j+1,m]$, so the observation of $V$ is its late square at $k=m-j$. The two
observations are independent, although the paths formed by the revealed
edges use both maps. Regularity of a step refers to the joint filtration of
Lemma~\ref{lem:irregular}. At step $j\to j+1$ the new vertices are $(A,j+1)$
and $(B,j+1)$; in $U$ the new label is $(B,j+1)$ and the new rank $(A,j+1)$,
and in $V$ the new label is $(A,j+1)$ and the new rank $(B,j+1)$.

\emph{States.} Edges always go between the two sides. An open path is in
\emph{state $0$} if its head and tail are on the same side, and in
\emph{state $1$} otherwise.

In state $0$, say with head and tail on side $A$ (the case $B$ is
symmetric), the only new edges that can touch the path are: the head's edge
to the new vertex $(B,j+1)$, which is the event that this head of $V$ owns
the new rank of $V$; and the edge from $(B,j+1)$ to the tail, which is the
event that the new label of $U$ owns this hole of $U$. Both use the new
vertex on the opposite side, they concern the independent maps $V$ and $U$,
and their intersection closes the path. If neither occurs, no newly revealed
edge touches the path. By Lemma~\ref{lem:encounters}(1),(2), at a regular
step their probabilities $p_1,p_2$ are at least $c/w$, and so
\begin{equation}\label{eq:p1p2}
p_1p_2\ge\frac c{w}\max(p_1,p_2)\ge\frac{c}{2w}(p_1+p_2-p_1p_2),\qquad
p_1p_2\ge\frac{c^2}{w^2}.
\end{equation}

In state $1$, let $H$ be the side of the head and $J$ the other side, which
carries the tail. Consider the following event. In the map from side $H$ to
side $J$: the new $H$ vertex owns no hole of the previous square, and the
current head owns the new $J$ vertex. In the map from $J$ to $H$: the new $J$
vertex has its image outside the enlarged square. The first requirement has
probability at least $c$ by the last statement of
Lemma~\ref{lem:encounters}; conditionally on any injection with this
property the second has probability at least $c/w$ by
Lemma~\ref{lem:encounters}(1); and the third, in the other, independent map,
has probability at least $c$ by Lemma~\ref{lem:encounters}(3). On this event
the old tail receives no new incoming edge, because the new $H$ vertex owns
no old hole and the new $J$ vertex is taken by the head, while the new $J$
vertex becomes the head. Both ends are then on side $J$: the path moves to
state $0$. This has probability at least $c'/w$.

\emph{Potential.} Give a closed path potential $0$, state $0$ potential $1$
and state $1$ potential $1+\kappa/w$, with $0<\kappa<c/4$. At a regular step
from state $0$, the potential can increase only through an incidence, and by
at most $\kappa/w$, while closure removes $1$; by~\eqref{eq:p1p2},
\[
\E[\Phi_{\text{new}}]\le1-p_1p_2+\frac\kappa w(p_1+p_2-p_1p_2)
\le1-p_1p_2\Bigl(1-\frac{2\kappa}{c}\Bigr)\le1-\frac{c^2}{2w^2}.
\]
From state $1$ the potential never exceeds $1+\kappa/w$, and the event above
lowers it by $\kappa/w$ with probability at least $c'/w$. So at a regular
step the expected potential is at most $(1-c_0/w^2)$ times its current value,
for an absolute $c_0>0$. At an irregular step it is at most $(1+\kappa/w)$
times its current value. Closed paths stay closed.

\emph{Conclusion.} Dividing the potential by the product of these predictable
factors gives a nonnegative supermartingale, as in Lemma~\ref{lem:forward}.
Over $N$ bulk steps with $J\le\delta N/w$ irregular ones, the product is
\[
(1-c_0/w^2)^{N-J}(1+\kappa/w)^J
\le (1-c_0/w^2)^{N(1-\delta/w)}(1+\kappa/w)^{\delta N/w}
\le e^{-c_0N/(2w^2)},
\]
for $\delta$ sufficiently small (a fixed number) and the fixed large-$w$
cutoff, at least $w_0(\delta)$ of Lemma~\ref{lem:irregular}, sufficiently
large. The last inequality follows from $\log(1-x)\le-x$ and
$\log(1+x)\le x$. The initial
potential is at most $2$, so the probability that the path is still open is
at most $2e^{-c_0N/(2w^2)}+p_w(N)$. A cycle reaches layer $i+L$ only if the
path of $s$ is open after step $i+L-1$. Skipping the at most $2Bw+O(1)$
non-bulk steps and using Lemma~\ref{lem:irregular} as in
Lemma~\ref{lem:forward} gives $\psi_w$. For the expected length, there are at
most two vertices per layer at or beyond $i$, and a vertex of an earlier
layer $i'$ in the cycle has its own maximal layer at least $i$; summing the
envelope over earlier layers, two vertices per layer, gives
$\E|C^{\mathrm{aux}}_s|\le Cw^2$.
\end{proof}

\subsection{Comparison}

\begin{lemma}[Comparison with the two-colour law]\label{lem:comparison}
Let $\sigma$ be the fast-last Luce permutation of $[n]$, $n\ge2$, with
$0<d\le1$; write $n=2m$ or $n=2m+1$, and give the labels $i$ and $n+1-i$,
$1\le i\le m$, the layer $i$. There is a coupling of $\sigma$ with a
permutation $\sigma^{\mathrm{aux}}$ of $[n]$, called the \emph{auxiliary
permutation}, which has the law of the two-colour permutation of
Lemma~\ref{lem:twocolour} on the layers $[m]$ and fixes the middle label
$m+1$ when $n$ is odd, and with a random integer $M\in[0,m]$, the
\emph{band width}, such that the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\sigma$ and $\sigma^{\mathrm{aux}}$ give the same owner to every rank
outside the band of the innermost $M$ layers, that is outside the ranks
$(m-M,n-m+M]$, and outside the middle rank.
\item There are absolute constants $C_0,c,C$ such that, for all $w\ge1$,
\begin{equation}\label{eq:M-tail}
\Pr(M>L)\le\min\bigl(1,Cwe^{-cL/w}+Ce^{-cL}\bigr),\qquad C_0w\le L<m .
\end{equation}
\item Let $Q$ be the union of the cycles of $\sigma^{\mathrm{aux}}$ that meet
the band of the innermost $M$ layers, together with the middle label if
present. Every cycle of $\sigma$ is either a cycle of $\sigma^{\mathrm{aux}}$
disjoint from $Q$ or a subset of $Q$. In particular every point of $[n]$ in
an odd cycle of $\sigma$ lies in $Q$.
\item For $w$ larger than a suitable constant, $\E|Q|\le Cw^2$ and
$\E|C_s|\le Cw^2$ for all $n$ and $s$.
\end{enumerate}
\end{lemma}

Parts (a)--(c) hold for every $w\ge1$; only part (d) needs $w$ large. They
are used again in the proofs of Proposition~\ref{prop:odd},
Lemma~\ref{lem:supply},
Theorem~\ref{thm:window}, Theorem~\ref{thm:tail},
Corollary~\ref{cor:odd-tail} and Lemma~\ref{lem:lb-w2}; part (d), with its
large-$w$ threshold, enters the assembly of the upper bound in
Theorem~\ref{thm:scale} (Section~\ref{sec:assembly}).

\begin{proof}
\emph{The coupling.} Write $n=2m$ or $n=2m+1$. Let side $A$ be the lower $m$
labels, $(A,i)=i$, and side $B$ the upper $m$ labels listed downwards,
$(B,i)=n+1-i$; if $n$ is odd, the middle label $m+1$ is left over. Using the
actual clocks, order the $B$ clocks among themselves and send the $B$ labels
to the lowest $m$ ranks in that order, and order the $A$ clocks among
themselves and send the $A$ labels to the highest $m$ ranks in that order;
the middle label, if present, is a fixed point. With the fast labels last,
$(B,i)$ has rate proportional to $e^{-d(i-1)}$, so the $B$ clocks form a
fast-first family in the listing $(B,1),(B,2),\dots$; this gives
$(B,i)\mapsto(A,U(i))$ with $U$ fast first. The rate of $(A,i)$ is
proportional to $e^{-d(m-i)}=e^{-d(r_m(i)-1)}$, so its within-$A$ rank is
$V(r_m(i))$ with $V$ fast first, and the physical rank $n-m+V(r_m(i))$ is the
vertex $(B,r_mVr_m(i))$. The two clock groups are independent, so this
auxiliary permutation has exactly the law of Lemma~\ref{lem:twocolour}.

\emph{The disagreement band: parts (a) and (b).} The innermost $L$ layers
occupy the physical ranks $(m-L,n-m+L]$. Let $M$ be the smallest
$L\in[0,m]$ such that the actual and auxiliary permutations give the same
owner to every rank outside these innermost $L$ layers and the middle rank;
$L=m$ qualifies, since then only the middle rank lies outside. These bands
are nested, and (a) holds by the definition of $M$. We
prove~\eqref{eq:M-tail} for every $w\ge1$; the argument uses only
Lemmas~\ref{lem:centring} and~\ref{lem:bernoulli} and geometric sums, and
no large-$w$ estimate. Let $\theta_{B,\mathrm{slow}}$ be the smallest $B$ rate and
$t_B=e^{-dL/2}/\theta_{B,\mathrm{slow}}$; in the normalised $B$ spectrum this
is log-time $d(m-1)-dL/2$. By Lemma~\ref{lem:centring} the expected number of
$B$ clocks finished by $t_B$ is $m-L/2+O(w)$, with variance $O(w)$, so for
$L\ge C_0w$ fewer than $m-L$ of them have finished with probability at most
$Ce^{-cL}$. All non-$B$ rates, the middle one included, sum to at most
$Cw\theta_{B,\mathrm{slow}}$ by the geometric series, so some non-$B$ clock
finishes before $t_B$ with probability at most $Cwe^{-dL/2}$. Outside these
events the first $m-L$ ranks are owned by $B$ labels in their clock order, in
both permutations. Symmetrically, let $\theta_{A,\mathrm{fast}}$ be the
largest $A$ rate and $t_A=e^{dL/2}/\theta_{A,\mathrm{fast}}$. The expected
number of $A$ clocks finished by $t_A$ is $L/2+O(w)$, so more than $L$ of
them have finished with probability at most $Ce^{-cL}$. Every non-$A$ rate
is at least $\theta_{A,\mathrm{fast}}$ and they increase geometrically, so
some non-$A$ clock is still running at $t_A$ with probability at most
$\sum_{j\ge0}\exp(-e^{dL/2}e^{dj})\le Cw\exp(-ce^{dL/2})$. Outside these
events the last $m-L$ ranks agree. The two selected log-times lie within the
half spectra because $C_0w\le L<m$; when $m$ is small the bound is trivial.
This gives~\eqref{eq:M-tail}, and in particular
$\E M\le C_0w+\sum_L\min(1,Cwe^{-cL/w}+Ce^{-cL})\le Cw\log(w+2)\le C'w^2$.

\emph{Affected cycles: part (c).} Removing all edges whose target lies in
the band or is the middle rank leaves the same graph for the actual and the
auxiliary permutation, by (a). In that graph the auxiliary cycles avoiding
the band and the middle label are intact cycles, and all other vertices lie
on paths contained in $Q$. The actual permutation completes these paths in
some way; hence every actual cycle is either an intact auxiliary cycle
disjoint from $Q$ or a subset of $Q$. Every edge of $\sigma^{\mathrm{aux}}$
other than the middle fixed point joins side $A$ to side $B$, so its cycles
other than the middle one are even, and the middle label lies in $Q$. Hence
every odd cycle of $\sigma$ is a subset of $Q$. Consequently
\[
\E|C_s|\le\E|C^{\mathrm{aux}}_s|+\E|Q|,
\]
with the middle label counted as an auxiliary cycle of size one.

\emph{Bounding $Q$: part (d).} Let $v$ be a vertex in layer $i$ and $h=m-i$. The band
consists of the layers strictly greater than $m-M$. If $v\in Q$ then either
$M>h/2$ or the auxiliary cycle of $v$ reaches a layer greater than
$m-h/2$, so $M^{\mathrm{aux}}_v-i\ge\lfloor h/2\rfloor$. Hence
$\Pr(v\in Q)\le\Pr(M>h/2)+\psi_w(\lfloor h/2\rfloor)$, with the trivial bound
one for the few central vertices. Summing over layers, two vertices per
layer, and using~\eqref{eq:M-tail} and Lemma~\ref{lem:twocolour}, gives
$\E|Q|\le Cw^2$. No independence between $M$ and the auxiliary cycles is
needed. With Lemma~\ref{lem:twocolour} this gives $\E|C_s|\le Cw^2$.
\end{proof}

\section{Bounded width, odd cycles and assembly}\label{sec:assembly}

\subsection{Bounded width}

\begin{lemma}[Fixed-width upper bounds]\label{lem:fixed-width}
For each $w_*<\infty$ there is $C(w_*)<\infty$ such that $\E|C_s|\le C(w_*)$
for all $n$, all $s$, both arrangements and all $1\le w\le w_*$.
\end{lemma}

\begin{proof}
\emph{Preserving cuts, fast first.} For $1\le q<n$ let $\mathcal{P}_q$ be the
event that every label $i\le q$ has log-time below $u_q=d(q-1/2)$ and every
label $i>q$ has log-time above $u_q$. On $\mathcal P_q$ the first $q$
finishers are exactly the labels $[q]$, so $\sigma([q])=[q]$. A label at
distance $j\ge1$ from the cut (that is $i=q+1-j$ or $i=q+j$) violates its
requirement with probability $f_j$, where by~\eqref{eq:gumbel-tails}
\[
f_j\le\max\bigl(\exp(-e^{d(j-1/2)}),\,e^{-d(j-1/2)}\bigr).
\]
Since $d\ge1/w_*$, each $f_j$ is at most a constant less than one, and
$\sum_jf_j\le C(w_*)$. As the clocks are independent,
$\Pr(\mathcal P_q)\ge\prod_j(1-f_j)^2\ge p(w_*)>0$ uniformly in $q$, $n$ and
$d\in[1/w_*,1]$. Let $\mathcal P_q^R$ be the localised event that the labels
within distance $R$ of the cut meet their requirements, with no requirement
on the other labels; then
$\Pr(\mathcal P_q^R\setminus\mathcal P_q)\le\sum_{j>R}2f_j\le C(w_*)e^{-c(w_*)R}$.

\emph{Fast last.} Use~\eqref{eq:reflection}: the permutation is
$\sigma\circ r$ with $\sigma$ fast first. If $\sigma$ preserves both $[q]$ and
$[n-q]$, it preserves the complement $[n-q+1,n]$ of the latter, hence the
union $O_q=[q]\cup[n-q+1,n]$ of the outer $q$ positions on both sides. Since
$r$ also preserves $O_q$, so does $\sigma\circ r$, and its cycles cannot cross
the \emph{folded cut} between $O_q$ and its complement. We use the folded
layer index $\min(i,n+1-i)$.

\emph{No cut in a long interval.} Consider a run of $L$ consecutive cuts
(usual cuts for fast first, folded cuts for fast last). Let
$R=\lceil C_*\log(L+2)\rceil$, discard the at most $2R$ folded cuts nearest the
midpoint, and choose a grid of the remaining cuts with spacing at least
$2R+2$. Then the windows of labels checked by the localised tests at
different grid cuts, and at their reflected partners $n-q$, are disjoint. So
the localised tests at the grid cuts are independent, each succeeding with
probability at least $p(w_*)$ (fast first) or $p(w_*)^2$ (fast last, testing
$\mathcal P_q^R\cap\mathcal P_{n-q}^R$). There are at least $cL/\log(L+2)$
grid cuts for $L$ large. The probability that some localised success at a
grid cut is not a true preserving cut is at most $C(L+2)^{-4}$ for $C_*$
large. Hence the probability that no preserving cut lies in the run is at
most
\[
C(L+2)^{-4}+\exp\bigl(-cL/\log(L+2)\bigr),
\]
and for small $L$ we use the bound one. These numbers are summable in $L$,
with constants depending only on $w_*$.

\emph{Conclusion.} If the cycle of $s$ extends from the (usual or folded)
layer of $s$ to a layer $L$ steps further, no preserving cut separates those
layers; the envelope applies to the corresponding run of cuts, omitting a
bounded number of endpoints. As in Lemmas~\ref{lem:forward}
and~\ref{lem:twocolour}, summing the envelope over layers, with at most two
vertices per folded layer and the possible middle layer included, gives the
uniform bound.
\end{proof}

\subsection{Odd cycles}

\begin{proposition}\label{prop:odd}
For the fast-last permutation and each $d_*\in(0,1]$, the expected number of
points in odd cycles is bounded uniformly in $n$ and in $d\in[d_*,1]$. For $w$ larger than a suitable
constant it is at most $Cw^2$, uniformly in $n$.
\end{proposition}

\begin{proof}
Use the coupling of Lemma~\ref{lem:comparison}. By part (c) of that lemma
every point in an odd cycle lies in $Q$, so it suffices to bound $\E|Q|$.

For large $w$, Lemma~\ref{lem:comparison}(d) gives $\E|Q|\le Cw^2$. For
fixed $d$, the tail~\eqref{eq:M-tail}, which Lemma~\ref{lem:comparison}(b)
gives for every $w\ge1$, yields $\E M=O_d(1)$. For the auxiliary cycles,
note that the pair of fast-first maps $U,V$ has a common preserving folded
cut at layer $q$ whenever $U$ preserves $[q]$ and $V$ preserves
$[m-q+1,m]$: then $(B,[q])\mapsto(A,U([q]))=(A,[q])$ and
$(A,[q])\mapsto(B,r_mV([m-q+1,m]))=(B,[q])$. The two events are the natural
early and late cuts of independent maps, so their localised tests at grid
sites are independent by the window argument of
Lemma~\ref{lem:fixed-width}, applied to the two independent arrays. This
gives a summable forward envelope for $M^{\mathrm{aux}}_s$ with constants
depending on $d$, and the layer sum in the proof of
Lemma~\ref{lem:comparison} gives $\E|Q|=O_d(1)$.
The constants depend on $d$ only through the lower bound $d_*$, since
Lemma~\ref{lem:fixed-width} and the tail~\eqref{eq:M-tail} are uniform for
$w\le1/d_*$.
\end{proof}

\subsection{Parity limits}\label{ss:parity}
This subsection gives the proof of Theorem~\ref{thm:parity}. Fix $d>0$; the argument
does not use $d\le1$. Let $(E_i)_{i\in\mathbb Z}$ be independent standard
exponential variables, $G_i=\log E_i$ and $Y_i=di+G_i$. Almost surely the
$Y_i$ are distinct. For a finite integer interval $I=[b,c]$ put
\begin{equation}\label{eq:sigma-I}
\sigma_I(i)=b+\#\{j\in I:Y_j<Y_i\},\qquad i\in I,
\end{equation}
so that the rank slots of $\sigma_I$ carry the labels of $I$. Translating
labels and ranks together by $b-1$ turns $\sigma_I$ into the fast-first
permutation of $[|I|]$, since $Y_i-db=d(i-b)+G_i$, and does not change its
cycles. For $a\in\{0,\frac12\}$ let $r_a(i)=2a-i$, and put
\[
I^0_m=[-m,m],\qquad I^{1/2}_m=[1-m,m],\qquad \tau^a_m=\sigma_{I^a_m}\circ r_a .
\]
The interval $I^a_m$ has $n=2m+1$ points if $a=0$ and $n=2m$ if $a=\frac12$,
it is invariant under $r_a$, and after the translation $r_a$ becomes the
reversal $r$ of $[n]$. By~\eqref{eq:reflection}, $\tau^a_m$ is therefore,
after translation, a fast-last permutation of $[n]$. This is the coupling
of Theorem~\ref{thm:parity}(a): odd $n$ use $a=0$, even $n$ use $a=\frac12$,
and the label $i\in I^a_m$ is the centred label of $i+m+1-2a\in[n]$. In it,
the clock of the label $i$ of $\tau^a_m$, viewed as a fast-last
permutation, is $E_{r_a(i)}$; the coupling does not keep the clock of a
label fixed as $n$ changes.

\emph{Infinite cuts.} For $k\in\mathbb Z$ let $\mathcal P_k$ be the event
that $Y_i<d(k+\frac12)$ for every $i\le k$ and $Y_i>d(k+\frac12)$ for every
$i>k$. The labels $k-h$ and $k+1+h$, $h\ge0$, meet their requirements when
$G_{k-h}<d(h+\frac12)$ and $G_{k+1+h}>-d(h+\frac12)$, so by independence
\[
p_d:=\Pr(\mathcal P_k)=\prod_{h\ge0}\bigl(1-\exp(-e^{d(h+1/2)})\bigr)
\exp\bigl(-e^{-d(h+1/2)}\bigr),
\]
which does not depend on $k$. Each factor is positive, and
by~\eqref{eq:gumbel-tails} each falls short of one by at most
$2e^{-d(h+1/2)}$, which is summable in $h$; so $p_d>0$. Let
$\mathcal P^R_k$ be the localised event that the labels in
$[k-R+1,k+R]$ meet their requirements, with no requirement on the other
labels. Omitting requirements can only
increase the probability, and a union bound over the omitted labels gives
\begin{equation}\label{eq:spoil}
\Pr(\mathcal P^R_k)\ge p_d,\qquad
\Pr(\mathcal P^R_k\setminus\mathcal P_k)\le2\sum_{h\ge R}e^{-d(h+1/2)}
=C_de^{-dR},\qquad C_d=\frac{2e^{-d/2}}{1-e^{-d}} .
\end{equation}

\emph{Symmetric pairs of cuts.} Fix $a$. The claim of this step is that
almost surely there are arbitrarily large $q$ for which both $\mathcal P_q$
and $\mathcal P_{2a-q-1}$ occur. For $j\ge4$ let $q_j=2^j$, $\ell_j=2a-q_j-1$ and
$A_j=\mathcal P^j_{q_j}\cap\mathcal P^j_{\ell_j}$. The window
$[2^j-j+1,2^j+j]$ of $\mathcal P^j_{q_j}$ lies in $[1,\infty)$, and these
windows are pairwise disjoint for $j\ge4$, since $2^j-j+1>2^{j-1}+j-1$. The
window of $\mathcal P^j_{\ell_j}$ is the image of that of
$\mathcal P^j_{q_j}$ under $r_a$, and lies in $(-\infty,0]$. So all these
windows are pairwise disjoint, the events $A_j$ are independent, and
$\Pr(A_j)\ge p_d^2$. By the second Borel--Cantelli lemma infinitely many
$A_j$ occur, almost surely. By~\eqref{eq:spoil},
$\sum_j\Pr\bigl(A_j\setminus(\mathcal P_{q_j}\cap\mathcal P_{\ell_j})\bigr)\le
2C_d\sum_je^{-dj}<\infty$, so by the first Borel--Cantelli lemma only
finitely many of them are not genuine pairs of infinite cuts. Hence almost
surely infinitely many $j$ have $\mathcal P_{q_j}\cap\mathcal P_{\ell_j}$.
We use no independence between full infinite cut events. Intersecting the
two events of probability one, this holds for $a=0$ and $a=\frac12$ at
once, on the same family of clocks.

\emph{Stabilisation.} Fix $a$ and $q$ with $\mathcal P_q\cap\mathcal
P_{2a-q-1}$, and put $J=[2a-q,q]$, an $r_a$-invariant interval. Let $m\ge
q$, so that $J\subseteq I^a_m$, and split $I^a_m=J^-\cup J\cup J^+$ into its
part $J^-$ below $J$ and its part $J^+$ above $J$. By the two cuts, every $Y_i$
with $i\in J^-$ is smaller than every $Y_j$ with $j\in J$, and these are
smaller than every $Y_k$ with $k\in J^+$. So $\sigma_{I^a_m}$ maps $J^-$, $J$ and
$J^+$ onto themselves. For $i\in J$ the $|J^-|$ keys of $J^-$ lie below $Y_i$, and
$|J^-|$ is exactly the difference between the lowest labels of $J$ and of
$I^a_m$; so by~\eqref{eq:sigma-I}
\begin{equation}\label{eq:stable}
\sigma_{I^a_m}(i)=\sigma_J(i),\qquad i\in J,
\end{equation}
with no dependence on $m$. The reflection $r_a$ preserves $J$ and exchanges
$J^-$ and $J^+$, since $I^a_m$ and $J$ are both $r_a$-invariant. Hence
$\tau^a_m$ maps $J$ onto itself, where it equals $\sigma_J\circ r_a$, and
maps $J^-$ into $J^+$ and $J^+$ into $J^-$. Every cycle of $\tau^a_m$ outside $J$
alternates between $J^-$ and $J^+$ and is even. So for every $m\ge q$ the odd
cycles of $\tau^a_m$ are exactly the odd cycles of $\sigma_J\circ r_a$ on
$J$, which do not depend on $m$. This proves part (a).

Let $N_a$ be the smallest $q_j$, $j\ge4$, with $\mathcal P_{q_j}\cap
\mathcal P_{2a-q_j-1}$; it is almost surely finite. Let $(O^a,\Omega^a)$ be
the number of odd cycles of $\sigma_J\circ r_a$ on $J=[2a-N_a,N_a]$ and the
number of points in them, and let $\mu_{\rm odd}(d)$ and $\mu_{\rm even}(d)$
be the laws of $(O^0,\Omega^0)$ and $(O^{1/2},\Omega^{1/2})$. Under the
coupling, $(O_n,\Omega_n)=(O^a,\Omega^a)$ for $n=|I^a_m|$ whenever $m\ge
N_a$, so
\[
\TV\bigl(\mathcal L(O_n,\Omega_n),\mathcal L(O^a,\Omega^a)\bigr)
\le\Pr(N_a>m)\longrightarrow0 .
\]
For part (b), $O_n$ and $\Omega_n$ have the parity of $n$ for every $n$, so
$O^0$ and $\Omega^0$ are odd and $O^{1/2}$ and $\Omega^{1/2}$ are even,
almost surely.

\emph{The balanced rank map.} For $h\ge1$,
$\Pr(Y_{i+h}<Y_i)=\Pr(e^{dh}E_{i+h}<E_i)=1/(1+e^{dh})$, and the same holds
for $\Pr(Y_{i-h}>Y_i)$. So the two counts in the definition of $S_d(i)$ have
finite expectation, and they are finite almost surely, simultaneously for
all $i\in\mathbb Z$. Let $J=[2a-q,q]$ be as in the stabilisation step. By
the two infinite cuts no label outside $J$ is inverted with a label of $J$,
so for $i\in J$
\[
S_d(i)=i+\#\{j\in J:j>i,\ Y_j<Y_i\}-\#\{j\in J:j<i,\ Y_j>Y_i\}=\sigma_J(i),
\]
where the second equality uses $\#\{j\in J:j<i\}=i-(2a-q)$
in~\eqref{eq:sigma-I}. The successful intervals $J$ are nested, have
arbitrarily large $q$ and exhaust $\mathbb Z$, and on each of them $S_d$ is
the bijection $\sigma_J$ of $J$; so $S_d$ is a bijection of $\mathbb Z$. If
$q<q'$ are consecutive successful values, $[2a-q',q']\setminus[2a-q,q]$ is
the union of $[2a-q',2a-q-1]$ and $[q+1,q']$, each preserved by $S_d$ and
exchanged by $r_a$; so the cycles of $S_d\circ r_a$ there are finite and
even. Hence every cycle of $S_d\circ r_a$ is finite, all odd cycles lie in
$[2a-N_a,N_a]$, where $S_d\circ r_a=\sigma_J\circ r_a$, and their number and
total size are $(O^a,\Omega^a)$. This proves part (c). \qed

Both limit laws charge the smallest value their parity allows:
$\mu_{\rm even}(d)$ gives positive probability to
$(0,0)$, since on $\mathcal P_0$ the halves $i\le0$ and $i\ge1$ are preserved
by $S_d$ and exchanged by $r_{1/2}$; and $\mu_{\rm odd}(d)$ gives positive
probability to $(1,1)$, since $\mathcal P_{-1}\cap\mathcal P_0$, which asks
$G_0\in(-d/2,d/2)$ together with one-sided requirements on the other labels,
has positive probability by the product argument above, and on it $0$ is a
fixed point and every other cycle of $S_d\circ r_0$ is even. We do not
determine either law further.

\emph{The rate: part (d).} Write $\mathcal C^a_m$ for the collection of odd
cycles of $\tau^a_m$, in centred labels and with their cyclic order, and
$\mathcal C^a_\infty$ for that of $S_d\circ r_a$. For a slope $s>0$ let
$\mathcal P_k(s)$ and $\mathcal P^R_k(s)$ be the events $\mathcal P_k$ and
$\mathcal P^R_k$ defined with $s$ in place of $d$, that is with the
requirements $G_i<s(k-i+\frac12)$ for $i\le k$ and $G_i>-s(i-k-\frac12)$ for
$i>k$; so $\mathcal P_k=\mathcal P_k(d)$, and $p_s=\Pr(\mathcal P_k(s))$. For
fixed noise these requirements become weaker as $s$ grows, so
$\mathcal P_k(s)\subseteq\mathcal P_k(s')$ for $s\le s'$, as in the proof of
Proposition~\ref{prop:frozen}(b).

\emph{Step 1: one pair fixes all later sizes.} Suppose $\mathcal
P_q(d)\cap\mathcal P_{2a-q-1}(d)$ holds for some $q\ge1$, and put
$J=[2a-q,q]$. By the stabilisation step, for every $t\ge q$ the odd cycles
of $\tau^a_t$ are those of $\sigma_J\circ r_a$ on $J$. The two infinite cuts
also show that $S_d$ maps $(-\infty,2a-q-1]$, $J$ and $[q+1,\infty)$ into
themselves, hence onto themselves, since $S_d$ is a bijection; on $J$ it
equals $\sigma_J$ by the balanced-rank step, and $r_a$ exchanges the two
outer half-lines. So the odd cycles of $S_d\circ r_a$ are also those of
$\sigma_J\circ r_a$ on $J$, and $\mathcal C^a_t=\mathcal C^a_\infty$ for
every $t\ge q$. This holds for any such $q$, not only for the sparse values
$2^j$ used above.

From now on fix $0<\delta\le1$; in the end $\delta=\min(d,1)$. All cut
events in Steps~2--4 have slope $\delta$.

\emph{Step 2: contamination from all labels.} Put $V_i=|G_i|/\delta$, so
that $\Pr(V_i>u)\le2e^{-\delta u}$ for $u\ge0$
by~\eqref{eq:gumbel-tails}. Fix an integer $R\ge1$. For a run
$K=[u,v]$ of $H=v-u+1$ integer cut indices, call $k\in K$ \emph{remotely
contaminated} if some label outside $[k-R+1,k+R]$ violates its requirement
in $\mathcal P_k(\delta)$, and let $Y_K$ be the number of such $k$. We claim
\begin{equation}\label{eq:contamination}
\E e^{\delta Y_K/4}\le\exp\Bigl(\zeta\Bigl[H+2R+\frac2{e^\delta-1}\Bigr]\Bigr),
\qquad \zeta=2e^{2\delta}e^{-\delta R}.
\end{equation}
A label $i$ violating its requirement at $k$ has
$|G_i|\ge\delta|i-(k+\frac12)|$, so $|i-k|\le V_i+\frac12$; if it lies
outside the window, $|i-k|\ge R$, and always $|i-k|\ge\operatorname{dist}(i,K)$.
So with $b_i=\max(R,\operatorname{dist}(i,K))$ and $U_i=(V_i+2-b_i)_+$, the
number of cuts that $i$ contaminates is at most
$2(\lfloor V_i+\frac12\rfloor-b_i+1)_+\le2U_i$, and $Y_K\le2\sum_{i\in\mathbb
Z}U_i$, counting a cut once for each witness. Since
$\Pr(U_i>x)\le2e^{2\delta}e^{-\delta b_i}e^{-\delta x}$ for $x\ge0$,
\[
\E e^{\delta U_i/2}=1+\frac\delta2\int_0^\infty e^{\delta x/2}\Pr(U_i>x)\dd x
\le1+2e^{2\delta}e^{-\delta b_i}.
\]
The $U_i$ are independent, so by monotone convergence
$\E e^{\delta Y_K/4}\le\prod_i(1+2e^{2\delta}e^{-\delta b_i})\le
\exp\bigl(2e^{2\delta}\sum_ie^{-\delta b_i}\bigr)$. Exactly $H+2R$ labels
have $b_i=R$, and on each side the others contribute
$\sum_{j\ge1}e^{-\delta(R+j)}=e^{-\delta R}/(e^\delta-1)$; this
gives~\eqref{eq:contamination}. The bound includes the clocks of all
integer labels, also those outside any finite interval, and uses no
independence between contaminations at different cuts.

\emph{Step 3: dense reflected trials.} Choose $0<\varpi\le p_\delta^2$ and an
integer $R\ge1/\delta$ such that, with $L=2R+2$,
\begin{equation}\label{eq:R-choice}
\zeta=2e^{2\delta}e^{-\delta R}\le\rho:=\frac{\delta\varpi}{64L};
\end{equation}
this is possible because $\zeta$ decays exponentially in $R$ while $\rho$
decays only like $1/R$. Let $m\ge4R$, and take the grid
\[
q_j=R+jL,\qquad 0\le j<N,\qquad N=\Bigl\lfloor\frac{m-2R}L\Bigr\rfloor+1\ge\frac m{2L},
\]
so that $R\le q_j\le m-R$. Let $A_j=\mathcal P^R_{q_j}(\delta)\cap\mathcal
P^R_{2a-q_j-1}(\delta)$. The window $[q_j-R+1,q_j+R]$ of the first event
lies in $[1,m]$, and the window of the second is its image under $r_a$,
which lies in $[-m,-1]$ for $a=0$ and in $[1-m,0]$ for $a=\frac12$. The
spacing $L>2R$ separates windows on the same side, so all these windows are
pairwise disjoint, the $A_j$ are independent, and $\Pr(A_j)\ge p_\delta^2\ge
\varpi$ by~\eqref{eq:spoil}, with $\delta$ in place of $d$. With $S=\sum_j\one_{A_j}$, exponential Markov
applied to $2^{-S}$ gives $\E2^{-S}\le e^{-\varpi N/2}$ and
\[
\Pr(S<\varpi N/2)\le e^{(\log2-1)\varpi N/2}\le e^{-\varpi N/8}\le e^{-\varpi m/(16L)}\le e^{-\rho m}.
\]

\emph{Step 4: a genuine pair.} Apply~\eqref{eq:contamination} to the run
$K_+=[R,m-R]$ of the cuts $q_j$ and to the reflected run
$K_-=\{2a-k-1:k\in K_+\}$; each has $H\le m$ cuts. If $S\ge\varpi N/2$ and
both $Y_{K_+}$ and $Y_{K_-}$ are smaller than $\varpi N/4$, then fewer than
$\varpi N/2$ indices $j$ have $q_j$ or $2a-q_j-1$ remotely contaminated, so
some $j$ has $A_j$ and no remote violation at either cut: then
$\mathcal P_{q_j}(\delta)\cap\mathcal P_{2a-q_j-1}(\delta)$ holds. This is a
comparison of counts and needs no independence between successes and
contaminations. With $B=2R+2/(e^\delta-1)\le4R$, since $R\ge1/\delta$ and
$e^\delta-1\ge\delta$, exponential Markov,~\eqref{eq:contamination}
and~\eqref{eq:R-choice} give
\[
\Pr\bigl(Y_{K_\pm}\ge\varpi N/4\bigr)\le\exp\Bigl(-\frac{\delta\varpi N}{16}+\zeta(m+B)\Bigr)
\le\exp\bigl(-2\rho m+\rho m+\zeta B\bigr)\le e^{1/32}e^{-\rho m},
\]
because $\zeta B\le4R\rho=\delta\varpi R/(16L)\le1/32$. A union bound over the
three events shows that the probability that no grid value $q_j$ carries a
genuine pair at slope $\delta$ is at most $(1+2e^{1/32})e^{-\rho m}\le
4e^{-\rho m}$. For $m<4R$ this bound exceeds one, since $\rho m\le4R\rho\le1/32$,
so it holds for every $m\ge0$.

\emph{Step 5: conclusion.} Take $\delta=\min(d,1)$. A genuine pair at slope
$\delta$ is a genuine pair at slope $d$, by monotonicity, and it lies at
$q_j\le m-R\le m$. By Step~1, outside an event of probability at most
$4e^{-\rho m}$, $\mathcal C^a_t=\mathcal C^a_\infty$ for every $t\ge m$. For
$n=2m+1-2a$ we have $m\ge(n-1)/2$, and $\rho\le1/256$ since $\varpi,\delta\le1$
and $L\ge4$; so
\[
\Pr\bigl(\exists\,t\ge m:\mathcal C^a_t\ne\mathcal C^a_\infty\bigr)
\le4e^{\rho/2}e^{-\rho n/2}\le5e^{-\rho n/2}.
\]
Projecting the collections to their count and total size and using the
coupling inequality gives the total-variation bound, with $c_d=\rho/2$. The
same estimate also shows directly, without the sparse construction, that a
genuine symmetric pair exists almost surely for every $d>0$, since the
probability that none lies below $m$ tends to zero.

\emph{The explicit constant.} For $t\ge0$ and $x=\exp(-e^t)\le e^{-1-t}$,
$-\log(1-x)\le x/(1-x)\le e^{-t}/(e-1)$. Taking logarithms in the product
for $p_s$,
\[
-\log p_s\le\Bigl(1+\frac1{e-1}\Bigr)\sum_{h\ge0}e^{-s(h+1/2)}
=\frac{e/(e-1)}{2\sinh(s/2)}\le\frac2s ,
\]
so $p_s\ge e^{-2/s}$. Take $\varpi=e^{-4/\delta}\le p_\delta^2$ and
$R=\lceil64/\delta^2\rceil\ge1/\delta$, so that $L\le132/\delta^2$ and
$\rho\ge\delta^3e^{-4/\delta}/8448$. Condition~\eqref{eq:R-choice} then
follows from $2e^2e^{-64/\delta}\le\delta^3e^{-4/\delta}/8448$, which for
$x=1/\delta\ge1$ reads $16896e^2x^3e^{-60x}\le1$; the left side decreases
in $x\ge1$, and at $x=1$ it is $16896e^{-58}<1$. Hence
$c_d=\rho/2\ge\delta^3e^{-4/\delta}/16896$. This constant is conservative.
The midpoint tests used here have probability at most
$\exp(-e^{-\delta/2}/(1-e^{-\delta}))$, exponentially small in $1/\delta$,
and this is where the factor $e^{-4/\delta}$ comes from; it reflects the
method, not a lower bound on the true rate. \qed

\subsection{Assembly}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:scale}]
Choose $w_*$ larger than all the large-$w$ thresholds of
Lemmas~\ref{lem:forward}, \ref{lem:twocolour} and~\ref{lem:comparison}. For
$w\ge w_*$ these lemmas give $\E|C_s|\le Cw^2$ for both arrangements. For
$1\le w<w_*$ Lemma~\ref{lem:fixed-width} gives $\E|C_s|\le C(w_*)\le
C(w_*)w^2$. Together with the trivial $|C_s|\le n$ this gives
$\E|C_s|\le A\min(w^2,n)$ with an absolute $A$, since $w_*$ is an absolute
constant and $w=1/d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:micro}]
For every permutation, by~\eqref{eq:sum-squares},
$L_1^2\le\sum_jL_j^2=\sum_s|C_s|$. By Markov's inequality and
Theorem~\ref{thm:scale},
\[
\Pr(L_1>\eps n)\le\frac{\sum_s\E|C_s|}{\eps^2n^2}\le\frac{A\min(d^{-2},n)}{\eps^2n}
\le\frac{A}{\eps^2nd^2}.
\]
This is the second-moment form of the partition argument in~\cite[Claim~4.14]{GP}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
The first and second statements are Proposition~\ref{prop:odd}, together
with the fact that the number of odd cycles is at most the number of points
in odd cycles. For the last statement, split a sequence with $nd_n^2\to\infty$
into the terms with $d_n\le d_*:=1/w_*$, where the expected odd mass divided
by $n$ is at most $Cw^2/n=C/(nd_n^2)\to0$, and the terms with
$d_n\in[d_*,1]$, where the bounded-width argument of
Proposition~\ref{prop:odd} bounds the expected odd mass by a constant
depending only on $d_*$; in both cases the fraction tends to zero in
probability by Markov's inequality.
\end{proof}

\subsection{A corner coupling}
Gladkich and Peled finish their proof with a near-uniform matching in a
corner of the diagonal exposure. The Luce analogue holds, although the proof
of Theorem~\ref{thm:pd} above uses the central time interval instead, because
that exposure comes with the required estimates on the masses of open paths.

\begin{proposition}\label{prop:corner}
For the fast-first permutation and $1\le m\le n$, reveal every edge
$i\to\sigma(i)$ except those with $i>n-m$ and $\sigma(i)\le n-m$. The
conditional law of the unrevealed matching is within total variation
\[
1-\exp\bigl[-m(e^{dm}-1)(1+\log n)\bigr]
\]
of uniform. For the fast-last permutation the same bound holds when one
reveals every edge $i\to\sigma(i)$ except those with $i\le m$ and
$\sigma(i)\le n-m$: the corner then consists of the $m$ slowest labels
$1,\dots,m$ and the ranks $1,\dots,n-m$.
\end{proposition}

\begin{proof}
\emph{Fast first.} The unrevealed labels and the unrevealed ranks are
determined by the conditioning. Use the race product of
Lemma~\ref{lem:exposure} over the completions consistent with it. The
product of the selected rates is the same for every completion. At each
rank $j$ the number of unrevealed labels not yet selected is the same for
every completion, and their rates lie between the smallest rate
$\theta_{\min}$ and $e^{dm}\theta_{\min}$. So the total rates $W_j$ of two
completions differ by at most $m(e^{dm}-1)\theta_{\min}$, while both are at
least $(n-j+1)\theta_{\min}$. Summing the resulting bounds
$m(e^{dm}-1)/(n-j+1)$ on the differences of $\log W_j$ over $j$ bounds the
logarithm of the ratio of any two completion probabilities by
$m(e^{dm}-1)(1+\log n)$, and Lemma~\ref{lem:final}(a) applies.

\emph{Fast last.} By~\eqref{eq:reflection} we may take
$\sigma_{\rm last}=\sigma\circ r$ with $\sigma$ fast first and $r(i)=n+1-i$.
The edge $i\to\sigma_{\rm last}(i)$ is the edge $r(i)\to\sigma(r(i))$ of
$\sigma$ with its label renamed by $r$, and $i\le m$ exactly when
$r(i)>n-m$. So revealing every edge of $\sigma_{\rm last}$ except those with
$i\le m$ and $\sigma_{\rm last}(i)\le n-m$ is the same conditioning as
revealing every edge of $\sigma$ except those with label above $n-m$ and
rank at most $n-m$, and the unrevealed matching of $\sigma_{\rm last}$ is
that of $\sigma$ with its labels renamed by the fixed bijection $r$. A fixed
bijection carries the uniform law on matchings to the uniform law and
preserves total variation, so the bound of the fast-first case applies.
\end{proof}

When $dm\le1$ the exponent is $O(dm^2\log n)$. This coupling alone gives no
estimate on the masses of the open paths in that exposure.

\section{The critical window}\label{sec:window}

This section proves Theorem~\ref{thm:window}, and in
Section~\ref{ss:nodust} Theorem~\ref{thm:nodust}. The idea for
Theorem~\ref{thm:window} is as follows. Attach
to every clock a second, independent exponential time of the same rate. Given
all second times and the ordered clock values, the permutation is a uniformly
random bijection subject to rank deadlines (Lemma~\ref{lem:deadlines}). If
two marked open paths have free heads that may take every remaining rank,
exchanging their images shows that the two marks end in the same cycle with
probability exactly $1/2$ (Lemma~\ref{lem:switch}); with $r$ such paths the
marks are partitioned as by a uniform permutation of $r$ points
(Lemma~\ref{lem:multiswitch}). Exposing the ranks from
the top down, two marked labels far apart reach such a switch with
probability close to one, unless a marked path closes first
(Lemma~\ref{lem:twopaths}). For a positive fraction of pairs the
upper path does close early, with probability bounded below, so two uniform
labels share a cycle with probability bounded away from $1/2$.

We keep the conventions of Section~\ref{sec:prelim}: $w=1/d$,
$T_i=e^{\eta_i}E_i$ with $\eta_i=d(i-1)$ (fast labels first) or
$\eta_i=d(n-i)$ (fast labels last), $\theta_i=e^{-\eta_i}$, and $\sigma(i)$
is the rank of $T_i$. We write $t_1<\dots<t_n$ for the ordered clock values
and
\[
\nu(i)=\eta_i/d+1
\]
for the \emph{nominal rank} of label $i$, so that $\nu(i)=i$ with the fast
labels first and $\nu(i)=n+1-i$ with the fast labels last.

\subsection{Second times and matchings with deadlines}
Let $X_1,\dots,X_n$ be independent of each other and of the clocks, with
$X_i\sim\Exp(\theta_i)$, and put $S_i=T_i+X_i$, the \emph{second time} of
label $i$. Its \emph{deadline} is
\[
b_i=\#\{r:t_r<S_i\}.
\]
Since $T_i<S_i$, we have $\sigma(i)\le b_i$. Ties have probability zero and
are ignored. When edges $i\to\sigma(i)$ are revealed one at a time, a label
whose rank is not yet revealed is a \emph{free row}, and a rank whose owner is
not yet revealed is a \emph{free rank}, as in Section~\ref{sec:prelim}.

\begin{lemma}[Matching with deadlines]\label{lem:deadlines}
Condition on $S_1,\dots,S_n$ and on $t_1<\dots<t_n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sigma$ is uniformly distributed on the set of bijections $\pi$ of
$[n]$ with $\pi(i)\le b_i$ for every $i$.
\item Fix a partition of the ranks $[n]$ into \emph{parts}, and condition in
addition on the part containing $\sigma(i)$, for every $i$ (the
\emph{allotment} of row $i$). Then the restrictions of $\sigma$ to the rows
allotted to the different parts are independent, and each is uniformly
distributed among the bijections from those rows onto the part that respect
the deadlines.
\item Within one part, reveal the owners of its ranks in decreasing order.
When rank $j$ is next, conditionally on everything revealed so far, its owner
is uniformly distributed among the free rows allotted to the part with
$b_i\ge j$.
\item Within one part, reveal the ranks of its rows in increasing order of
deadline, ties broken by a fixed rule. When a row of deadline $p$ is next,
conditionally on everything revealed so far, its rank is uniformly
distributed among the free ranks of the part that are at most $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The pair $(T_i,S_i)$ has density
\[
\theta_ie^{-\theta_it}\cdot\theta_ie^{-\theta_i(s-t)}=\theta_i^2e^{-\theta_is}
\qquad\text{on }\{0<t<s\},
\]
which does not depend on $t$. Describe the first times by their ordered
values together with the bijection $\pi=\sigma$, so that $T_i=t_{\pi(i)}$;
this change of variables has unit Jacobian on each of the $n!$ pieces. The
joint density of $(S_i)_i$, $(t_r)_r$ and $\pi$ is therefore
\[
\prod_i\theta_i^2e^{-\theta_iS_i}\cdot\prod_i\ind{t_{\pi(i)}<S_i},
\]
and $t_{\pi(i)}<S_i$ holds exactly when $\pi(i)\le b_i$. The first product
does not involve $\pi$, which proves (a).

(b) Conditioning a uniform law on the allotments restricts it to the
bijections that respect them. This set is the product, over the parts, of the
sets of admissible bijections from the rows allotted to a part onto that
part, and the uniform law on a product set is the product of the uniform
laws.

(c) By (a) and (b), conditionally on what has been revealed, the completion
of the part is uniform among its admissible completions. All ranks of the
part above $j$ are taken, so the remaining ranks of the part are $j$ and ranks
below $j$, and a free row with $b_i\ge j$ may take any of them. For two such
rows $i,i'$, exchanging their ranks maps the admissible completions in which
$i$ takes $j$ bijectively onto those in which $i'$ takes $j$.

(d) Every remaining row of the part has deadline at least $p$, so it may take
every free rank $\le p$ of the part. For two such ranks $r,r'$, exchanging
their owners maps the admissible completions in which the current row takes
$r$ bijectively onto those in which it takes $r'$.
\end{proof}

\begin{remarkun}[A Ferrers board]
Sort the deadlines as $b_{(1)}\le\dots\le b_{(n)}$. The number of bijections
$\pi$ with $\pi(i)\le b_i$ for all $i$ is
\[
\prod_{r=1}^n\bigl(b_{(r)}-r+1\bigr)^+ .
\]
Indeed, assign images to the rows in increasing order of deadline: when the
row with the $r$-th smallest deadline is assigned, the $r-1$ earlier rows
have used $r-1$ ranks, all at most $b_{(r-1)}\le b_{(r)}$, so exactly
$b_{(r)}-r+1$ ranks remain available to it, whatever the earlier choices were.
So the admissible set is the set of non-attacking rook placements of full
size on the Ferrers board $\{(i,j):j\le b_i\}$, and by
Lemma~\ref{lem:deadlines}(a) the conditional law of $\sigma$ is uniform on
these placements. Part~(d) of the lemma is this sequential count read as a
sampler. Figure~\ref{fig:deadlines} shows a board, a cut of the top-down
exposure and the exchange of Lemma~\ref{lem:switch}.
\end{remarkun}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/deadlines.pdf}
\caption{Deadlines and the exact switch, in a constructed example with $n=10$ and
ordered first times $t_r=r$. (A) Each label's first time $T_i$ (dot) and
second time $S_i$ (orange tick); the deadline $b_i=\#\{r:t_r<S_i\}$ counts the
first times to the left of the tick. (B) Row $i$ is admissible on the shaded
ranks $[1,b_i]$; the deadlines increase with $i$, so the board is already a
Ferrers board, with $\prod_r(b_{(r)}-r+1)=8748$ admissible bijections. At the
cut $j=6$ the owners of the ranks above $j$ are revealed (black); the dots
of panel A are one admissible completion (grey and filled orange). The heads
$h_1=5$ and $h_2=9$ both have deadline at least $6$, so both may take every
free rank, and exchanging their images (open circles) gives another
admissible completion. (C) The same two completions as graphs: solid edges
are revealed, grey dashed edges are the rest of the completion, and orange
dashed edges are the images of the heads. The exchange is an involution on
all admissible completions; it maps the event that $h_1$ and $h_2$ share a
cycle onto its complement, which is why each event has conditional
probability $1/2$ in Lemma~\ref{lem:switch}. It pairs events, not single
completions.}
\label{fig:deadlines}
\end{figure}

A free row $i$ with $b_i\ge j$ is \emph{eligible} for rank $j$. In (c) the
eligible free rows of the part are the \emph{candidates} for rank $j$, and in
(d) the free ranks $\le p$ of the part are the candidates for the row.

\begin{lemma}[The exact switch]\label{lem:switch}
In the setting of Lemma~\ref{lem:deadlines}(b), suppose that some edges have
been revealed, in such a way that the conditional law of the unrevealed edges
is uniform on the admissible completions consistent with them. Suppose that
two distinct open paths of the revealed graph have heads $h_1,h_2$ that are
free rows allotted to the same part, and that $b_{h_1}$ and $b_{h_2}$ are at
least the largest free rank of that part. Then, conditionally on everything
revealed, $h_1$ and $h_2$ lie in the same cycle of $\sigma$ with probability
exactly $1/2$. The same holds if the revealed graph omits an edge whose value
is determined by the conditioning.
\end{lemma}

\begin{proof}
For an admissible completion $\pi$, let $\Phi(\pi)$ send $h_1$ to
$\pi(h_2)$ and $h_2$ to $\pi(h_1)$, and agree with $\pi$ elsewhere. Both
images are free ranks of the common part, and both heads may take every free
rank of that part, so $\Phi(\pi)$ is again an admissible completion. $\Phi$
is an involution, so it preserves the uniform law. Contract each open path of
the revealed graph to a single vertex, so that a completion becomes a
permutation of the contracted vertices, and $\Phi(\pi)=\tau\circ\pi$, where
$\tau$ is the transposition of $\pi(h_1)$ and $\pi(h_2)$. Composing with a
transposition joins the cycles of its two points if they are distinct, and
otherwise splits their common cycle into two cycles, one containing $h_1$ and
the other $h_2$. Hence $\Phi$ exchanges the event that $h_1$ and $h_2$ share
a cycle with its complement, and each has conditional probability $1/2$. An
edge whose value is fixed by the conditioning is the same in $\pi$ and in
$\Phi(\pi)$ and does not affect the argument.
\end{proof}

Exchanging two images to split or merge cycles is the core of Long's marked
switching identities~\cite[Proposition~3.2]{LongMeso},
\cite[Lemma~2.2]{LongModP}, where it is a weighted swap of clocks; under the
deadlines of Lemma~\ref{lem:deadlines} the exchange is measure-preserving, with
unit weight. The same
argument applies to any fixed number of paths at once.

\begin{lemma}[Several eligible paths]\label{lem:multiswitch}
In the setting of Lemma~\ref{lem:switch}, let $P_1,\dots,P_r$ be distinct
open paths of the revealed graph whose heads $h_1,\dots,h_r$ are free rows
allotted to one part, with each $b_{h_i}$ at least the largest free rank of
that part. For a completion $\sigma$, let $\varpi(i)$ be the index of the
next of these paths met by the cycle of $\sigma$ through $P_i$ after it
leaves $h_i$, so that $\varpi$ is a permutation of $\{1,\dots,r\}$.
Conditionally on everything revealed, $\varpi$ is uniform on $S_r$. In
particular, for a partition $\{D_1,\dots,D_k\}$ of $\{1,\dots,r\}$, the
probability that the paths $P_i$ with $i$ in a common block, and only those,
lie in a common cycle of $\sigma$ is
\[
  \frac{1}{r!}\prod_{\ell=1}^k (|D_\ell|-1)!.
\]
\end{lemma}

\begin{proof}
Condition further on the images of all free rows other than
$h_1,\dots,h_r$. In any fiber of positive probability, the $r$ remaining
images are the $r$ remaining free ranks of the common part, every
assignment of them to the heads is admissible, and the assignments are
equally likely. Once the other images are fixed, the graph formed by the edges of $\sigma$
other than those leaving $h_1,\dots,h_r$ has exactly $r$ open paths and
possibly closed cycles. Each open path contains exactly one $P_i$:
two of the $P_i$ cannot lie on one such path,
since the path would then run through a head whose image is still
unassigned. The tails of these paths are the $r$ remaining free ranks, so
the $r!$ assignments correspond bijectively to the $r!$ values of
$\varpi$, and $\varpi$ is uniform. The blocks of the partition are the
cycles of $\varpi$, and a block $D_\ell$ supports $(|D_\ell|-1)!$ cyclic
orders.
\end{proof}

\subsection{Clock estimates in the window}\label{ss:clocks}
From now on in this section $nd_n^2\to\varkappa^2$ with $\varkappa\in(0,\infty)$ fixed, so
that $w\to\infty$ and $n=O_\varkappa(w^2)$. Quantities written $o(1)$ tend to zero as
$n\to\infty$; they may depend on $\varkappa$, and they are uniform over the labels,
ranks and cuts in the stated ranges. All other constants, such as
$c',C,p_0,\dots$, are absolute: they do not depend on $\varkappa$. With the fast
labels last we write $n=2m+\omega$ with $\omega\in\{0,1\}$. Put
\[
R=\lceil Kw\log w\rceil,\qquad
\mathcal A(t)=\#\{i:T_i\le t<S_i\},
\]
where $K$ is a large absolute constant fixed in the proof of
Lemma~\ref{lem:clocks}. The \emph{active count} $\mathcal A(t)$ is the number
of labels whose first time has passed by time $t$ and whose second time has
not.

\emph{Coordinates.} With the fast labels first, label $i$ has coordinate $i$.
With the fast labels last, for each $i\in[m+\omega+1,n]$ the two vertices
\[
i^+=i\qquad\text{and}\qquad i^-=n+1-i
\]
have coordinate $i$; the middle vertex $m+1$, present when $\omega=1$, has no
coordinate. The \emph{primary} rows are the labels $i$ (fast first) and the
low labels $i^-$ (fast last). A primary row of coordinate $i$ has
$\eta=d(i-1)$ in both arrangements, so its nominal rank is its coordinate.
The high label $i^+$ has $\eta=d(n-i)$ and nominal rank $n+1-i$.

\begin{lemma}[Clock estimates]\label{lem:clocks}
There are absolute constants $A_2,B_1,K$ such that the following hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Centring.} For every rank $j$ with $B_1w\le j\le n-B_1w$,
\begin{equation}\label{eq:window-centring}
\Pr\bigl(e^{d(j-1)-A_2}\le t_j\le e^{d(j-1)+A_2}\bigr)\ge1-Ce^{-c'w},
\end{equation}
so that these bounds hold simultaneously for all such $j$ with probability
$1-o(1)$. With the fast labels last, the same holds for the ordered clock
values of the high labels $m+\omega+1,\dots,n$ alone, at their ranks $j$
among themselves, $B_1w\le j\le m-B_1w$.
\item \emph{Active counts.} With probability $1-o(1)$,
\[
\tfrac{19}{20}w\le\mathcal A(t_j)\le\tfrac{21}{20}w
\qquad\text{for all }j\text{ with }R/4\le j\le n-R/4 .
\]
Moreover, deterministically on the event that no two of the times $T_i$,
$S_i$ coincide (which has probability one), for $0\le p<n$,
\begin{equation}\label{eq:deadline-count}
\#\{i:b_i\le p\}=p+1-\mathcal A(t_{p+1}).
\end{equation}
\item \emph{Displacements.} With probability $1-o(1)$,
$|\sigma(i)-\nu(i)|\le R/20$ and $|b_i-\nu(i)|\le R/20$ for all $i$.
\item \emph{Deadlines.} Let $M_1=\lceil\frac23w\log w\rceil$. For every rank
$j$ with $j-M_1\ge B_1w$, the probability that some primary row of
coordinate $i>j$ has deadline less than $j-M_1$ is at most
$Cw^{-1/3}+Ce^{-c'w}$. With the fast labels last, let
$M_2=\lceil3w\log\log w\rceil$; then with probability $1-o(1)$,
\[
b_{i^+}\le n-j+M_2\qquad\text{for all }j\in[n/2+R,\,n-R]\text{ and all
coordinates }i>j .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $A_0$ be the constant of Lemma~\ref{lem:centring}, put $A_2=A_0+2$
and take $B_1\ge A_2+1$, so that $u_\pm=d(j-1)\pm A_2$ lie in $[0,D]$. Let
$N(t)=\#\{i:T_i\le t\}$. By Lemma~\ref{lem:centring},
\[
\E N(e^{u_+})\ge j-1+(A_2-A_0)w\ge j+w,\qquad
\E N(e^{u_-})\le j-1-2w,
\]
and both counts have variance at most $A_0w$. By Lemma~\ref{lem:bernoulli}
each deviates from its mean by $w$ or more with probability at most
$2e^{-c'w}$. Otherwise $N(e^{u_+})\ge j$, so $t_j\le e^{u_+}$, and
$N(e^{u_-})<j$, so $t_j>e^{u_-}$. A union bound over the $n=O_\varkappa(w^2)$ ranks
gives the simultaneous statement. With the fast labels last, the high labels
have $\eta\in\{0,d,\dots,d(m-1)\}$, which is the fast-first spectrum of
$m$ labels, and the same argument applies to their clocks.

(2) \emph{The identity.} By definition $b_i\le p$ holds exactly when
$S_i<t_{p+1}$. A label with $S_i<t_{p+1}$ has $T_i<t_{p+1}$, so it is one of
the $p+1$ labels with $T_i\le t_{p+1}$; among these, the labels with
$S_i>t_{p+1}$ are counted by $\mathcal A(t_{p+1})$. This
proves~\eqref{eq:deadline-count}.

\emph{The mean.} For one label and a time $t$, with $z=\theta t$,
\[
\Pr(T\le t<S)=\int_0^t\theta e^{-\theta s}e^{-\theta(t-s)}\dd s=ze^{-z}.
\]
With $\varphi(v)=e^v\exp(-e^v)$, which has integral one and total
variation $2/e$, and since $\{\eta_i\}=\{d\ell:0\le\ell\le n-1\}$ in both
arrangements,
\[
\E\mathcal A(e^u)=\sum_{\ell=0}^{n-1}\varphi(u-d\ell).
\]
After multiplication by $d$ this is a Riemann sum of mesh $d$ for
$\int_{u-D}^{u}\varphi$, with error at most $2d/e$. The omitted parts of the
integral are $\int_u^\infty\varphi=\exp(-e^u)$ and
$\int_{-\infty}^{u-D}\varphi\le e^{u-D}$. Hence, for any $L=L_n\to\infty$,
\[
\E\mathcal A(e^u)=w(1+o(1))\qquad\text{uniformly in }u\in[L,D-L].
\]

\emph{Random times.} Fix a small $h>0$. For $u\le v=u+h$ and
$e^u\le t\le e^v$,
\[
\#\{i:T_i\le e^u,\ S_i>e^v\}\le\mathcal A(t)\le\#\{i:T_i\le e^v,\ S_i>e^u\}.
\]
Call the outer counts $\mathcal A_-(u)$ and $\mathcal A_+(u)$. Then
\[
\E\mathcal A_+(u)-\E\mathcal A_-(u)\le\sum_i\bigl[\Pr(e^u<T_i\le e^v)+\Pr(e^u<S_i\le e^v)\bigr].
\]
As functions of the log-time $x$, with $z=\theta_ie^x$, the derivatives of
$\Pr(T_i\le e^x)$ and $\Pr(S_i\le e^x)$ are $ze^{-z}$ and $z^2e^{-z}$
($\theta_iS_i$ has the gamma law of shape two). By the unit-interval
summation in the proof of Lemma~\ref{lem:centring}, the sums over $i$ of
these derivatives are at most $C_3w$ for every $x$, so the difference is at
most $C_3hw$. Choose $h$ with $C_3h\le1/100$. Since
$\mathcal A_-(u)\le\mathcal A(e^u)\le\mathcal A_+(u)$, for $u\in[L,D-L-h]$
and $n$ large both $\E\mathcal A_\pm(u)$ lie in
$[(1-\frac1{40})w,(1+\frac1{40})w]$. Each $\mathcal A_\pm(u)$ is a sum of
independent indicators with variance at most $2w$, so by
Lemma~\ref{lem:bernoulli} it deviates from its mean by $w/40$ or more with
probability at most $2e^{-c'w}$. A union bound over the $O_\varkappa(w)$ grid points
$u\in h\mathbb Z\cap[L,D-L-h]$ shows that, with probability $1-o(1)$,
$\frac{19}{20}w\le\mathcal A(t)\le\frac{21}{20}w$ for every $t$ with
$\log t\in[L+h,D-L-h]$.

Take $L=(K/8)\log w$. For $R/4\le j\le n-R/4$ the centring event of (1)
gives $\log t_j\in[d(j-1)-A_2,d(j-1)+A_2]$, and
$d(j-1)\ge dR/4-1\ge(K/4)\log w-1$, and symmetrically at the upper end; so
$\log t_j\in[L+h,D-L-h]$ for $w$ large. This proves (2).

(3) Let $K_0=3$. Since $E_i$ is standard exponential and $\theta_iS_i$ has
the gamma law of shape two, whose distribution function is at most $z^2/2$,
\begin{align*}
\Pr\bigl(|\log E_i|>K_0\log w\bigr)&\le w^{-K_0}+e^{-w^{K_0}},\\
\Pr\bigl(|\log(\theta_iS_i)|>K_0\log w\bigr)&\le\tfrac12w^{-2K_0}+(1+w^{K_0})e^{-w^{K_0}}.
\end{align*}
A union bound over the $n=O_\varkappa(w^2)$ labels shows that, with probability
$1-o(1)$, $|\log T_i-\eta_i|\le K_0\log w$ and $|\log S_i-\eta_i|\le
K_0\log w$ for all $i$. On this event, the $r$-th smallest of the numbers
$\log T_i$ is within $K_0\log w$ of the $r$-th smallest $\eta_i$, which is
$d(r-1)$, because perturbing each of a family of numbers by at most $\delta$
moves each order statistic by at most $\delta$. So
$|\log t_r-d(r-1)|\le K_0\log w$ for every $r$. Applied at $r=\sigma(i)$
this gives $|d(\sigma(i)-1)-\eta_i|\le2K_0\log w$, that is
$|\sigma(i)-\nu(i)|\le2K_0w\log w$. For the deadline, every rank $r$ with
$d(r-1)<\eta_i-2K_0\log w$ has $t_r<S_i$, and no rank with
$d(r-1)>\eta_i+2K_0\log w$ has, so $|b_i-\nu(i)|\le2K_0w\log w+1$. Taking
$K\ge100K_0$ proves (3) for $w$ large.

(4) A primary row of coordinate $i$ has $\eta=d(i-1)$. If its deadline is
less than $j-M_1$, its second time $S$ is below $t_{j-M_1}$. On the centring
event at the rank $j-M_1$, which fails with probability at most
$Ce^{-c'w}$, this gives $\theta S<e^{A_2}e^{d(j-M_1-i)}$. The gamma law of
shape two has distribution function at most $z^2/2$, so the probability in
question is at most
\[
Ce^{-c'w}+\sum_{i>j}\tfrac12e^{2A_2}e^{2d(j-M_1-i)}
\le Ce^{-c'w}+Cwe^{-2M_1/w}\le Ce^{-c'w}+Cw^{-1/3}.
\]
With the fast labels last, let $j\in[n/2+R,n-R]$ and $i>j$, and suppose
$b_{i^+}>n-j+M_2$. With $p'=n-j+M_2+1$, which lies in the range of (1), the
second time of $i^+$ exceeds $t_{p'}$. On the centring event,
$t_{p'}\ge e^{d(n-j+M_2)-A_2}$, and since $\eta_{i^+}=d(n-i)$,
\[
\theta_{i^+}S_{i^+}\ge e^{d(i-j)+dM_2-A_2}\ge e^{-A_2}(\log w)^3 .
\]
The upper tail of the gamma law of shape two is $(1+z)e^{-z}$, which at
$z=e^{-A_2}(\log w)^3$ is $o(w^{-5})$. A union bound over the $O_\varkappa(w^4)$
pairs $(i,j)$ completes the proof.
\end{proof}

\subsection{The top-down exposures and the supply of singletons}\label{ss:exposure}

\emph{Fast labels first.} Reveal all second times and the ordered values
$t_1<\dots<t_n$; we call these the \emph{initial data}. With a single part,
Lemma~\ref{lem:deadlines}(c) applies. Then reveal the owners of the ranks
$n,n-1,\dots,1$ in this order. The exposure is \emph{at cut $j$} when the
owners of the ranks $>j$, and no others, have been revealed. The next
\emph{query} reveals the owner of rank $j$; it is uniform among the
candidates, the free rows eligible for $j$.

\emph{Fast labels last.} Split the ranks into the \emph{primary} part
$[m+\omega+1,n]$, the \emph{secondary} part $[1,m]$ and, if $\omega=1$, the
middle rank $m+1$. The initial data are the second times, the ordered values
and the allotment of every row to these parts. The owner of the middle rank
is then determined; we never include its edge in the revealed graph. For
$j=n,n-1,\dots,m+\omega+1$ the exposure is at cut $j$ when the owners of the
primary ranks $>j$ and the ranks of the secondary rows with deadline at most
$n-j$, and nothing else, have been revealed. To pass from cut $j$ to cut
$j-1$, first make the \emph{primary query} of rank $j$: by
Lemma~\ref{lem:deadlines}(c) its owner is uniform among the free primary rows
with $b_i\ge j$. Then process the \emph{secondary batch} of the secondary rows
with deadline exactly $p=n+1-j$, in a fixed order: by
Lemma~\ref{lem:deadlines}(d) each takes a rank uniformly among the free
secondary ranks $\le p$. We call these the \emph{secondary queries}.

In both exposures, conditionally on all that has been revealed, the law of
the unrevealed edges is uniform on the admissible completions consistent with
it, so Lemma~\ref{lem:switch} applies at every stage. At cut $j$ every
revealed edge ends at a vertex of coordinate greater than $j$: a primary rank
$j'>j$ is the vertex $j'^+$, of coordinate $j'$, and a secondary rank
$r\le n-j$ is the vertex $i^-$ with $i=n+1-r\ge j+1$. A \emph{singleton} is a
vertex with no revealed edge, in or out; with the fast labels last, a
\emph{low singleton} is a singleton of the form $i^-$.

\begin{lemma}[Supply of singletons]\label{lem:supply}
There is an absolute $p_0>0$ such that with probability $1-o(1)$ the
following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item With the fast labels first, for every $j\in[R,n-R]$, the query of rank
$j$ has between $\frac{19}{20}w$ and $\frac{21}{20}w$ candidates, and at
least $p_0w$ of them are singletons $i$ with $i\le j-w$.
\item With the fast labels last, for every $j\in[m+\omega+R,n-R]$:
\begin{enumerate}[label=\textup{(b\arabic*)}]
\item the primary query of rank $j$ has between $\frac{19}{20}w$ and
$\frac{21}{20}w$ candidates, and at least $p_0w$ of them are low singletons;
\item at every secondary query of the batch with deadline $p=n+1-j$ there are
between $\frac{19}{20}w$ and $\frac{21}{20}w$ candidate ranks, and at least
$p_0w$ of them are low singletons $i^-$ whose row is primary, free and
eligible for the primary rank $j-1$.
\end{enumerate}
\end{enumerate}
The quantities in (a) and (b) are determined by what has been revealed when
the query is made.
\end{lemma}

The bounds below come from events of the raw clocks that imply the stated
properties; we never condition on those events.

\begin{proof}
We work on the events of Lemma~\ref{lem:clocks}, which have probability
$1-o(1)$, and on the centring events~\eqref{eq:window-centring} at the ranks
used.

(a) At cut $j$ the rows already used are the $n-j$ owners of the ranks $>j$,
all of which have deadline at least $j+1$. By~\eqref{eq:deadline-count} the
number of candidates for rank $j$ is
\[
\#\{i:b_i\ge j\}-(n-j)=n-(j-\mathcal A(t_j))-(n-j)=\mathcal A(t_j),
\]
which lies in $[\frac{19}{20}w,\frac{21}{20}w]$ by Lemma~\ref{lem:clocks}(2).
A free row $i\le j$ is a singleton, since its rank $i\le j$ has not been
revealed either. Call $i\in[j-2w,j-w]$ a \emph{witness} if
\[
T_i<e^{d(j-1)-A_2}\qquad\text{and}\qquad S_i>e^{d(j-1)+A_2}.
\]
On the centring event at $j$, a witness has $T_i<t_j$, so $\sigma(i)<j$ and
$i$ is free at cut $j$, and $S_i>t_j$, so $b_i\ge j$: it is a candidate
singleton. Since $\eta_i\in[d(j-1)-2,d(j-1)-1]$ and $S_i\ge X_i$, a label is a
witness with probability at least
$\Pr(E<e^{1-A_2})\Pr(\theta_iX_i>e^{A_2+2})=:p_1>0$, independently over $i$.
There are at least $\lfloor w\rfloor$ such labels, so by
Lemma~\ref{lem:bernoulli} fewer than $p_1w/2$ are witnesses with probability
at most $Ce^{-c'w}$. A union bound over the $O_\varkappa(w^2)$ ranks proves (a) with
$p_0\le p_1/2$.

(b1) Let $j\ge m+\omega+R$. A row allotted to the secondary part or to the
middle rank has $\sigma(i)\le m+\omega$, so by Lemma~\ref{lem:clocks}(3) its
deadline is at most $m+\omega+R/10<j$. Hence the rows with $b_i\ge j$ are all
primary, and as in (a) the number of candidates is $\mathcal A(t_j)$. For a
coordinate $i\in[j-2w,j-w]$ the vertex $i^-$ is a primary row (by
Lemma~\ref{lem:clocks}(3), since $\nu(i^-)=i>n/2+R/2$). Its rank as a vertex
is the secondary rank $n+1-i\ge n+1-j+w$, while the secondary rows revealed
so far have deadline at most $n-j$ and took ranks at most $n-j$; so $i^-$ has
no incoming edge. If in addition $i^-$ satisfies the witness condition of (a),
it is a free primary row eligible for $j$, hence a low singleton among the
candidates. The rest is as in (a).

(b2) \emph{Counts.} Let $p=n+1-j$, so $R+1\le p\le n/2-R+1$. A row with
deadline at most $p$ has, by Lemma~\ref{lem:clocks}(3), $\sigma(i)\le
p+R/10<m$, so it is allotted to the secondary part. At cut $j$ the processed
secondary rows are exactly those with deadline at most $p-1$, and they took
ranks at most $p-1$. Before the first query of the batch, the number of free
secondary ranks $\le p$ is therefore, by~\eqref{eq:deadline-count},
\[
p-\#\{i:b_i\le p-1\}=\mathcal A(t_p).
\]
Each query of the batch removes one free rank, and before the last query the
number is $p-(\#\{i:b_i\le p\}-1)=\mathcal A(t_{p+1})$. Both values lie in
$[\frac{19}{20}w,\frac{21}{20}w]$ by Lemma~\ref{lem:clocks}(2), and so do all
counts in between.

\emph{Free low ranks.} Order the clocks of the high labels among themselves,
and call the rank of a high label in this order its \emph{auxiliary rank};
this is the coupling of Lemma~\ref{lem:comparison}, in which side $B$
consists of the high labels and is sent to the lowest $m$ ranks in this
order. Let $M$ be the band width of that lemma. By
Lemma~\ref{lem:comparison}(a),(b) and~\eqref{eq:M-tail},
$\Pr(M>R/4)\le Cwe^{-cR/(4w)}+Ce^{-cR/4}=o(1)$ for $K$ large, and on
$\{M\le R/4\}$ every actual rank $r\le m-R/4$ is owned by the high label of
auxiliary rank $r$.

Let $A_3=A_0+A_2+10$ and $u=d(p-1)-A_3$. There are at least $w$ high labels
with $|\eta-u|\le1$. Call such a label \emph{good} if its first time lies in
$[e^u,e^{u+1}]$ and its second time exceeds $e^{d(p-1)+A_2+2}$. This has
probability at least some absolute $p_2>0$, independently over labels, so at
least $p_2w/2$ labels are good, except with probability $Ce^{-c'w}$. By
Lemma~\ref{lem:centring} for the high labels' spectrum, the numbers of
high-label clocks finished by $e^u$ and by $e^{u+1}$ have means within
$A_0w+1$ of $p-1-A_3w$ and $p-1-(A_3-1)w$, and variances at most $A_0w$; so,
except with probability $Ce^{-c'w}$, every good label has auxiliary rank in
$[p-C_1w,p-w]$, with $C_1=A_3+A_0+2$. Its second time exceeds
$e^{d(p-1)+A_2+2}\ge t_{p+1}$ on the centring event at $p+1$, so its deadline
is at least $p+1$. On $\{M\le R/4\}$ its actual rank $r$ equals its auxiliary
rank, and since the owner of $r$ has deadline at least $p+1$, no row of
deadline at most $p$ takes $r$: the rank $r$ is a free candidate throughout
the batch.

\emph{Their rows.} Such a rank $r$ is the vertex $i^-$ with
$i=n+1-r\in[j+w,j+C_1w]$. The set of these ranks is determined by the clocks
and second times of the high labels, and is independent of those of the low
labels. The low label $i^-$ has $\eta=d(i-1)\in[d(j-1)+1,d(j-1)+C_1+1]$, so
with probability at least some absolute $p_3>0$, independently over $i$,
\[
T_{i^-}<e^{d(j-2)-A_2}\qquad\text{and}\qquad S_{i^-}>e^{d(j-1)+A_2}.
\]
Conditionally on the set of good ranks, Lemma~\ref{lem:bernoulli} gives at
least $p_2p_3w/4$ such $i$, except with probability $Ce^{-c'w}$. For each of
them, on the centring events, $T_{i^-}<t_{j-1}$, so $\sigma(i^-)<j-1$ and
the row $i^-$ is still free after the primary rank $j$ is filled; secondary
queries do not touch primary rows. By Lemma~\ref{lem:clocks}(3) the row is
primary, and $S_{i^-}>t_j$ gives $b_{i^-}\ge j$, so it is eligible for rank
$j-1$. As a vertex, $i^-$ has no outgoing edge (its row is free) and no
incoming edge (its rank $r$ is free), so it is a low singleton. A union
bound over the $O_\varkappa(w^2)$ values of $j$ proves (b2) with
$p_0\le p_2p_3/4$.
\end{proof}

\subsection{Two marked paths}\label{ss:twopaths}

A \emph{mark} is a vertex: a label with the fast labels first, and a vertex
$i^+$ or $i^-$ with them last. Below, the coordinate of a mark is written
with the same letter as the mark.

\begin{lemma}[Two marked paths]\label{lem:twopaths}
Let $N=\lfloor w^{19/10}\rfloor$. Consider two marks of coordinates
$s_1>s_2$ with $s_1-s_2>3R$, such that $s_1$ and every cut $j$ with
$s_2-R-N\le j\le s_2+R$ lie in the range of Lemma~\ref{lem:supply}, that is
$[R,n-R]$ with the fast labels first and $[m+\omega+R,n-R]$ with them last.
Let $\mathcal F$ be the event that, in the exposure of
Section~\ref{ss:exposure}, the path of the first mark is closed at cut
$s_2+R$. Then
\[
\Pr(\text{the two marks lie in the same cycle})\le\tfrac12\bigl(1-\Pr(\mathcal F)\bigr)+o(1),
\]
where $o(1)$ is uniform over such pairs of marks.
\end{lemma}

\begin{proof}
Let $\mathcal G_0$ be the intersection of the simultaneous events of
Lemma~\ref{lem:clocks}(1)--(3), the upper-deadline event of
Lemma~\ref{lem:clocks}(4), and the event of Lemma~\ref{lem:supply}.
It has probability $1-o(1)$. We use it only to bound the probability of the
observable failures specified below; we never condition the matching law on
$\mathcal G_0$. Conditional probabilities below are given the initial data
and the revealed history.

\emph{Step 1: the second mark at the start, both marks at the end.} On
$\mathcal G_0$, at cut $s_2+R$ the second mark is a singleton, and at cut
$s_2-R$ both marks have an incoming edge. With the fast labels first, the rank $s_2$
is not revealed at cut $s_2+R$, and $\sigma(s_2)\le\nu(s_2)+R/20<s_2+R$ by
Lemma~\ref{lem:clocks}(3), so the row $s_2$ is free. At cut $s_2-R$ the ranks
$s_1$ and $s_2$ have been revealed. With the fast labels last, if the second
mark is $s_2^-$, its row is primary with $\sigma(s_2^-)<s_2+R$, hence free at
cut $s_2+R$, and its rank $n+1-s_2$ exceeds $n-s_2-R$, the largest rank
available to the secondary rows revealed by then. If it is $s_2^+$, its row
is secondary with deadline at least $\nu(s_2^+)-R/20>n-s_2-R$, hence not yet
processed, and its rank $s_2$ is a primary rank below $s_2+R$. At cut
$s_2-R$, a mark of the form $i^+$ ($i\in\{s_1,s_2\}$) is the primary rank
$i>s_2-R$, which has been revealed. A mark of the form $i^-$ is the secondary
rank $p=n+1-i$; by Lemma~\ref{lem:clocks}(3) its owner has deadline at most
$p+R/10\le n-(s_2-R)$, so its edge has been revealed.

Consequently, after cut $s_2-R$ each marked path has at least two vertices,
so its head has an incoming edge, and since every revealed edge ends at a
coordinate above the current cut, the head's coordinate exceeds the current
cut. In particular no singleton lies on a marked path.

\emph{Step 2: the closed case and the stopping rule.} At cut $s_2+R$,
declare a failure if the second mark is not a singleton. Otherwise, if
$\mathcal F$ occurs, the first mark lies in a closed cycle disjoint from that
singleton, so the two marks lie in different cycles. On the complement of
$\mathcal F$, and absent this failure, the two marked paths are open and
distinct. Run the exposure from cut $s_2+R$ and stop at the first of the
following:
\begin{enumerate}[label=(\roman*)]
\item a \emph{merger}: the two marked paths become one;
\item a \emph{closure} of a marked path;
\item a \emph{switch}: the heads of the two marked paths are free rows
allotted to the same part, and both have deadline at least the largest free
rank of that part;
\item a \emph{failure}: a count or supply condition of
Lemma~\ref{lem:supply} fails before a query; or, on first reaching cut
$s_2-R$, either mark lacks an incoming edge; or, with the fast labels last,
a marked free head is not a low label allotted to the primary part or a
high label allotted to the secondary part. Also declare a failure at the
start if the scheduled secondary queries in the whole window number more
than $\lceil N+2R+2w\rceil$. All these tests are observable from the initial
data and the revealed history, and a failure is recorded before making any
query whose estimate requires the failed condition;
\item the cut $s_2-R-N$ is reached.
\end{enumerate}
A closure before a merger leaves the marks in different cycles. At a switch,
Lemma~\ref{lem:switch} gives conditional probability exactly $1/2$ that the
marks end in the same cycle, and $\mathcal F^c$ is determined before the
switch. The failures have probability $o(1)$. The initial-singleton and
incoming-edge assertions follow on $\mathcal G_0$ from Step 1, and the count
and supply assertions from Lemma~\ref{lem:supply}. A singleton marked head
has one of the two interior marked coordinates; any other marked head has
an incoming edge and hence a coordinate above the current cut, up to the
one-rank shift within a batch. On the displacement event of
Lemma~\ref{lem:clocks}(3), such a low head is allotted to the primary part
and such a high head to the secondary part. The scheduled-query bound
follows from the active-count event, as shown below. Thus every failure is
contained in $\mathcal G_0^c$. Hence
\[
\Pr(\text{same cycle})\le\tfrac12\Pr(\mathcal F^c)+\Pr(\text{merger})+\Pr(\text{(v) without an earlier stop})+o(1),
\]
and it remains to show that mergers and the outcome (v) have probability
$o(1)$, uniformly.

With the fast labels last, the number of secondary queries made between the
cuts $s_2+R$ and $s_2-R-N$ is the number of rows with deadline in
$(n-s_2-R,\,n-s_2+R+N]$, which by~\eqref{eq:deadline-count} and
Lemma~\ref{lem:clocks}(2) is at most $N+2R+2w$. So the window contains $O(N)$
queries of each kind on $\mathcal G_0$, and the scheduled-query guard
makes this a deterministic bound for every trajectory that continues past
the start. The guard therefore costs only $o(1)$ in the unconditional
estimate.

\emph{Step 3: mergers, fast labels first.} Each query adds an edge from the
selected row, which is the head of its path, to the queried rank $j$, which
is the tail of its path. So the marked paths can merge only at a query whose
rank is the current tail of one of them and which selects the current head of
the other. Given the past, the owner is uniform among at least
$\frac{19}{20}w$ candidates, so this has conditional probability at most
$2/w$. For a marked path $P$, let $Q_P$ be the number of queries entered while live, including a query
whose answer causes a stop, at which the queried rank is the current tail of
$P$. Then
\[
\Pr(\text{merger})\le\frac2w\,\E(Q_{P_1}+Q_{P_2}).
\]
At such a query, by Lemma~\ref{lem:supply}(a), with conditional probability
at least $p_0w/(\frac{21}{20}w)\ge p_0/2$ the selected row is a singleton
$i\le j-w$; the new tail of $P$ is then $i$. Call this a \emph{jump}. The
tail of $P$ only decreases: after a query at its tail, the new tail is the
tail of the selected row's path, a free rank below $j$. Queries at the tail
occur at cuts between $s_2-R-N$ and $s_2+R$, and each jump lowers the tail by
at least $w$, so pathwise there are at most $(N+2R)/w+2$ jumps. Summing the
conditional lower bounds,
\[
\tfrac{p_0}2\,\E Q_P\le\E(\text{number of jumps})\le\frac{N+2R}{w}+2=O(N/w),
\]
since $R/w=O(\log w)$. Hence $\Pr(\text{merger})=O(N/w^2)=O(w^{-1/10})$.

\emph{Step 4: mergers, fast labels last.} For a marked path $P$, call a query
\emph{$P$-deterministic} if it is a primary query of the current tail of $P$
(a primary rank) or a secondary query of the current head of $P$ (a secondary
row). A merger needs a query that is deterministic for one marked path and
selects the free end of the other: at a primary query, the head of the other
path among the candidate rows; at a secondary query, the tail of the other
path among the candidate ranks. By Lemma~\ref{lem:supply} there are at least
$\frac{19}{20}w$ candidates in either case, so
\[
\Pr(\text{merger})\le\frac2w\,\E(D_{P_1}+D_{P_2}),
\]
where $D_P$ is the number of $P$-deterministic queries entered while live,
including a query whose answer causes a stop.

At a $P$-deterministic primary query, with conditional probability at least
$p_0/2$ the selected row is a low singleton $i^-$ (Lemma~\ref{lem:supply}(b1)),
and the tail of $P$ moves to $i^-$, a secondary rank. Another
$P$-deterministic primary query requires the tail of $P$ to be a primary rank
again, which can only happen after some secondary query selects the rank
$i^-$. At a $P$-deterministic secondary query, with conditional probability
at least $p_0/2$ the selected rank is a low singleton $i^-$ whose row is
primary and free (Lemma~\ref{lem:supply}(b2)), and the head of $P$ moves to
the primary row $i^-$. Another $P$-deterministic secondary query requires the
head to be a secondary row again, which can only happen after some primary
query selects the row $i^-$. Call a selection of the current tail of $P$ at a
secondary query, or of the current head of $P$ at a primary query, an
\emph{incidence}. Each query is an incidence with conditional probability at
most $2/w$, and there are $O(N)$ queries, so the expected number of
incidences is $O(N/w)$. Pathwise, the number of successful singleton
selections of each kind is at most one plus the number of incidences of the
opposite kind. Summing the conditional lower bounds for success,
\[
\tfrac{p_0}2\,\E D_P\le2+\E(\text{number of incidences})=O(1+N/w),
\]
and therefore $\Pr(\text{merger})=O((1+N/w)/w)=O(w^{-1/10})$.

In both arrangements premature mergers thus cost $O(w^{-1/10})$, which is
the slowest of the errors in this proof.

\emph{Step 5: good intervals.} Put $M_2=0$ with the fast labels first, and
$\ell_0=M_1+M_2$. Starting from $j_0=s_2-R$, consider the cuts
$j_k=j_0-k\ell_0$, $0\le k<\lfloor N/\ell_0\rfloor$, and the intervals of
cuts $(j_k-\ell_0,j_k]$. Call $j_k$ \emph{good} if every primary row of
coordinate greater than $j_k$ has deadline at least $j_k-M_1$. This is
determined by the initial data. By Lemma~\ref{lem:clocks}(4) each $j_k$ fails
to be good with probability at most $Cw^{-1/3}+Ce^{-c'w}$, so by Markov's
inequality more than half of them fail with probability $o(1)$. Thus, with
probability $1-o(1)$, there are at least
$\frac12\lfloor N/\ell_0\rfloor\ge c'w^{9/10}/\log w$ good starting cuts.
The upper deadline bound of Lemma~\ref{lem:clocks}(4) is also determined by
the initial data.

\emph{Step 6: a good interval produces a stop.} Let $j_0'$ be a good starting
cut and suppose no stop has occurred before cut $j_0'$; so the marked paths
are open and distinct and, by Step 1, both heads have coordinates greater
than $j_0'$. The claim is that, conditionally on the history and tests at cut $j_0'$,
if the process is still running then a stop of type (i)--(iv) occurs by cut
$j_0'-\ell_0$, inclusive, with probability at least $w^{-4/5}$, for $w$
large. Test for these stops at the ending cut as well, before recording (v)
if that cut is the end of the window.

\emph{Fast labels first.} Consider the event that no query of the interval
selects either marked head before the first stop. A head changes only when
its own row is selected, so on this event both heads stay fixed. Each head is
a free row of coordinate greater than $j_0'$, so its deadline is at least
$j_0'-M_1$ by goodness. Hence by the query of rank $j_0'-M_1$ both heads are
eligible for every remaining rank, which is a switch. Before the switch, at
most one of the two heads is a candidate at any query: if both were eligible
for the current rank $j$, both would be eligible for every free rank $\le j$,
which is a switch. So at each query before the first stop, the allowed
choices have conditional probability at least $1-20/(19w)$, and there are at
most $M_1$ such queries. A closure or a merger requires the selection of a
marked head, so it cannot occur on this event before the switch. At a query entered with no previous stop and with the observable pre-query
tests passed, condition on the history up to the query. Its answer avoids
both marked heads with probability at least $1-20/(19w)$. Retain these
answers and count an earlier stop as success, padding the remaining query
positions by automatic successes. There are at most $M_1$ positions. If a
retained history reaches cut $j_0'-M_1$ without a stop, both heads are still
free and have deadlines at least that cut, so the switch test succeeds there.
By induction over the retained query tree the conditional probability of a
stop by that ending cut is at least
\[
\Bigl(1-\frac{20}{19w}\Bigr)^{M_1}=\exp\Bigl(-\frac{40}{57}(1+o(1))\log w\Bigr)\ge w^{-3/4}
\]
for $w$ large, since $40/57<3/4$. If a failure occurs, the interval has
produced a stop; we do not need to condition on future supply.

\emph{Fast labels last.} During the first $M_2$ cuts of the interval,
require: at each primary query, neither marked head is selected; and at the
secondary query of an original marked head that is a secondary row, the
selected rank is one of the low singletons of Lemma~\ref{lem:supply}(b2).
Secondary queries of other rows are unconstrained: they cannot change a
marked head. By the upper deadline bound of Lemma~\ref{lem:clocks}(4), every
original secondary marked head $i^+$ has deadline at most $n-j_0'+M_2$, so
it is processed before cut $j_0'-M_2$; there are at most two such prescribed
selections, one per marked path, since an original secondary head stays
fixed until its own row is queried (an incoming edge at a path's tail does
not change its head). After the prescribed selection the head is the row of
the chosen singleton, which is primary and eligible at the next primary
query, and remains so: eligibility for rank $j$ means $b_i\ge j$, the ranks
are queried in decreasing order, and the head stays a free row until it is
selected. The chosen singleton is not on a marked path (Step 1),
so this selection is neither a closure nor a merger. The originally primary
heads have deadline at least $j_0'-M_1$ by goodness. After the first $M_2$
cuts, both heads are primary, and the argument for the fast labels first
applies over at most $M_1$ further primary queries. Apply the same induction
to the pre-query histories, with an already stopped history counted as
success. Charge $1-40/(19w)$ for each of at most $M_2$ primary exclusions,
$p_0/2$ for each of at most two prescribed secondary answers, and
$1-20/(19w)$ for each of at most $M_1$ primary exclusions in the suffix. The
prescription slots are fixed by the original secondary heads and the initial
schedule. Unconstrained queries have factor one. Test the switch at the
ending cut. The conditional probability of a stop by that cut is therefore at
least
\[
\Bigl(\frac{p_0}2\Bigr)^2\Bigl(1-\frac{40}{19w}\Bigr)^{M_2}\Bigl(1-\frac{20}{19w}\Bigr)^{M_1}
\ge c'(\log w)^{-7}w^{-3/4}\ge w^{-4/5}
\]
for $w$ large.

\emph{Step 7: conclusion.} Condition on initial data for which there are at
least $c'w^{9/10}/\log w$ good starting cuts and the upper deadline bound
holds. Applying Step 6 at each good starting cut in turn, the probability of
reaching cut $s_2-R-N$ without a stop of type (i)--(iv) through the
ending-cut tests is at most
\[
\bigl(1-w^{-4/5}\bigr)^{c'w^{9/10}/\log w}\le\exp\bigl(-c'w^{1/10}/\log w\bigr)\to0 .
\]
At a shared endpoint, one test suffices and a stop there counts for the
interval just completed. With Steps 2--4 this proves the lemma; every bound
used depends only on $w$ and $\varkappa$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:window}}
Let $U,V$ be independent uniform labels, independent of $\sigma$.
By~\eqref{eq:sum-squares},
\[
\E\sum_j\Bigl(\frac{L_j}n\Bigr)^2=\Pr(U\text{ and }V\text{ lie in the same cycle})
=\frac1{n^2}\sum_{u,v}\Pr(u\text{ and }v\text{ lie in the same cycle}),
\]
and the summand is symmetric in $u,v$. Call an ordered pair of vertices
\emph{admissible} if, ordered so that $s_1>s_2$ are their coordinates, it
satisfies the hypotheses of Lemma~\ref{lem:twopaths}. Since $R+N=o(n)$, all
but $o(n^2)$ ordered pairs are admissible: the others involve a coordinate
within $2R+N$ of an end of the range of Lemma~\ref{lem:supply}, the middle
vertex, or two coordinates within $3R$ of each other. For admissible pairs
Lemma~\ref{lem:twopaths} gives probability at most $\frac12+o(1)$. We now
exhibit a set of pairs of size at least $\kappa_0n^2$, with $\kappa_0>0$
absolute, on which $\Pr(\mathcal F)\ge\xi(\varkappa)$ for $n$ large, where
\[
\xi(\varkappa)=\tfrac12\bigl(1-e^{-c_{\rm cl}\varkappa^2/12}\bigr)
\]
and $c_{\rm cl}>0$ is the absolute closure constant defined below. Averaging
then gives
\[
\limsup_n\E\sum_j\Bigl(\frac{L_j}n\Bigr)^2\le\frac12-\frac{\kappa_0\xi(\varkappa)}2,
\]
which is the theorem with $\Delta(\varkappa)=\kappa_0\xi(\varkappa)/2$. The second statement
of the theorem follows as explained after its statement.

\emph{The closure constant.} In the proof of Lemma~\ref{lem:forward}, at a
regular bulk step of the early square, an open marked path closes with
conditional probability at least $c'/w^2$: the new label owns its tail hole
with probability at least $c/w$ by Lemma~\ref{lem:encounters}(2), and given
the hole injection its head owns the new rank with probability at least $c/w$
by Lemma~\ref{lem:encounters}(1). The same holds at a regular bulk step of a
late square, since Lemma~\ref{lem:encounters} covers both squares: in the
late square $[k+1,n]$ the tail of an open path is a hole, its head is a kept
head, and the path closes when the new label $k$ owns the tail and the head
owns the new rank $k$. In the two-colour exposure of
Lemma~\ref{lem:twocolour}, the potential decreases by the factor
$1-c_0/w^2$ at regular steps. Let $c_{\rm cl}=\min(c',c_0)$.

\emph{Fast labels first.} Take the pairs with $s_1\in[3n/4,7n/8]$ and
$s_2\in[n/8,n/4]$, in either order; there are at least $n^2/40$ of them for
$n$ large. Observe the late squares $[k+1,n]$ for $k=s_1-1,s_1-2,\dots,
\lfloor n/2\rfloor$. The first contains $s_1$, and there are at least $n/5$
steps, all in the bulk since $n\asymp\varkappa^2w^2$. By the fixed-step estimates in
the proof of Lemma~\ref{lem:irregular}, a step is irregular with probability
at most $C_pw^{-p}+4e^{-c'w}$, so some step is irregular with probability
$O(nw^{-p})=o(1)$. Let $O_k$ indicate that the path of $s_1$ is open in the
square $[k+1,n]$, and let $f_k=1-c_{\rm cl}/w^2$ if the step from $k$ is
regular and $f_k=1$ otherwise. As in the proof of Lemma~\ref{lem:forward},
$O_k/\prod f$ is a nonnegative supermartingale with initial value at most
one, so the probability that the path is open in the square
$[\lfloor n/2\rfloor+1,n]$ while all steps are regular is at most
\[
\Bigl(1-\frac{c_{\rm cl}}{w^2}\Bigr)^{n/5}\le\exp\Bigl(-\frac{c_{\rm cl}n}{5w^2}\Bigr)\to e^{-c_{\rm cl}\varkappa^2/5}.
\]
If the cycle of $s_1$ closes within this square, all its vertices are ranks
greater than $n/2>s_2+R$, so all its edges are revealed at cut $s_2+R$ of the
top-down exposure, and $\mathcal F$ occurs. Hence
$\Pr(\mathcal F)\ge1-e^{-c_{\rm cl}\varkappa^2/5}-o(1)\ge\xi(\varkappa)$ for $n$ large.

\emph{Fast labels last.} Take both marks of the form $i^+$, with folded
layers $n+1-s_1\in[n/10,n/8]$ and $n+1-s_2\in[n/3,3n/8]$, in either order;
there are at least $n^2/600$ such pairs for $n$ large. Consider the
two-colour permutation of the coupling in Lemma~\ref{lem:comparison}, in
which the vertex $s_1^+$ lies in layer $n+1-s_1$, and grow its kept set by
layers from $n+1-s_1$ up to $\lfloor n/4\rfloor$, as in the proof of
Lemma~\ref{lem:twocolour}. There are at least $n/9$ steps, all in the bulk,
and again some step is irregular with probability $o(1)$. The potential of
Lemma~\ref{lem:twocolour} starts at most at $1+\kappa/w$, is at least one
while the path is open, and decreases by the factor $1-c_{\rm cl}/w^2$ at
regular steps. So with probability at least
\[
1-\Bigl(1+\frac\kappa w\Bigr)e^{-c_{\rm cl}n/(9w^2)}-o(1)
\]
the auxiliary cycle of $s_1^+$ lies in the folded layers at most
$\lfloor n/4\rfloor$. By Lemma~\ref{lem:comparison}(a),(b), with
$L=m-\lfloor n/4\rfloor$ in~\eqref{eq:M-tail}, the
actual and auxiliary permutations give the same owner to every rank in these
layers, except with probability $o(1)$; then this auxiliary cycle is a cycle
of $\sigma$. Its primary ranks are at least $n+1-\lfloor n/4\rfloor>s_2+R$,
since $s_2\le2n/3+1$, so their edges are revealed at cut $s_2+R$. Its
secondary ranks are at most $\lfloor n/4\rfloor$, and by
Lemma~\ref{lem:clocks}(3) their owners have deadline at most
$n/4+R/10<n-s_2-R$, since $n-s_2-R\ge n/3-R-1$; so these edges are revealed
too. Hence the cycle is closed at cut $s_2+R$, and
$\Pr(\mathcal F)\ge1-e^{-c_{\rm cl}\varkappa^2/9}-o(1)\ge\xi(\varkappa)$ for $n$ large.

Taking $\kappa_0=1/600$ covers both arrangements. \qed

\subsection{No macroscopic preserved cut}
For bounded $w$, cycles were confined by cuts that the permutation preserves
(Lemma~\ref{lem:fixed-width}). In the window no such cut exists at
macroscopic distance from the ends, which is why the proof above uses the
switch of Lemma~\ref{lem:switch} instead.

\begin{proposition}\label{prop:nocut}
Let $nd_n^2\to\varkappa^2\in(0,\infty)$ and fix $0<\eps<1/4$. With probability
tending to one: with the fast labels first, $\sigma([q])\ne[q]$ for every
$q\in[\eps n,(1-\eps)n]$; with the fast labels last, $\sigma(O_q)\ne O_q$ for
every $q\in[\eps n,(1/2-\eps)n]$, where $O_q=[q]\cup[n-q+1,n]$.
\end{proposition}

\begin{proof}
With the fast labels first, fix $q$ in the range and compare the
$\lfloor w\rfloor$ disjoint pairs of labels $(q+1-j,q+j)$,
$1\le j\le\lfloor w\rfloor$. The ratio of their rates is
$e^{d(2j-1)}\le e^2$, so the later label finishes first with probability
$1/(1+e^{d(2j-1)})\ge1/(1+e^2)$, independently over the pairs. If
$\sigma([q])=[q]$, every clock of $[q]$ finishes before every clock outside,
so none of these inversions occurs. This has probability at most
$(1-1/(1+e^2))^{\lfloor w\rfloor}\le e^{-c'w}$, and a union bound over the
$n=O_\varkappa(w^2)$ cuts gives $o(1)$.

With the fast labels last use~\eqref{eq:reflection}: the permutation is
$\sigma\circ r$ with $\sigma$ fast first, and since $r(O_q)=O_q$, the set
$O_q$ is preserved by $\sigma\circ r$ exactly when it is preserved by
$\sigma$. By Lemma~\ref{lem:clocks}(3), applied to $\sigma$, with probability
$1-o(1)$ no label moves by more than $R/20=o(n)$, while $[q]$ and
$[n-q+1,n]$ are at distance at least $2\eps n$. So $\sigma(O_q)=O_q$ would
force $\sigma([q])=[q]$, which was just excluded for all $q$ in the range.
\end{proof}

\subsection{No dust}\label{ss:nodust}
This subsection gives the proof of Theorem~\ref{thm:nodust}. The proof uses the time bins
of Section~\ref{sec:pd}, but only inside finitely many local regions, each of
which ends in its own residual matching. The residual matchings are close to
uniform, yet the paths they complete may be long, built from edges revealed
outside the region. The cycles they complete are controlled by an exact
bound for uniform completion with arbitrary weights
(Lemma~\ref{lem:nodust-completion}), which needs no bound on the largest
path. In particular, no preserved cut is used; by
Proposition~\ref{prop:nocut} there is none at macroscopic distance from the
ends.

We keep the conventions stated at the start of this section, with
$D=d(n-1)$. Since $nd_n^2\to\varkappa^2$, for all sufficiently large $n$
\begin{equation}\label{eq:nodust-window}
\varkappa^2/2\le n/w^2\le2\varkappa^2 .
\end{equation}
Unqualified constants $c,C$ are positive and absolute, and may change between
displays; they do not depend on $n$, $d$, $H$, $\eps$ or the number $Q$ of
pieces introduced below. A subscript $\varkappa$ marks dependence on
$\varkappa$.

\begin{lemma}[Weighted completion]\label{lem:nodust-completion}
Let $a_1,\dots,a_k>0$ and let $\pi$ be a uniform permutation of $[k]$. For
every $t\ge0$,
\[
\E\sum_{\gamma}a(\gamma)\,\one_{a(\gamma)\le t}\le t,
\qquad a(\gamma)=\sum_{i\in\gamma}a_i,
\]
the sum running over the cycles $\gamma$ of $\pi$.
\end{lemma}

\begin{proof}
A specified $j$-element subset of $[k]$ forms one cycle of $\pi$ with
probability $(j-1)!(k-j)!/k!$, which is $1/j$ times the probability that it
is the set of the first $j$ entries of a uniform ordering
$I_1,\dots,I_k$ of $[k]$. With $S_j=\sum_{h\le j}a_{I_h}$, summing over
subsets therefore gives
\[
\E\sum_\gamma a(\gamma)\one_{a(\gamma)\le t}
=\sum_{j=1}^k\frac1j\,\E\bigl[S_j\one_{S_j\le t}\bigr]
=\E\sum_{j=1}^k a_{I_j}\one_{S_j\le t},
\]
the second equality by exchangeability of the first $j$ positions. Since the
weights are positive, $S_j$ increases in $j$, and the last sum is the largest
partial sum $S_j$ not exceeding $t$, or zero. It is at most $t$ for every
ordering.
\end{proof}

A partially exposed permutation consists of closed cycles and open paths. We
say that its unexposed edges form $r$ \emph{matching parts} if the free heads
and free tails split into $r$ blocks, each with as many free heads as free
tails, every bijection within a
block is allowed, and the bijections of different blocks are independent.

\begin{lemma}[Completing matching parts]\label{lem:nodust-parts}
If the unexposed edges form $r$ matching parts, each uniform, then the
expected number of vertices in cycles completed by them and of length at most
$t$ is at most $rt$. More generally, let $B$ be a set of vertices fixed by
the conditioning. If the conditional law of the unexposed edges is within
total variation distance $\delta$ of a product of $r$ uniform matchings, the
expected number of vertices of $B$ in cycles of length at most $t$ completed
by these edges is at most $rt+|B|\delta$.
\end{lemma}

\begin{proof}
Fix one part and condition on the completion of all the others. Deleting the
edges of the fixed part leaves closed cycles and $k$ open paths, where $k$
is the number of its free heads, and completing the part uniformly is a
uniform permutation of these paths. Lemma~\ref{lem:nodust-completion}, with
the vertex counts of the paths as weights, bounds the expected number of
vertices in short cycles using an edge of this part by $t$. Every completed
cycle uses an edge of some part, so summing over the $r$ parts gives $rt$.
The count restricted to $B$ lies in $[0,|B|]$, so a coupling at total
variation distance $\delta$ costs at most $|B|\delta$.
\end{proof}

The paths may be arbitrarily long, for instance through edges revealed far
away; the lemma does not care. We also need Lemma~\ref{lem:holdback} without
its hypothesis that no other matching remains.

\begin{lemma}[Holding back, with other parts unexposed]\label{lem:nodust-holdback}
Let $k$ slots of one matching part be held back, and let $K$ be the switch
bound inside that part. The closure bound of Lemma~\ref{lem:holdback} holds
for this part when other matching parts remain unexposed during the phase.
\end{lemma}

\begin{proof}
Run the exploration of the proof of Lemma~\ref{lem:holdback} inside the
part, and stop it also when it reaches a head whose slot lies in another
part. It uses only that the $k$ held slots of the part stay free and the
switch bound inside the part; unexposed edges of other parts create no
further heads or tails in the part and change neither fact.
\end{proof}

\emph{Local regions.} Let $Q\ge2$ be an even integer with
\begin{equation}\label{eq:nodust-L}
L=D/Q\ge20,
\end{equation}
and cut $[0,D]$ into the \emph{pieces} $P_q=[qL,(q+1)L]$, $0\le q<Q$, with a
fixed half-open convention. Inside a piece $[A,B]$ put
$b=\lfloor(L-6)/2\rfloor$ and use the left unit bins $[A+h,A+h+1]$, the
right unit bins $[B-h-1,B-h]$, $0\le h<b$, which form \emph{shell} $h$, and
the \emph{core} $[A+b,B-b]$, of length in $[6,8)$. Shells are processed in
increasing $h$, the core last; the subdivision is symmetric under the
reflection of the piece. A \emph{region} is one piece for the fast labels
first, and a reflected pair $P_q\cup P_{Q-1-q}$, reflection being $x\mapsto
D-x$ on log-time, for the fast labels last; in the second case the four unit
bins of shell $h$ are processed, in a fixed order, before shell $h+1$, and
the two cores last. Let $r$ be the number of cores of a region, so $r=1$ or
$r=2$.

For a region, reveal the ordered clock values, the bin memberships, all
assignments of labels whose clocks lie outside the region, and inside the
region the assignments of exceptional labels, with exceptional as in
Section~\ref{sec:pd}. This is an admissible conditioning in
Lemma~\ref{lem:cond-assign}. The outside assignments may connect distant
vertices into long paths, and nothing is assumed about them.

Call a label \emph{good} if its nominal log coordinate $\eta_i$ lies at
distance at least $8\log w$ from both endpoints of its piece, and let
$\mathcal B_q$ be the set of good labels with $\eta_i\in P_q$. The labels
that are not good number at most
\begin{equation}\label{eq:nodust-boundary}
CQ(w\log w+1).
\end{equation}
A good label's outgoing edge is revealed initially only if its clock leaves
its piece, which has probability at most $\Pr(|G_i|>8\log w)\le2w^{-8}$, or
if it is exceptional. Every bin used has endpoint ratio at most $e^8$, so an
exceptional clock has $E_i=\theta_iT_i\ge H/(e^8-1)$. With
$c_0=1/(e^8-1)$, a good label therefore lies in a closed cycle after the
initial revelation with probability at most
\begin{equation}\label{eq:nodust-initial}
2w^{-8}+e^{-c_0H},
\end{equation}
since such a cycle contains its revealed outgoing edge. This needs no bound
on the sizes of the initial components.

\begin{lemma}[External slots in a region]\label{lem:nodust-external}
There are absolute $H_0,w_0,C,c>0$ such that if $H\ge H_0$, $w\ge w_0$
and~\eqref{eq:nodust-L} holds, then for either arrangement each region has
an event $\Gamma$, determined by the initial conditioning, on which every
unit bin of the region has at least $cw$ external slots, in the sense of
Lemma~\ref{lem:block}, when its shell is processed, and
\[
\Pr(\Gamma^c)\le C(D/Q+1)e^{-cw}.
\]
The constants do not depend on the position of the region or on $Q$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:bins}, a unit bin $I=[h,h+1]\subseteq[0,D]$ has
$cw\le m_I\le Cw$ and a deterministic rank interval $J_I$ with $|J_I|\ge cw$,
contained in its rank slots except with probability $Ce^{-cw}$, all of whose
ranks have $|d(j-1)-h|\le A_1$; that lemma allows any real $h$. Assign to
$I$ a \emph{witness window}: with the fast labels first, $[A+h+2,A+h+3]$ for
the left bin $[A+h,A+h+1]$ of a piece $[A,B]$ and $[B-h-3,B-h-2]$ for the
right bin; with the fast labels last, the reflection $x\mapsto D-x$ of that
window. The window lies in shell $h+2$ or in a core, of the same piece or of
the reflected piece, so in a bin processed strictly later. For $j\in J_I$,
$\eta_j=d(j-1)$ with the fast labels first and $\eta_j=D-d(j-1)$ with the
fast labels last, so in both cases $\eta_j$ lies within an absolute distance
of the window. Hence label $j$'s clock lies in the window with probability
at least an absolute $p>0$, independently over $j\in J_I$, and on that event
$E_j$ is bounded by an absolute constant, so label $j$ is not exceptional
there once $H\ge H_0$. By Lemma~\ref{lem:bernoulli}, at least $p|J_I|/2$
ranks of $J_I$ have this property, except with probability $Ce^{-cw}$. By the
last statement of Lemma~\ref{lem:bins}, applied with a fixed small $\delta$,
at most half as many slots of $I$ are owned by exceptional labels, except
with probability $Ce^{-cw}$. Since increasing $H$ only shrinks the set of
exceptional labels, this bound, once valid at $H_0$, holds with the same
constants for every $H\ge H_0$.

A surviving rank $j$ is a singleton when shell $h$ starts: its slot lies in
$I$ and is not owned by an exceptional label, and its own clock lies in a
later bin of the region and is not exceptional, so neither edge was
revealed, whatever was exposed before. Its head is outside the free labels
of $I$, so the slot is external. As in the proof of
Lemma~\ref{lem:external}, let $\Gamma$ be the event that every unit bin of
the region has at least $cw$ ranks with the observable part of these
properties (slot in $I$, not owned by an exceptional label, label not
exceptional and in a later bin); it is determined by memberships, ordered
values and exceptional assignments, and the witness events only bound its
probability. A region has at most $C(D/Q+1)$ unit bins, and a union bound
finishes the proof. The global hypothesis $nd^2\to0$ of
Lemma~\ref{lem:external} is not needed here, because the union bound runs
over one region only.
\end{proof}

\begin{lemma}[Reduction to residual matchings]\label{lem:nodust-residual}
In the setting of Lemma~\ref{lem:nodust-external}, each region has an
exposure after which the unexposed edges are its $r$ residual matching
parts, such that every good label of the region lies in a closed component
before the residual matchings with probability at most
\begin{equation}\label{eq:nodust-closed}
2w^{-8}+e^{-c_0H}
+Ce^H\Bigl(\frac{D}{Qw}+\frac{1}{w^{1/4}}\Bigr)
+C(D/Q+1)e^{-cw^{1/4}},
\end{equation}
and such that on an event of the initial conditioning whose complement is
counted in~\eqref{eq:nodust-closed}, the conditional law of the residual
parts is within total variation distance
\begin{equation}\label{eq:nodust-delta}
\delta\le CHw^{-1/2}
\end{equation}
of a product of $r$ uniform matchings. The constants do not depend on $H$.
\end{lemma}

\begin{proof}
Process the unit bins in shell order. Their free labels are not exceptional,
so each has switch bound $e^H$ by Lemma~\ref{lem:cond-assign}, and on $\Gamma$
Lemma~\ref{lem:block}(a) bounds the probability that the component of a
given good label closes during one unit bin by $Ce^H/w$. That component may
run through paths built from outside edges; the bound does not depend on
it. Summing over at most $CD/Q$ unit bins gives $Ce^HD/(Qw)$.

In a core with log-time $[u,v]$ put $a=e^u$ and hold back its free slots with
ordered times in $[ae^2,ae^2+aw^{-3/4}]$; their number $k$ is determined by
the initial data. As in the proof of Proposition~\ref{prop:central}, at least
$cw$ labels have $\theta_ia$ between two absolute constants, each falls in
this window with probability at least $cw^{-3/4}$ and is then not
exceptional, while the expected total number of clocks in the window is at
most $Cw^{1/4}$ by the bound $F'\le Cw$ in the proof of
Lemma~\ref{lem:bins}. By Lemma~\ref{lem:bernoulli},
$cw^{1/4}\le k\le Cw^{1/4}$ except with probability $Ce^{-cw^{1/4}}$; the lower
bound counts nonexceptional labels only, so exceptional assignments cannot
remove these slots. Expose the other free slots of each core. By
Lemma~\ref{lem:nodust-holdback}, with the other core possibly still
unexposed, closure during this phase has probability at most
$Ce^H/w^{1/4}$. Adding~\eqref{eq:nodust-initial} and the probabilities
of $\Gamma^c$ and of the bad core counts gives~\eqref{eq:nodust-closed}.

Every residual label of a core is not exceptional, so
$\theta_i\le H/(a(e^{v-u}-1))\le CH/a$, and all residual times lie in an
interval of length $aw^{-3/4}$. For two complete assignments of one residual
part the logarithms of the weights~\eqref{eq:matching-weight} differ by at
most $k\cdot(CH/a)\cdot aw^{-3/4}\le CHw^{-1/2}$. The residual parts keep the
product form of Lemma~\ref{lem:cond-assign} after the exposures above, and
Lemma~\ref{lem:final}(a), applied to each part and summed over the $r\le2$ parts (total variation is subadditive over products), gives~\eqref{eq:nodust-delta}.
\end{proof}

\begin{lemma}[The dust bound]\label{lem:nodust-bound}
In the setting of Lemma~\ref{lem:nodust-external}, for either arrangement
and every $\eps>0$,
\begin{equation}\label{eq:nodust-bound}
\begin{split}
\E M_n(\eps)\le C\biggl[&
\frac{Q(w\log w+1)}n+w^{-8}+e^{-c_0H}
+e^H\Bigl(\frac{nd^2}{Q}+\frac{1}{w^{1/4}}\Bigr)\\
&+Q\eps+Hw^{-1/2}+(D+1)e^{-cw^{1/4}}\biggr].
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
Put $t=\lfloor\eps n\rfloor$. The labels that are not good contribute at
most~\eqref{eq:nodust-boundary} divided by $n$. For a good label of
$\mathcal B_q$ we use the exposure of Lemma~\ref{lem:nodust-residual} of the
region containing $P_q$. These are separate exposures of the same law, one
for each region, used to bound separate expectations; they need not be
realised jointly, since only linearity of expectation is used. In the
exposure of a region, a good label in a cycle of length at most $t$ either
lies in a closed component before the residual matchings,
with probability~\eqref{eq:nodust-closed}, or is in a cycle of length at
most $t$ completed by the residual parts. By Lemma~\ref{lem:nodust-parts}
with $B$ the good labels of the region, the expected number of the latter is
at most $rt+|B|\delta$ on the good event; on its complement we use the
bound $|B|$, already counted in~\eqref{eq:nodust-closed}. Summing over the
regions, the numbers $r$ add up to $Q$ and the sets $B$ are disjoint. Using
$D/w=(n-1)d^2\le nd^2$ in~\eqref{eq:nodust-closed}, and
\eqref{eq:nodust-delta}, gives~\eqref{eq:nodust-bound}.
\end{proof}

With the fast labels last this argument removes no cycle because it meets
the centre. Lemma~\ref{lem:comparison} confines the cycles that meet a
central band only to a set of size $O(w^2)$, which is of order $n$ in the
window and so useless here. Instead, a cycle through the centre that
contains a good label is charged through that label's own exposure, and the
labels near the centre that are not good are charged by their number. In
particular the bound covers the short odd cycles.

\begin{proof}[Proof of Theorem~\ref{thm:nodust}]
\emph{No dust.} Fix $H\ge H_0$ and an even $Q\ge2$. In the window $w$ and $D$
are of order $\sqrt n$, so~\eqref{eq:nodust-L} and $w\ge w_0$ hold for large
$n$, and Lemma~\ref{lem:nodust-bound} with~\eqref{eq:nodust-window} gives
\[
\limsup_{n\to\infty}\E M_n(\eps)\le
C\Bigl(e^{-c_0H}+\frac{e^H\varkappa^2}{Q}+Q\eps\Bigr).
\]
Given $\rho>0$, choose first $H$, then $Q$, then $\eps$, so that each term is
below $\rho/3$. Since $\E M_n(\eps)$ increases in $\eps$, the limit as
$\eps\downarrow0$ exists and is at most $\rho$.

\emph{The rate.} If $\eps<1/n$ no cycle qualifies and $M_n(\eps)=0$. For
$1/n\le\eps\le1$ take
\[
Q=2\lceil\eps^{-1/8}\rceil,\qquad H=H_0+\tfrac1{32}\log(1/\eps).
\]
Then $Q\le4\eps^{-1/8}\le4n^{1/8}$ and $H\le H_0+(\log n)/32$, so $D/Q$ is at
least of order $n^{3/8}$ and~\eqref{eq:nodust-L} holds for all large $n$,
uniformly in $\eps$; the constants of Lemma~\ref{lem:nodust-bound} do not
depend on $H$ or $Q$. The three terms of~\eqref{eq:nodust-bound} that depend
on $\eps$ through $H$ and $Q$ are bounded by constants times
\[
\eps^{c_0/32}=\eps^{2a},\qquad \varkappa^2\eps^{3/32},\qquad\eps^{7/8},
\]
and by~\eqref{eq:nodust-window} the remaining terms are at most
$C_\varkappa$ times
\[
n^{-3/8}\log n+n^{-4}+n^{-3/32}+(1+\log n)n^{-1/4}
+(1+\sqrt n)e^{-c_\varkappa n^{1/8}};
\]
for instance $e^H/w^{1/4}\le C_\varkappa n^{1/32-1/8}$. Since
$a<3/32$, all of these are at most $C_\varkappa n^{-a}\le C_\varkappa\eps^a$,
and so is each of the three $\eps$-dependent terms. This gives
$\E M_n(\eps)\le C_\varkappa\eps^a$ for $n\ge n_0$, with $n_0$ not depending
on $\eps$.

\emph{Limits have mass one.} At most $K$ cycles have length greater than
$n/K$, so $\sum_{j\le K}L_j/n\ge1-M_n(1/K)$. The function
$f_K(x)=1-\sum_{j\le K}x_j$ is bounded and continuous on $\overline\nabla$.
If $(L_j/n)_j$ converges in distribution to $\Lambda$ along a subsequence,
then $\E_\Lambda f_K=\lim\E f_K(L/n)\le\limsup_n\E M_n(1/K)$. As
$K\to\infty$, $f_K$ decreases to $1-\sum_jx_j\ge0$, so by monotone
convergence and the first part, $\E_\Lambda(1-\sum_jx_j)=0$.
\end{proof}

\section{Exponential tails and the largest cycle}\label{sec:tails}

This section proves Theorems~\ref{thm:tail} and~\ref{thm:largest}. The upper
bounds come from a sharper form of Lemma~\ref{lem:irregular}: irregular steps
are rare with exponentially small probability (Lemma~\ref{lem:freq}). Fed
into the survival arguments of Sections~\ref{sec:diagonal}
and~\ref{sec:fastlast}, this gives exponential bounds on how far a cycle
travels, in both directions (Lemmas~\ref{lem:directional}
and~\ref{lem:bounded-tails}), hence exponential tails for $|C_s|$; the bound on
$L_1$ follows by counting the labels in large cycles. The lower bounds come
from independent local trials.

The constants of Lemma~\ref{lem:irregular}, the bulk, the regular steps and
the early, late and joint filtrations are those of
Section~\ref{sec:diagonal}. We put $\bar A=A_0+4$, so that the thresholds in
the proof of Lemma~\ref{lem:irregular} are $t_\pm=e^{\pm\bar A}/\theta_k$.

\subsection{An exponential bound for irregular steps}

\begin{lemma}[Exponential frequency bound]\label{lem:freq}
For every fixed $\delta>0$ there are $w_0(\delta)$ and $c_\delta,C_\delta>0$
such that, for $w\ge w_0(\delta)$ and every run of $N$ consecutive bulk steps
of the early, the late or the joint filtration,
\[
\Pr(J_N>\delta N/w)\le C_\delta e^{-c_\delta N/w^2},
\]
uniformly in $m$ and in the position of the run.
\end{lemma}

\begin{proof}
We treat one map; for the joint filtration the two maps are handled
separately, each with half of the allowed count. Let $I$ be the set of the
$N$ natural cuts $k$ of the run. Recall from the proof of
Lemma~\ref{lem:irregular} that a step from $k$ is irregular only if the
\emph{proxy failure} at $k$ occurs or, for a late square, the conditional
condition on $Z_k$ fails. The proxy failure is the union of the threshold
failure ($T_{(k)}$ or $T_{(k+1)}$ outside $[t_-,t_+]$) and the events
$S_l>Cw$, $l=1,2,3$; it has probability at most $C_pw^{-p}$ for a fixed
$p\ge12$. The threshold failure is expressed through the counts
$\sum_i\ind{T_i\le t_\pm}$: it does not occur when these are at most $k-1$
and at least $k+1$ respectively. We split the irregular steps into three
kinds and allot each kind the count $\delta N/(3w)$.

\emph{Truncation.} Let $R=\lceil Kw\log w\rceil$ with $K$ a large absolute
constant. The \emph{truncated proxy} at $k$ is computed with $E_i$ replaced
by $1$, that is $T_i$ replaced by $1/\theta_i$, for every label with
$|i-k|>R$. Since $d|i-k|>K\log w>\bar A$, the replaced clock of a label
$i<k-R$ lies below $t_-$ and that of a label $i>k+R$ above $t_+$: such labels
contribute $1$ and $0$ to the threshold counts, and nothing to $S_1,S_2,S_3$.
If the truncated and the actual proxies at $k$ differ, some label with
$|i-k|>R$ has its clock on the other side of a threshold. For $i>k+R$ and
the threshold $t_+$ this means $\eta_i+G_i\le d(k-1)+\bar A$, that is
$-G_i\ge d(i-k)-\bar A$, and the other cases are the same. So in every case
\begin{equation}\label{eq:remote}
w\bigl(|G_i|+\bar A\bigr)\ge|i-k| .
\end{equation}
By~\eqref{eq:gumbel-tails}, $\Pr(|G|\ge v)\le2e^{-v}$ for all real $v$, so
the probability that~\eqref{eq:remote} holds for some $|i-k|>R$ is at most
$\sum_{|i-k|>R}2e^{\bar A-d|i-k|}\le Cwe^{-R/w}\le Cw^{1-K}$. Taking
$K\ge p+1$, the truncated proxy at $k$ fails with probability at most
$C_pw^{-p}$.

\emph{Truncated failures.} Let $X_k$ indicate the truncated proxy failure at
$k\in I$. It depends only on the $E_i$ with $|i-k|\le R$, so with $h=2R+1$,
the $X_k$ in one residue class modulo $h$ are independent. For $t\ge0$,
Hölder's inequality with $h$ factors gives
\[
\E e^{t\sum_kX_k}\le\prod_{b}\Bigl(\E e^{th\sum_{k\in b}X_k}\Bigr)^{1/h}
=\prod_b\prod_{k\in b}\bigl(1+\Pr(X_k=1)(e^{th}-1)\bigr)^{1/h}
\le\exp\Bigl(\frac{C_pNw^{-p}(e^{th}-1)}h\Bigr),
\]
the products running over the residue classes $b$. Choose $t$ with
$th=\log w$. Then $e^{th}-1\le w$ and, for $w$ large,
$t\ge1/(3Kw)$. By exponential Markov, for $\zeta>0$,
\[
\Pr\Bigl(\sum_kX_k>\frac{\zeta N}w\Bigr)\le\exp\Bigl(-\frac{\zeta N}{3Kw^2}+C_pNw^{-p}\Bigr)
\le\exp\Bigl(-\frac{\zeta N}{4Kw^2}\Bigr)
\]
for $w\ge w_0(\zeta)$, since $p\ge12$.

\emph{Cuts changed by remote clocks.} The number $Y$ of cuts $k\in I$ at
which the truncated and the actual proxies differ is at most the number of
pairs $(i,k)$ with $k\in I$, $|i-k|>R$ and~\eqref{eq:remote}. For a label
$i$ put $b_i=\max(R,\operatorname{dist}(i,I))$; every $k\in I$ with
$|i-k|>R$ has $|i-k|\ge b_i$. There are at most two integers $k$ at each
distance from $i$, so the number of $k$ with
$b_i\le|i-k|\le w(|G_i|+\bar A)$ is at most
$2\bigl(w(|G_i|+\bar A)-b_i+1\bigr)_+\le2wH_i$, where
\[
H_i=\Bigl(|G_i|+\bar A+2-\frac{b_i}w\Bigr)_+ .
\]
Hence $Y\le2w\sum_iH_i$. The $H_i$ are independent, and
$\Pr(H_i>u)\le2e^{\bar A+2}e^{-b_i/w-u}$ for $u>0$, so
\[
\E e^{H_i/2}=1+\int_0^\infty\tfrac12e^{u/2}\Pr(H_i>u)\dd u\le1+Ce^{-b_i/w}.
\]
Summing a geometric series over the labels outside $I$ and its
$R$-neighbourhood,
\[
\sum_ie^{-b_i/w}\le(N+2R+1)e^{-R/w}+2\sum_{r>R}e^{-r/w}\le(N+2R+3w)w^{-K}.
\]
So by exponential Markov, for $N\ge w^2$ and $K\ge4$,
\[
\Pr\Bigl(Y>\frac{\zeta N}w\Bigr)\le\Pr\Bigl(\sum_i\frac{H_i}2>\frac{\zeta N}{4w^2}\Bigr)
\le\exp\Bigl(-\frac{\zeta N}{4w^2}+C(N+2R+3w)w^{-K}\Bigr)\le Ce^{-\zeta N/(8w^2)}
\]
for $w$ large. For $N<w^2$ the bound $C_\delta e^{-c_\delta N/w^2}$ is at
least one once $C_\delta\ge e^{c_\delta}$, so there is nothing to prove.

\emph{The conditional condition on $Z_k$.} Recall from the proof of
Lemma~\ref{lem:irregular} the events $B_k\subset D_k$, where $D_k$ depends
only on the $E_i$ of the window $[k-\lfloor\rho w\rfloor,k)$ and has
probability at most $e^{-c'w}$, and that $B_k$ is observed after at most
$h_0=\lceil\rho w\rceil+2$ further steps. Let
$q_k=\E(\one_{B_k}\mid\text{observation at }k)$. Off the proxy failure at
$k$, the condition on $Z_k$ fails exactly when $q_k>1/4$. Split the steps of
the run into residue classes modulo $h_0$, in the order of the run. Within a
class, $\one_{B_k}$ is observed before the next $q$ in the class is
evaluated, and with $\gamma_0=1-e^{-1}$,
\[
\E\bigl[e^{\gamma_0 q_k-\one_{B_k}}\bigm|\text{observation at }k\bigr]
=e^{\gamma_0 q_k}\bigl(1-q_k+q_ke^{-1}\bigr)=e^{\gamma_0 q_k}(1-\gamma_0 q_k)\le1 .
\]
Conditioning successively on the observations along the class gives
$\E\exp\sum_{k\in\text{class}}(\gamma_0 q_k-\one_{B_k})\le1$, and Hölder's
inequality over the $h_0$ classes gives
\[
\E\exp\Bigl(\frac1{h_0}\sum_k\bigl(\gamma_0 q_k-\one_{B_k}\bigr)\Bigr)\le1 .
\]
The windows of the $D_k$ in one class are disjoint, so these events are
independent, and the same use of Hölder's inequality gives
$\E\exp(h_0^{-1}\sum_k\one_{D_k})\le\exp((e-1)Ne^{-c'w}/h_0)$.

Put $u=\zeta N/(4w)$. More than $\zeta N/w$ steps with $q_k>1/4$ force
$\sum_kq_k\ge u$. Then either $\sum_k(\gamma_0 q_k-\one_{B_k})\ge\gamma_0 u/2$,
or $\sum_k\one_{D_k}\ge\sum_k\one_{B_k}\ge\gamma_0 u/2$. By exponential Markov
the two events have probabilities at most $e^{-\gamma_0 u/(2h_0)}$ and
$\exp(-\gamma_0 u/(2h_0)+(e-1)Ne^{-c'w}/h_0)$. Since $h_0\le2\rho w$, both are
at most $C\exp(-c_\zeta N/w^2)$.

\emph{Conclusion.} $J_N$ is at most the number of truncated proxy failures,
plus $Y$, plus the number of steps with $q_k>1/4$ that are not proxy
failures. Applying the three bounds with $\zeta=\delta/3$ (or $\delta/6$ for
the joint filtration) proves the lemma.
\end{proof}

\subsection{Directional tails}

\begin{lemma}[Directional tails]\label{lem:directional}
There are absolute constants $w_1,a,C>0$ such that the following holds for
$w\ge w_1$. Let $\sigma$ be the fast-first permutation of $[m]$, whose layers
are its labels, or the two-colour permutation of Lemma~\ref{lem:twocolour},
and let $v$ be a vertex in layer $i$. For every integer $H\ge0$, each of the
probabilities that the cycle of $v$ contains a vertex of layer at least
$i+H$, or a vertex of layer at most $i-H$, is at most $Ce^{-aH/w^2}$.
\end{lemma}

\begin{proof}
\emph{The four exposures.} For the fast-first permutation, upwards we use
the early squares $[k]$, $k\ge i$, as in Lemma~\ref{lem:forward}, and
downwards the late squares $[k+1,m]$, $k\le i-1$. In both, an open path
containing $v$ has a hole as its tail and a kept head as its head, and at a
regular bulk step it closes with conditional probability at least $c'/w^2$:
the new label owns the tail with probability at least $c/w$ by
Lemma~\ref{lem:encounters}(2), and, given the hole injection, the head owns
the new rank with probability at least $c/w$ by
Lemma~\ref{lem:encounters}(1). For the two-colour permutation, upwards we
grow the kept layers $[j]$, $j\ge i$, as in the proof of
Lemma~\ref{lem:twocolour}. Downwards we grow the kept layers $[j,m]$,
$j\le i$: the observation of $U$ is then its late square at $j-1$, and that
of $V$, whose index of layer $\ell$ is $m+1-\ell$, is its early square at
$m-j+1$. So the early and late roles of the two maps are exchanged. The proof
of Lemma~\ref{lem:twocolour} used only Lemma~\ref{lem:encounters}, which
covers both squares, so its potential (closed $0$, state $0$ potential $1$,
state $1$ potential $1+\kappa/w$) again satisfies: at a regular step the
expected potential is at most $1-c_0/w^2$ times its current value, and at an
irregular step at most $1+\kappa/w$ times.

\emph{Survival.} Let $\Phi$ be the open indicator (fast first) or the
potential (two-colour), and let $f$ be the predictable factor of each step:
$1-c_0/w^2$ at regular steps, and $1$ (fast first) or $1+\kappa/w$
(two-colour) at irregular steps, with $c_0\le c'$. As in the proof of
Lemma~\ref{lem:twocolour}, $\Phi$ divided by the product of the factors is a
nonnegative supermartingale with initial value at most $1+\kappa/w\le2$, and
on a run of $N$ bulk steps with $J_N\le\delta N/w$, for a small absolute
$\delta$, the product of the factors is at most $e^{-c_0N/(2w^2)}$. Since
$\Phi\ge1$ on open paths,
\[
\Pr(\text{open after }N\text{ bulk steps})\le2e^{-c_0N/(2w^2)}+\Pr(J_N>\delta N/w)
\le2e^{-c_0N/(2w^2)}+C_\delta e^{-c_\delta N/w^2}
\]
by Lemma~\ref{lem:freq}.

\emph{Distance.} If the cycle of $v$ contains a vertex of layer $i+H$, the
path of $v$ is still open when the kept set is the layers $[i+H-1]$; the
downward case is symmetric. The steps between are bulk steps except for at
most $2Bw+O(1)$ steps at the two ends of $[1,m]$, so the bulk steps among
them form one run of length at least $H/2$ when $H\ge C'w$. This gives the
bound for $H\ge C'w$, and for $H<C'w$ the bound holds with
$C\ge e^{aC'}$.
\end{proof}

\begin{lemma}[Exponential tails at bounded width]\label{lem:bounded-tails}
Fix $w_*<\infty$. There are $a_*,C_*>0$, depending only on $w_*$, such that
for $1\le w\le w_*$ and every run of $H$ consecutive cuts, the probability
that none of them is preserved is at most $C_*e^{-a_*H}$. Here the cuts are:
for the fast-first permutation, the cuts $q$, preserved when
$\sigma([q])=[q]$; for the fast-last permutation, the folded cuts $q$,
preserved when $\sigma(O_q)=O_q$ with $O_q=[q]\cup[n-q+1,n]$; for the
two-colour permutation, the layers $q$, preserved when $U([q])=[q]$ and
$V([m-q+1,m])=[m-q+1,m]$. Consequently, for $1\le w\le w_*$ the conclusion of
Lemma~\ref{lem:directional} holds for the fast-first and the two-colour
permutations, with $a,C$ depending only on $w_*$.
\end{lemma}

\begin{proof}
For the two-colour permutation, the stated condition at $q$ maps the layers
$[q]$ of each side onto the layers $[q]$ of the other side, as in the proof
of Proposition~\ref{prop:odd}; for the fast-last permutation, $\sigma(O_q)=O_q$
follows from the preservation of $[q]$ and $[n-q]$ by the fast-first map of
\eqref{eq:reflection}, as in the proof of Lemma~\ref{lem:fixed-width}.

\emph{Local tests.} Let $\mathcal P_q$ be the midpoint event of
Lemma~\ref{lem:fixed-width} for a fast-first map at the cut $q$, and
$\mathcal P_q^{R}$ its localisation to the labels within distance $R$ of the
cut, where $R$ is a large integer depending only on $w_*$, fixed below. The
\emph{full test} at a cut is $\mathcal P_q$ for the fast-first permutation,
$\mathcal P_q\cap\mathcal P_{n-q}$ for the fast-last permutation (for its
fast-first map), and $\mathcal P_q(U)\cap\mathcal P_{m-q}(V)$ for the
two-colour permutation; each implies that the cut is preserved. The
\emph{local test} is the same with each $\mathcal P$ replaced by its
localisation. Each individual local midpoint test has probability at least
$p(w_*)$ by Lemma~\ref{lem:fixed-width}. For the fast-last permutation,
after the deletion of the near-middle cuts below, the two local tests at
$q$ and $n-q$ use disjoint clock windows; for the two-colour permutation
they use independent maps. Thus each selected local test has probability
at least $p_*=p(w_*)^2>0$. No product bound for the two dependent full
midpoint events of the fast-last map is needed.

Choose cuts of the run with mutual spacing at least $2R+2$, discarding for
the fast-last permutation the cuts within $2R+2$ of the middle. For $H\ge
C_5R$ there are at least $H/(4R)$ of them, and their local tests use disjoint
sets of clocks (for the two-colour permutation, of the two independent maps),
so they are independent. By Lemma~\ref{lem:bernoulli}, fewer than
$p_*H/(8R)$ of the local tests succeed with probability at most
$e^{-c'p_*H/R}$.

\emph{Contamination.} A local success that is not a full success requires a
label at distance $j>R$ from the cut whose log-time lies on the wrong side of
the midpoint. The deterministic log-time $\eta_i$ of such a label is at
distance $d(j-1/2)$ from the midpoint, so this requires
$|G_i|\ge d(j-1/2)$, which implies $w(|G_i|+1)\ge j$. This is~\eqref{eq:remote}
with $\bar A$ replaced by $1$. As in the proof of Lemma~\ref{lem:freq}, for
each run $I'$ of at most $H$ natural cuts of one fast-first map, the number
$Y'$ of its cuts that are contaminated in this way is at most
$2w\sum_iH_i$, with $H_i=(|G_i|+3-b_i/w)_+$ and
$b_i=\max(R,\operatorname{dist}(i,I'))$. Since $w\le w_*$,
\[
\E e^{Y'/(4w_*)}\le\prod_i\E e^{H_i/2}\le\exp\Bigl(C\sum_ie^{-b_i/w}\Bigr)
\le\exp\bigl(C(H+R+w_*)e^{-R/w_*}\bigr).
\]
There are at most two such runs (the natural cuts $q$ and $n-q$, or the cuts
of $U$ and of $V$). Fix $R$ so large that $Ce^{-R/w_*}\le p_*/(256Rw_*)$.
Exponential Markov then gives
\begin{align*}
\Pr\Bigl(Y'\ge\frac{p_*H}{32R}\Bigr)&\le\exp\Bigl(-\frac{p_*H}{128Rw_*}+C(H+R+w_*)e^{-R/w_*}\Bigr)\\
&\le\exp\Bigl(-\frac{p_*H}{256Rw_*}+C(R+w_*)\Bigr)\le C_*'e^{-a_*H}.
\end{align*}
Outside these events at least $p_*H/(8R)$ local tests succeed and fewer than
$p_*H/(16R)$ chosen cuts are contaminated, so some chosen cut passes its full
test and is preserved. Small $H$ are covered by enlarging $C_*$.

\emph{Consequence.} A cycle containing vertices of layers $i$ and $i\pm H$
crosses every cut between them, so none of these $H$ cuts is preserved.
Hence the probability is at most $C_*e^{-a_*H}\le C_*e^{-a_*H/w^2}$.
\end{proof}

The proof shows more than the statement: outside an event of probability at
most $C_*e^{-a_*H}$, some cut of the run passes its \emph{full test}, the
midpoint event $\mathcal P_q$ (fast first) or $\mathcal P_q\cap\mathcal
P_{n-q}$ (fast last, for the fast-first map of~\eqref{eq:reflection}).

\subsection{Beyond \texorpdfstring{$d=1$}{d = 1}: the frozen side}\label{ss:frozen}
This subsection lies outside the convention $0<d\le1$ of the rest of the
paper. For $d>1$ we use the same clocks, $T_i=e^{\eta_i}E_i$ with
$\eta_i=d(i-1)$ (fast labels first) or $\eta_i=d(n-i)$ (fast labels last),
and~\eqref{eq:reflection}, whose proof does not use $d\le1$.

\begin{proposition}[The frozen side]\label{prop:frozen}
Let $n\ge1$, and let $\sigma_{\rm frozen}$ be the identity for the fast
labels first and the reversal $r(i)=n+1-i$ for the fast labels last.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For every $d>0$ and both arrangements,
\[
\Pr(\sigma\ne\sigma_{\rm frozen})\le\sum_{h=1}^{n-1}\frac{n-h}{1+e^{dh}}
\le\frac{ne^{-d}}{1-e^{-d}} .
\]
In particular $\sigma=\sigma_{\rm frozen}$ with probability tending to one
when $d-\log n\to\infty$.
\item There are absolute constants $A,a>0$ such that for both arrangements,
all $n\ge1$, all $d\ge1$ and all $t>0$,
\[
\Pr(L_1>t)\le Ane^{-at}.
\]
\item Consequently there is an absolute constant $C$ such that
$\sup_{d\ge1}\Pr(L_1>C\log n)\to0$, and
$\sup_{d\ge1}\Pr(L_1>\eps n)\to0$ for every $\eps>0$, as $n\to\infty$.
\item \emph{Exact freezing profile.} For every $d>0$ and both arrangements,
with $q=e^{-d}$,
\[
\Pr(\sigma=\sigma_{\rm frozen})=\prod_{m=1}^{n}\frac{1-q}{1-q^m}
=\frac1{[n]_q!},\qquad [n]_q!=\prod_{m=1}^n(1+q+\dots+q^{m-1}),
\]
which is also the probability of the identity under the Mallows law with
parameter $q$. If $d_n=\log n+x$ with $x\in\R$ fixed, then
$\Pr(\sigma=\sigma_{\rm frozen})\to\exp(-e^{-x})$. Along the temperature
path, with the exponential noise fixed, at every positive $d$ at which
no clocks tie, the fast-first permutation is the identity exactly when
$d>D_{\rm freeze}$, where
\[
D_{\rm freeze}=\max\bigl(\{0\}\cup\{G_i-G_{i+1}:1\le i<n\}\bigr),
\]
and $D_{\rm freeze}-\log n$ converges in distribution to the standard
Gumbel law, $\Pr(D_{\rm freeze}-\log n\le x)\to\exp(-e^{-x})$.
\end{enumerate}
\end{proposition}

The length of a cycle is not monotone in $d$, and the proof does not use any
such monotonicity. It uses instead that, with the exponential noise held
fixed, the full tests are increasing in $d$.

\begin{proof}
(a) For labels $i<j$ with $h=j-i$, in the fast-first arrangement,
\[
\Pr(T_j<T_i)=\Pr\bigl(e^{dh}E_j<E_i\bigr)=\int_0^\infty e^{-e^{dh}t}e^{-t}\dd t
=\frac1{1+e^{dh}}\le e^{-dh} .
\]
The permutation is the identity exactly when no pair is inverted, and there
are $n-h$ pairs at distance $h$; a union bound and the geometric series give
the two inequalities. For the fast labels last, by~\eqref{eq:reflection} we
may take $\sigma_{\rm last}=\sigma\circ r$ with $\sigma$ fast first, and
$\sigma\circ r=r$ exactly when $\sigma$ is the identity. If $d-\log n\to\infty$,
the right-hand side tends to zero.

(b) \emph{Monotone full tests.} Fix the $E_i$ and let $d$ vary. In the
fast-first coordinates, a label $i\le q$ meets its requirement in
$\mathcal P_q$ when $d(i-1)+G_i<d(q-\frac12)$, that is
$G_i<d(q-i+\frac12)$, and a label $i>q$ when $G_i>-d(i-q-\frac12)$. Both
coefficients of $d$ have the sign that makes the requirement weaker as $d$
grows. So every full test, single or paired, that succeeds at $d=1$ also
succeeds at every $d\ge1$, with the same noise. By the remark after
Lemma~\ref{lem:bounded-tails}, applied with $w_*=1$, the probability that no
cut of a given run of $H$ consecutive cuts passes its full test at $d=1$ is
at most $C_1e^{-a_1H}$, with absolute constants, uniformly in $n$ and in the
position of the run; hence the same bound holds at every $d\ge1$.

\emph{Long cycles.} Use the labels as layers for the fast labels first, and
the folded layers $\min(i,n+1-i)$, with the folded cuts $q<\lceil n/2\rceil$
between the layers $q$ and $q+1$, for the fast labels last. Each layer has at
most two labels. A successful full test at a cut implies that the cut is
preserved (Lemma~\ref{lem:bounded-tails}), and no cycle contains labels on
both sides of a preserved cut. A cycle with more than $t$ points meets more
than $t/2$ layers, so its smallest and largest layers $\ell<\ell'$ satisfy
$\ell'-\ell\ge\lfloor t/2\rfloor$, and none of the
$\ell'-\ell$ consecutive cuts between them passes its full test. There are
at most $n$ possible positions for a run of $\lfloor t/2\rfloor$ consecutive
cuts, so
\[
\Pr(L_1>t)\le nC_1e^{-a_1\lfloor t/2\rfloor}\le C_1e^{a_1}\,ne^{-a_1t/2},
\]
which is (b) with $A=C_1e^{a_1}$ and $a=a_1/2$.

(c) By (b), $\Pr(L_1>C\log n)\le An^{1-aC}$, which tends to zero for
$C>1/a$, and $\Pr(L_1>\eps n)\le Ane^{-a\eps n}\to0$; both bounds are
uniform in $d\ge1$.

(d) With the fast labels first, $\sigma$ is the identity exactly when the
labels finish in the order $1,2,\dots,n$. By Lemma~\ref{lem:exposure}, given
that labels $1,\dots,k-1$ finished first in this order, label $k$ finishes
next with probability $\theta_k/\sum_{j=k}^n\theta_j$. Since
$\theta_j=e^{-d(j-1)}$ is proportional to $q^j$, this is
$1/(1+q+\dots+q^{m-1})=(1-q)/(1-q^m)$ with $m=n-k+1$, and the product over
$k$ gives the formula. The Mallows law gives a permutation with $\ell$
inversions the probability $q^\ell/[n]_q!$, so the identity has probability
$1/[n]_q!$; the two laws are nevertheless different. For the fast labels
last, $\sigma\circ r=r$ exactly when $\sigma$ is the identity,
by~\eqref{eq:reflection}.

If $d=\log n+x$, then $q=e^{-x}/n$, so $(1-q)^n\to\exp(-e^{-x})$, while
$1\ge\prod_{m=1}^n(1-q^m)\ge1-\sum_{m\ge1}q^m=1-q/(1-q)\to1$; hence the
product tends to $\exp(-e^{-x})$.

For the pathwise form, the fast-first permutation at parameter $d$ ranks the
keys $d(i-1)+G_i$, and it is the identity exactly when consecutive keys
increase, $d(i-1)+G_i<di+G_{i+1}$ for every $i<n$, that is when
$G_i-G_{i+1}<d$ for every $i$. For $d>0$ this is the event $d>D_{\rm
freeze}$, up to a null set, so $\Pr(D_{\rm freeze}<d)$ is the product above,
and with $d=\log n+x$ the previous paragraph gives the Gumbel limit.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:tail}}
Let $w_1$ be the constant of Lemma~\ref{lem:directional}, and apply
Lemma~\ref{lem:bounded-tails} with $w_*=w_1$. Together they give the
directional bounds of Lemma~\ref{lem:directional} for all $w\ge1$, with
absolute constants $a,C$, for the fast-first and the two-colour
permutations. Let $y=xw^2$ with $x\ge1$.

\emph{Fast first and two-colour.} A cycle with more than $y$ vertices meets
more than $y/2$ layers, since each layer has at most two vertices. So for any
vertex $v$ of the cycle, the cycle reaches at least $(y/2-1)/2$ layers away
from the layer of $v$ in one of the two directions. Hence
\[
\Pr(|C_v|>y)\le2Ce^{-a(y/4-1/2)/w^2}\le2Ce^{a/2}e^{-ax/4}.
\]

\emph{Fast last.} Use the coupling of Lemma~\ref{lem:comparison}, with its
band width $M$ and the union $Q$ of the auxiliary cycles meeting the band.
By Lemma~\ref{lem:comparison}(b) the tail bound~\eqref{eq:M-tail} holds for
all $w\ge1$, and by Lemma~\ref{lem:comparison}(c) every actual cycle is an
intact auxiliary cycle or a subset of $Q$, so
\[
\Pr(|C_s|>y)\le\Pr(|C_s^{\mathrm{aux}}|>y)+\Pr(|Q|>y),
\]
and the first term was bounded above. Let $y\ge48$ (smaller $y$ have
$x<48$ and are covered by enlarging the constant), and put
$r_y=\lfloor y/8\rfloor$ and $\ell_y=\lfloor r_y/2\rfloor\ge y/32$.

First, $\Pr(M>\ell_y)\le Ce^{-a'x}$. If $\ell_y\ge m$ the event is empty. If
$\ell_y\ge C_0w$, \eqref{eq:M-tail} gives at most
$Cwe^{-cxw/32}+Ce^{-cxw^2/32}$, and $we^{-cxw/32}\le
\bigl(\sup_{w\ge1}we^{-cw/64}\bigr)e^{-cx/64}$ for $x\ge1$. If $\ell_y<C_0w$
then $x<32C_0$, which is covered by enlarging the constant.

Second, suppose $M\le\ell_y$ and $|Q|>y$. The band consists of the layers
greater than $m-M\ge m-\ell_y$. The vertices of depth $h=m-(\text{layer})$
less than $r_y$, together with the middle label, number at most
$2r_y+1\le y/2$. So more than $y/2$ vertices of $Q$ have depth $h\ge r_y$,
and the auxiliary cycle of each such vertex meets the band, hence reaches a
layer greater than $m-\ell_y\ge m-h/2$: at least $h/2$ layers above its own.
By the directional bound for the two-colour permutation, the expected number
$Z$ of vertices of depth at least $r_y$ with this property satisfies
\[
\E Z\le\sum_{h\ge r_y}2Ce^{-ah/(2w^2)}\le C'w^2e^{-ar_y/(2w^2)}.
\]
By Markov's inequality,
$\Pr(Z>y/2)\le2C'w^2e^{-ar_y/(2w^2)}/y\le(2C'/x)e^{a/2}e^{-ax/16}$.
Hence, enlarging the constant to cover $y<48$, for all $n\ge2$, $w\ge1$ and
$x\ge1$,
\begin{equation}\label{eq:Q-tail}
\Pr\bigl(|Q|>xw^2\bigr)\le Ce^{-a''x},
\end{equation}
with absolute constants, which completes the proof. \qed

\subsection{Proof of Corollary~\ref{cor:odd-tail}}
For $n=1$ there is nothing to prove, since $xd^{-2}\ge1$. For $n\ge2$ use
the coupling of Lemma~\ref{lem:comparison}. By part (c) of that lemma every
point in an odd cycle of $\sigma$ lies in $Q$, so $\Omega_n\le|Q|$, and the
bound follows from~\eqref{eq:Q-tail}, which was proved above for the same
set $Q$, uniformly in $n$ and $w\ge1$. For fixed $d\in(0,1]$, in the
coupling of Theorem~\ref{thm:parity} the odd mass $\Omega_n$ is eventually
equal to $\Omega^a$ almost surely along each parity, so
$\one\{\Omega_n>xd^{-2}\}\to\one\{\Omega^a>xd^{-2}\}$ almost surely. By
bounded convergence $\Pr(\Omega^a>xd^{-2})=\lim\Pr(\Omega_n>xd^{-2})\le
Ce^{-ax}$. The two couplings need not agree; each inequality concerns only
the law of $\Omega_n$. The moments are finite by integrating the tail.
\qed

\subsection{Proof of Theorem~\ref{thm:largest}(a)}
Let $a,C$ be the constants of Theorem~\ref{thm:tail}, fix $B_0>1/a$, and put
$x=B_0\log(nd^2)$, which is at least one for $n$ large, and $t=xd^{-2}$. If
$L_1>t$, the labels of the largest cycle are more than $t$ labels $s$ with
$|C_s|>t$. By Markov's inequality and Theorem~\ref{thm:tail},
\[
\Pr(L_1>t)\le\frac1t\sum_s\Pr(|C_s|>t)\le\frac{nCe^{-ax}}{xd^{-2}}
=\frac{C\,nd^2}{x}e^{-ax}=\frac{C}{B_0\log(nd^2)}(nd^2)^{1-aB_0}\longrightarrow0 .
\]
This proves part (a) with $C=B_0$. \qed

\subsection{Lower bounds}

\begin{lemma}[Logarithmic lower bound at bounded width]\label{lem:lb-bounded}
Fix $w_*<\infty$. There is $\alpha_*>0$, depending only on $w_*$, such that
for every sequence with $1\le w_n\le w_*$ and $n\to\infty$, in either
arrangement,
\[
\Pr\bigl(L_1\ge\alpha_*w^2\log(n/w^2)\bigr)\to1 .
\]
\end{lemma}

\begin{proof}
\emph{A prescribed cycle.} Use the fast-first clocks, with $\eta_i=d(i-1)$.
For $\ell\ge2$ let $\pi_\ell$ be the $\ell$-cycle on $[\ell]$ that lists the
odd numbers in increasing order and then the even numbers in decreasing
order,
\[
1\to3\to5\to\cdots\to(\text{largest odd})\to(\text{largest even})\to\cdots\to4\to2\to1;
\]
each of its steps moves by at most two. On an interval $I=[q_0+1,q_0+\ell]$
let $\pi(q_0+x)=q_0+\pi_\ell(x)$. Require every label $i\in I$ to have
log-time in the open interval of radius $d/4$ about $d(\pi(i)-1)$. These
intervals are disjoint and ordered like $\pi(i)$, so on this event the
labels of $I$ finish in the relative order prescribed by $\pi$. The condition
on label $i$ says that $G_i$ lies in an interval of length $d/2\ge1/(2w_*)$
inside $[-3,3]$, since $|\pi(i)-i|\le2$ and $d\le1$; as the density of $G$ is
bounded below on $[-3,3]$, it has probability at least some $p_*>0$
depending only on $w_*$. The identity on $I$ can be prescribed in the same
way, with probability at least $p_*^\ell$.

\emph{Boundaries.} At each end of $I$ use the deterministic midpoint of
Lemma~\ref{lem:fixed-width}: labels below $I$ should have log-time below
$d(q_0-\frac12)$, and labels above $I$ log-time above
$d(q_0+\ell-\frac12)$. The prescribed log-times of the labels of $I$ lie
strictly between these two midpoints. Let $R_n=\lceil K_*\log(n+2)\rceil$.
By the one-sided products in the proof of Lemma~\ref{lem:fixed-width}, the
labels within $R_n$ of a boundary, outside $I$, all lie on the correct side
with probability at least some $q_*>0$ depending only on $w_*$, uniformly in
$R_n$ and the position; and some label farther than $R_n$ from a given
boundary lies on the wrong side with probability at most
$C(w_*)e^{-c(w_*)R_n}$. When all labels are on the correct side of both
boundaries, $\sigma$ maps the labels below $I$ onto the ranks below $I$ and
$I$ onto $I$, so $\sigma=\pi$ on $I$ and $I$ carries an $\ell$-cycle.

\emph{Fast labels first.} Let $\ell=\lfloor a'\log n\rfloor$, with $a'>0$
fixed below, and place at least $c_*n/\log(n+2)$ disjoint \emph{trial
windows}, each an interval $I_k$ of length $\ell$ with buffers of $R_n$
labels on both sides. The \emph{local trial} $k$ requires the prescribed
cycle on $I_k$ and the correct side for the buffer labels of both
boundaries; it has probability at least $q_*^2p_*^\ell$, and different
trials are independent. Let $\mathcal G$ be the event that, for every trial
boundary, every label farther than $R_n$ from it lies on the correct side;
there are at most $2n$ boundaries, so $\Pr(\mathcal G^c)\le
2nC(w_*)e^{-c(w_*)R_n}=o(1)$ for $K_*$ large. On $\mathcal G$ every local
success yields an $\ell$-cycle. Choosing $a'\le1/(2\log(1/p_*))$ gives
$p_*^\ell\ge n^{-1/2}$, so the probability of no local success is at most
\[
\bigl(1-q_*^2n^{-1/2}\bigr)^{c_*n/\log(n+2)}\to0 .
\]

\emph{Fast labels last.} By~\eqref{eq:reflection} the permutation is
$\sigma\circ r$ with $\sigma$ fast first. Place the trial windows in the
first third of $[n]$ and pair each with its reflection in the last third.
The local trial now requires the prescribed cycle on $I_k$, the identity on
$r(I_k)$, and the correct side for the buffer labels of the four boundaries;
it has probability at least $q_*^4p_*^{2\ell}$. On a full success $\sigma$
preserves $I_k$ and $r(I_k)$, with $\sigma=\pi$ on $I_k$ and $\sigma=\mathrm{id}$
on $r(I_k)$. Then $\sigma\circ r$ maps $i\in I_k$ to $r(i)\in r(I_k)$ and
$j\in r(I_k)$ to $\pi(r(j))\in I_k$, so its square on $I_k$ is $\pi$, an
$\ell$-cycle, and $\sigma\circ r$ has a single cycle of length $2\ell$ on
$I_k\cup r(I_k)$. The rest is as before, with
$a'\le1/(4\log(1/p_*))$.

In both cases $L_1\ge\ell\ge(a'/2)\log n$ with probability tending to one.
Since $w^2\log(n/w^2)\le w_*^2\log n$, the lemma holds with
$\alpha_*=a'/(2w_*^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:largest}(b)]
If $d_n\ge d_0$, then $w\le w_*:=1/d_0$, $nd^2\to\infty$ forces $n\to\infty$,
and $\log(n/w^2)=\log(nd^2)$. Lemma~\ref{lem:lb-bounded} gives part (b) with
$a(d_0)=\alpha_*(1/d_0)$.
\end{proof}

For larger $w$ we compare the permutation with independent local copies.

\begin{lemma}[Local comparison]\label{lem:local}
Use the fast-first clocks. Let $I=[q_0+1,q_0+q]\subset[n]$, order the clocks
of $I$ among themselves, and give the label with the $r$-th smallest of them
the \emph{local rank} $q_0+r$. There are absolute constants $C_4,c,C$ such
that for $C_4w\le h<q/2$, except with probability at most
$Cwe^{-ch/w}+Ce^{-ch}$, every rank in $[q_0+h+1,q_0+q-h]$ has the same owner
in the local and in the actual ranking.
\end{lemma}

\begin{proof}
Let $\tau_1=\exp(d(q_0+\lfloor h/2\rfloor-1))$ and
$\tau_2=\exp(d(q_0+q-\lfloor h/2\rfloor-1))$, deterministic times at the
nominal log-times of the labels $q_0+\lfloor h/2\rfloor$ and
$q_0+q-\lfloor h/2\rfloor$. The clocks of $I$ form a fast-first family with
log-spectrum shifted by $dq_0$, so by Lemma~\ref{lem:centring} the numbers
$N_I(\tau_1)$, $N_I(\tau_2)$ of these clocks finished by $\tau_1$, $\tau_2$
have means within $A_0w+1$ of $\lfloor h/2\rfloor$ and
$q-\lfloor h/2\rfloor$, and variances at most $A_0w$. For $h\ge C_4w$,
Lemma~\ref{lem:bernoulli} gives $N_I(\tau_1)\le h$ and $N_I(\tau_2)\ge q-h$,
except with probability $Ce^{-ch}$. A label $i\le q_0$ is still running at
$\tau_1$ with probability $\exp(-e^{d(q_0+\lfloor h/2\rfloor-i)})$, and a
label $i>q_0+q$ has finished by $\tau_2$ with probability at most
$e^{-d(i-q_0-q+\lfloor h/2\rfloor)}$; summing these geometric tails, all labels
below $I$ have finished by $\tau_1$ and all labels above $I$ are still
running at $\tau_2$, except with probability $Cwe^{-ch/w}$. On the
complement of these events, a clock of $I$ with local rank $q_0+r$,
$h<r\le q-h$, finishes in $(\tau_1,\tau_2]$, after all $q_0$ clocks below $I$
and after exactly $r-1$ clocks of $I$, and before every clock above $I$; so
its actual rank is $q_0+r$.
\end{proof}

\begin{lemma}[Order $d^{-2}$]\label{lem:lb-w2}
There is an absolute $a_0>0$ such that, if $nd_n^2\to\infty$, then in either
arrangement $\Pr(L_1\ge a_0d_n^{-2})\to1$.
\end{lemma}

\begin{proof}
It suffices to treat sequences with $w\to\infty$ and sequences with $w$
bounded, since every sequence splits into subsequences of these two kinds. If
$w\le w_*$, Lemma~\ref{lem:lb-bounded} gives
$L_1\ge\alpha_*w^2\log(n/w^2)$ with probability tending to one, and
$\log(n/w^2)\to\infty$. So let $w\to\infty$. Let $a$ be the lower constant of
Theorem~\ref{thm:scale}, $a_D,C_D$ the constants of the directional bounds
(Lemmas~\ref{lem:directional} and~\ref{lem:bounded-tails}), and $B\ge1$ a
large absolute constant fixed below. Put $q=\lceil Bw^2\rceil$ and
$h=\lfloor q/4\rfloor$; the \emph{central half} of an interval
$[q_0+1,q_0+q]$ is $[q_0+h+1,q_0+q-h]$.

\emph{A fast-first trial.} Order the clocks of an interval $I$ of length $q$
among themselves. The resulting local permutation of $I$ is a fast-first Luce
permutation of size $q$ with the same $d$, since a shift of all log-rates
does not change the law. Mark the vertex $v$ at the middle of $I$. By
Theorem~\ref{thm:scale}, $\E|C^{\mathrm{loc}}_v|\ge a\min(w^2,q)=aw^2$, and
$|C^{\mathrm{loc}}_v|\le q\le(B+1)w^2$, so
\[
\Pr\bigl(|C^{\mathrm{loc}}_v|\ge aw^2/2\bigr)\ge\frac{aw^2-aw^2/2}{(B+1)w^2}=\frac a{2(B+1)}.
\]
By the directional bounds, the local cycle of $v$ leaves the central half
with probability at most $2C_De^{a_D}e^{-a_DB/4}$. The trial
\emph{succeeds} if the local cycle of $v$ has at least $aw^2/2$ vertices, all
in the central half.

\emph{A fast-last trial.} By~\eqref{eq:reflection} the permutation is
$\sigma\circ r$ with $\sigma$ fast first. Take an interval $I$ of length $q$
in the lower half of $[n]$ and its reflection $r(I)$, and order the clocks of
$\sigma$ on $I$ and on $r(I)$ separately, giving local maps $\sigma_I$ and
$\sigma_{r(I)}$. On $I\cup r(I)$ the composition of these local maps with $r$
sends each side to the other. In the layer coordinates in which both $x\in I$
and $r(x)$ have layer $x-q_0$, it is the two-colour permutation of
Lemma~\ref{lem:twocolour} with $m=q$: from $r(I)$ to $I$ it acts as the
fast-first map $\sigma_I$, and from $I$ to $r(I)$ as $\sigma_{r(I)}$
conjugated by the reversal of layers. Mark the vertex $v$ of $I$ in layer
$\lceil q/2\rceil$. Only the law of this two-colour permutation matters for
the trial, and we estimate it through the coupling of
Lemma~\ref{lem:comparison}: let $\tau$
be a fast-last permutation of size $2q$, coupled there to a two-colour
permutation of the same law, and let $v'$ be its label $\lceil q/2\rceil$,
the vertex of side $A$ in layer $\lceil q/2\rceil$. By
Theorem~\ref{thm:scale}, $\E|C^\tau_{v'}|\ge aw^2$ and $|C^\tau_{v'}|\le2q$,
so $|C^\tau_{v'}|\ge aw^2/2$ with probability at least $a/(4(B+1))$. By
Lemma~\ref{lem:comparison}(c), the
cycle of $v'$ in $\tau$ equals its auxiliary cycle unless the auxiliary cycle
meets the band of the innermost $M$ layers, which has probability at most
\[
\Pr(M>\lfloor q/8\rfloor)+C_De^{-a_D(3q/8-1)/w^2}
\le Cwe^{-cBw/8}+Ce^{-cBw^2/8}+C_De^{a_D}e^{-3a_DB/8}
\]
by~\eqref{eq:M-tail} (Lemma~\ref{lem:comparison}(b)) and the directional
bound. The auxiliary cycle of $v'$
leaves the central layers $[h+1,q-h]$ with probability at most
$2C_De^{a_D}e^{-a_DB/4}$. The trial succeeds if the local cycle of $v$ has at
least $aw^2/2$ vertices, all in the central layers. Since the local
permutation of the trial and the auxiliary permutation of $\tau$ have the same
law, with $v$ corresponding to $v'$, the three bounds above apply to the
trial.

\emph{Choice of $B$.} Fix $B$ so large that
$3C_De^{a_D}e^{-a_DB/4}\le a/(16(B+1))$. Then, for $w$ large, each trial
succeeds with probability at least $p_{\rm tr}=a/(16(B+1))$, an absolute
constant.

\emph{Many trials.} Choose disjoint intervals $I_1,\dots,I_k$ of length $q$
(in the lower half of $[n]$, with their reflections, for the fast labels
last), with $k\ge n/(3q)$; then $k\to\infty$ since $n/w^2\to\infty$. The
local successes depend on disjoint sets of clocks, so they are independent,
and by Lemma~\ref{lem:bernoulli} at least $p_{\rm tr}k/2$ trials succeed with
probability tending to one. Call a trial \emph{spoiled} if the conclusion of
Lemma~\ref{lem:local} fails for one of its intervals, with the margin $h$. The
expected number of spoiled trials is at most
$2k(Cwe^{-ch/w}+Ce^{-ch})=o(k)$, since $h\ge Bw^2/5$; by Markov's inequality,
fewer than $p_{\rm tr}k/4$ trials are spoiled with probability tending to
one, without any independence. So with probability tending to one some trial
succeeds and is not spoiled.

\emph{Local cycles are actual cycles.} With the fast labels first, every
vertex $u$ of the successful local cycle is a rank of the central half, so
its owner in $\sigma$ equals its owner in the local permutation; hence the
local cycle is a cycle of $\sigma$. With the fast labels last, write the
local cycle as $v_0\to v_1\to\cdots$ with $v_{t+1}=\sigma_{\rm loc}(r(v_t))$,
where $\sigma_{\rm loc}$ is $\sigma_I$ or $\sigma_{r(I)}$. Each $v_{t+1}$ is a
central rank of $I$ or of $r(I)$, so $\sigma^{-1}(v_{t+1})=
\sigma_{\rm loc}^{-1}(v_{t+1})=r(v_t)$, that is $\sigma(r(v_t))=v_{t+1}$. So
the local cycle is a cycle of $\sigma\circ r$. In both cases
$L_1\ge aw^2/2$, and the lemma holds with $a_0=a/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:largest}(c)]
This is Lemma~\ref{lem:lb-w2}.
\end{proof}

\subsection{The logarithmic lower bound as \texorpdfstring{$d\to0$}{d -> 0}}
When $d_n\to0$ and $nd_n^2\to\infty$, Theorem~\ref{thm:largest} gives $L_1$
between order $d^{-2}$ and order $d^{-2}\log(nd^2)$. The trial argument of
Lemma~\ref{lem:lb-w2} would give the logarithm from the following local
estimate, which we have not established.

\begin{hypothesis}[Local long cycles]\label{hyp:local}
There are absolute constants $a_{\rm H},b_{\rm H},B_{\rm H},C_{\rm H}>0$ and
$w_2$ such that for all $w\ge w_2$ and all $x\ge1$, with
$q=\lceil B_{\rm H}xw^2\rceil$ and
$h=\lfloor q/4\rfloor$: the fast-first permutation of $[q]$ (for the fast
labels first), respectively the two-colour permutation of
Lemma~\ref{lem:twocolour} with $m=q$ (for the fast labels last), has with
probability at least $b_{\rm H}e^{-C_{\rm H}x}$ a cycle with at least
$a_{\rm H}xw^2$ vertices, all in the layers $[h+1,q-h]$.
\end{hypothesis}

The estimate must count the vertices of one cycle. The survival bounds of
Sections~\ref{sec:diagonal} and~\ref{sec:fastlast} control how far an open
path travels through the layers, that is the span of a cycle, and a long span
can come with a much smaller number of vertices.

\begin{proposition}\label{prop:reduction}
If Hypothesis~\ref{hyp:local} holds for one arrangement, then for that
arrangement there is an absolute $a'>0$ such that, whenever $d_n\to0$ and
$nd_n^2\to\infty$, $\Pr\bigl(L_1\ge a'd_n^{-2}\log(nd_n^2)\bigr)\to1$.
\end{proposition}

\begin{proof}
Let $c,C$ be the constants of Lemma~\ref{lem:local}. Let $u=n/w^2=nd^2$ and
$x=\alpha\log u$, with a fixed $\alpha>0$ such that $C_{\rm H}\alpha<1$; for
$n$ large $x\ge1$. With $q=\lceil B_{\rm H}xw^2\rceil$, take
$k\ge n/(3q)\ge u/(4B_{\rm H}\alpha\log u)$ disjoint trial intervals, as in
the proof of Lemma~\ref{lem:lb-w2}, the trial now being the event of the
hypothesis for the local permutation. The local successes are independent,
each with probability at least $p=b_{\rm H}e^{-C_{\rm H}x}=b_{\rm H}u^{-C_{\rm H}\alpha}$, and
\[
kp\ge\frac{b_{\rm H}}{4B_{\rm H}\alpha}\,\frac{u^{1-C_{\rm H}\alpha}}{\log u}\longrightarrow\infty,
\]
so at least $kp/2$ trials succeed with probability tending to one. With the
margin $h=\lfloor q/4\rfloor\ge B_{\rm H}xw^2/5$, Lemma~\ref{lem:local} shows
that the expected number of spoiled trials is at most
$2k(Cwe^{-cB_{\rm H}xw/5}+Ce^{-cB_{\rm H}xw^2/5})$, and its ratio to $kp$ is
at most
\[
\frac{2C}{b_{\rm H}}\Bigl(we^{-(cB_{\rm H}w/5-C_{\rm H})x}+e^{-(cB_{\rm H}w^2/5-C_{\rm H})x}\Bigr)
\le\frac{2C}{b_{\rm H}}\Bigl(we^{-(cB_{\rm H}w/5-C_{\rm H})}+e^{-(cB_{\rm H}w^2/5-C_{\rm H})}\Bigr)\longrightarrow0
\]
as $w\to\infty$, uniformly in $x\ge1$. By Markov's inequality fewer than
$kp/4$ trials are spoiled with probability tending to one, so some trial
succeeds and is not spoiled. As in the proof of Lemma~\ref{lem:lb-w2}, its
local cycle is a cycle of the permutation, with at least
$a_{\rm H}xw^2=a_{\rm H}\alpha\,w^2\log u$ vertices.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:parity}(e)}\label{ss:parity-uniform}
Use the coupling of Section~\ref{ss:parity}, with $w=1/d\ge1$. For
$a\in\{0,\frac12\}$ and a permissible $m$ let $\mathcal C^a_m$ be the
collection of odd cycles of $\tau^a_m$, with their labels and cyclic order,
and $\mathcal C^a_\infty$ that of $S_d\circ r_a$. For an integer $s\ge0$
put $J^a_s=[2a-s,s]$; a collection lies in $J^a_s$ if all its vertices do.
Throughout, $C_0,C,c$ are the constants of Lemma~\ref{lem:comparison}(b),
$\alpha,C$ those of the directional bounds for all $w\ge1$ (the constants written $a,C$ there, as assembled at the
start of the proof of Theorem~\ref{thm:tail}), and $C_4$ that of
Lemma~\ref{lem:local}; all are absolute, and so is every constant below.

\emph{Step 1: the odd cycles stay near the centre.} There are absolute
$\tilde A_0,\tilde b_0$ such that, for all $w\ge1$, all permissible $m$ and all $s\ge0$,
\begin{equation}\label{eq:odd-local}
\Pr(\mathcal C^a_m\not\subset J^a_s)\le\min\bigl(1,\tilde A_0w^2e^{-\tilde b_0s/w^2}\bigr).
\end{equation}
Apply Lemma~\ref{lem:comparison} to $\tau^a_m$. A label $j\in I^a_m$ other
than the middle one lies at depth $h=|j-a|-(1-a)$ from the centre, its
layer is $m-h$, and each depth has two labels; a label outside $J^a_s$ has
$h\ge s$. Suppose $s<m$ and $s\ge\max(4,4C_0w)$, and put $L=\lfloor
s/2\rfloor$. If $M\le L$ and a vertex of $Q$ has depth $h\ge s$, its
auxiliary cycle meets a layer above $m-M$ and so rises by more than
$h-L\ge h/2$ layers; this event does not involve $M$. By~\eqref{eq:M-tail},
the directional bound for the two-colour permutation and a sum over the two
vertices of each depth,
\[
\Pr(\mathcal C^a_m\not\subset J^a_s)\le Cwe^{-cs/(4w)}+Ce^{-cs/4}
+2C\sum_{h\ge s}e^{-\alpha h/(2w^2)},
\]
which is at most $\tilde A_0w^2e^{-\tilde b_0s/w^2}$ with $\tilde b_0=\min(c/4,\alpha/2)$. Every odd
cycle lies in $Q$ by Lemma~\ref{lem:comparison}(c). For $s\ge m$ the event
is empty, and for $s<\max(4,4C_0w)$ the right side of~\eqref{eq:odd-local}
is at least one once $\tilde A_0\ge\exp(4\tilde b_0\max(1,C_0))$.

\emph{Step 2: two sizes agree.} Let $\pi,\rho$ be permutations of finite
sets containing an interval $J$, with all odd cycles of both inside $J$ and
$\pi^{-1}(v)=\rho^{-1}(v)$ for $v\in J$. Then their odd cycles coincide,
with their cyclic order: every edge $u\to v$ of an odd cycle of $\pi$ has
$v\in J$, so $u=\rho^{-1}(v)$ and the edge belongs to $\rho$; and
conversely. Now let $M_0\ge m$ have the same parity class, so that
$I^a_m\subseteq I^a_{M_0}$, and put $n=2m+1-2a$. We claim
\begin{equation}\label{eq:two-sizes}
\Pr(\mathcal C^a_m\ne\mathcal C^a_{M_0})\le\min\bigl(1,\tilde A_1w^2e^{-\tilde b_1n/w^2}\bigr).
\end{equation}
Let $n\ge R_0w$ with $R_0=16(C_4+1)$, $s=\lfloor m/2\rfloor$ and $h=m-s$, so
that $s,h\ge n/8$, $h\ge C_4w$ and $h<n/2$. Removing $h$ ranks at each end of
$I^a_m$ leaves $J^a_s$. After translating $I^a_{M_0}$ to an interval
$[N]$, Lemma~\ref{lem:local} with $I=I^a_m$ gives, outside probability
$Cwe^{-ch/w}+Ce^{-ch}$,
$\sigma_{I^a_m}^{-1}(v)=\sigma_{I^a_{M_0}}^{-1}(v)$ for $v\in J^a_s$; both
permutations are composed with the same reflection $r_a$, so
$(\tau^a_m)^{-1}=(\tau^a_{M_0})^{-1}$ on $J^a_s$. By Step 1 for both
sizes, outside a further probability $2\tilde A_0w^2e^{-\tilde b_0s/w^2}$ both odd-cycle
collections lie in $J^a_s$, and the deterministic remark identifies them.
Since $s,h\ge n/8$, this gives~\eqref{eq:two-sizes} for $n\ge R_0w$ with
$\tilde b_1=\min(\tilde b_0,c)/8$, and enlarging $\tilde A_1$ covers $n<R_0w$, where
$n/w^2<R_0$.

\emph{Step 3: the limit and all later sizes.} By
Theorem~\ref{thm:parity}(a), for fixed $d$ the collection
$\mathcal C^a_{M_0}$ equals $\mathcal C^a_\infty$ for all large $M_0$,
almost surely, so by bounded convergence~\eqref{eq:two-sizes} holds with
$\mathcal C^a_\infty$ in place of $\mathcal C^a_{M_0}$, with the same
constants. Summing over the sizes $n,n+2,n+4,\dots$ of the same parity,
\[
\Pr\bigl(\exists\,t\ge m:\mathcal C^a_t\ne\mathcal C^a_\infty\bigr)
\le\min\Bigl(1,\frac{\tilde A_1w^2e^{-\tilde b_1n/w^2}}{1-e^{-2\tilde b_1/w^2}}\Bigr)
\le\min\bigl(1,\tilde A_2w^4e^{-\tilde b_1n/w^2}\bigr).
\]

\emph{Step 4: the prefactor.} For $A\ge1$, $b>0$, $p\ge0$, $D=\log A+p$,
$w\ge1$ and $x\ge0$,
$\min(1,Aw^pe^{-bx})\le e^D\exp(-bx/(2\log(ew)))$: if $x\le2D\log(ew)/b$
the right side is at least one, and otherwise $\log A+p\log w\le
D\log(ew)<bx/2$, so $Aw^pe^{-bx}\le e^{-bx/2}$. With $A=\tilde A_2$, $p=4$,
$b=\tilde b_1$ and $x=nd^2$ this is the first bound of part (e), with $C=e^4\tilde A_2$
and $c=\tilde b_1/2$; the second follows from $\log(e/d)\le1/d$. The distances in
total variation are at most these coupling probabilities. \qed

\subsection{A conjecture for the lower bound}
Theorem~\ref{thm:largest} places $L_1$ between order $d^{-2}$ and order
$d^{-2}\log(nd^2)$ when $d_n\to0$, and Proposition~\ref{prop:reduction}
reduces a lower bound of the larger order to Hypothesis~\ref{hyp:local}. Simulations of the fast-first permutation, to be reported in the companion
paper~\cite{Window}, suggest the upper order: at $d=0.1$ and $d=0.05$, with
$nd^2$ from $4$ to $4096$ ($n$ up to $1.6\cdot10^6$, $24$ to $600$
permutations per point), the ratio $\E[L_1]\,d^2/\log(nd^2)$ falls from about $0.9$ to $0.62$--$0.65$ and changes little over the last three sizes.

\begin{conjecture}[Largest-cycle lower bound]\label{conj:largest}
There is an absolute $a>0$ such that, whenever $0<d_n\le1$ and
$nd_n^2\to\infty$, $\Pr\bigl(L_1\ge ad_n^{-2}\log(nd_n^2)\bigr)\to1$; together
with Theorem~\ref{thm:largest}(a), $L_1\asymp d^{-2}\log(nd^2)$ with high
probability, uniformly in $0<d\le1$. The case of interest is $d_n\to0$: for
$d$ bounded below, Lemma~\ref{lem:lb-bounded} already gives a largest cycle of
order $\log n$, with constants depending on the lower bound for $d$, so there
the content of the conjecture is uniformity in $d$.
\end{conjecture}

The conjecture concerns only the order of $L_1$; it assumes no particular
limit law for the cycle through a uniform label on the scale $d^{-2}$.

\section{Open problems}\label{sec:open}

The most immediate problem is the critical window. Corollary~\ref{cor:window}
and Theorem~\ref{thm:window} show that macroscopic cycles persist when
$\beta\sim\varkappa\sqrt n$ and that the limit, if any, is not $\PD$ for any $\varkappa>0$;
with Theorems~\ref{thm:pd} and~\ref{thm:micro} and
Proposition~\ref{prop:frozen} this determines, for every sequence
$\beta_n>0$, whether Long's $\PD$ limit persists
(Corollary~\ref{cor:pd-regime}), which answers part of his Question~9.5. Neither the existence nor the identity of the
limit in the window is known. Every subsequential limit has total mass one
for both Luce arrangements (Theorem~\ref{thm:nodust}). The companion
paper~\cite{Window} reduces the fast-first second moment to a single
averaging hypothesis, which would give an explicit value, and its numerics
suggest a
universal family $\Lambda_\tau$ in the variance parameter
$\tau=n/s_{\rm eff}^2$, shared by Luce and Mallows permutations in both
orientations, where $s^2$ is the displacement variance and $s_{\rm eff}^2$
is $s^2$ for the non-reversed models and $4s^2$ for the reversed
ones. A natural
candidate description is the cycle structure of a diffusive spatial
permutation on an interval with reflecting ends, in the spirit of the
one-dimensional spatial random permutations studied by Fyodorov and
Muirhead~\cite{FM} and by Drogin and Hern\'andez~\cite{DH}, whose cycles are
expected to localise on the scale $W^2$ of the squared typical displacement,
as cycles here live on the scale $d^{-2}$.

Two routes into the window suggest themselves. Lemma~\ref{lem:multiswitch}
extends the exact switch to $r$ marked open paths whose heads are all
eligible for every remaining rank of one part: the partition of the $r$
marks induced by the cycles is then that of a uniform permutation of $r$
points. This fixes the partition once the active paths are given; it does
not give the probability of reaching such a configuration. With control of the closures and mergers before
such a switch, this would give access to the window law through sampled
partitions, in the manner of Kingman's paintbox. Second, with the
exponential noise frozen, $\sigma_\beta$ is obtained by sorting the affine
functions $\log E_i-\beta a(i)$, and each pair of labels swaps at most once
as $\beta$ grows. So $\beta\mapsto\sigma_\beta$ is a reduced gallery in the
braid arrangement, and each swap multiplies $\sigma_\beta$ by a transposition,
which splits one cycle or merges two; a merge of parts of masses $a$ and $b$
raises $\sum_j(L_j/n)^2$ by exactly $2ab$, and a split into parts of masses
$a$ and $b$ lowers it by $2ab$. Figure~\ref{fig:gallery} shows one such
path for $n=6$. The split--merge process along this path, rather than its
marginal laws, has not been studied here.

Above the threshold and for $0<d\le1$, the largest cycle has length of order
$d^{-2}\log(nd^2)$ when $d$ is bounded below, and at most of this order in
general (Theorem~\ref{thm:largest}). The lower bound as $d\to0$ is open
(Conjecture~\ref{conj:largest}). Section~\ref{sec:tails} reduces it to a
local estimate, Hypothesis~\ref{hyp:local}: a box of order $xd^{-2}$
consecutive labels should contain, with probability at least $e^{-Cx}$, a
cycle with order $xd^{-2}$ vertices. The survival estimates of
Section~\ref{sec:diagonal} control how far a cycle travels, not how many
vertices it collects, and this is the missing step. For the parity limits
of Theorem~\ref{thm:parity}, part (d) gives a rate $5e^{-c_dn}$ at each
fixed $d$, and part (e) gives the uniform rate
$C\exp[-cnd^2/\log(e/d)]$, so a scale exponential in $1/d$ is not needed.
Whether the uniform bound $Ce^{-cnd^2}$ holds without the logarithm is
open. The odd-mass tail bounds the means of both coordinates of
$\mu_{\rm odd}(d)$ and $\mu_{\rm even}(d)$ by $O(d^{-2})$; their true
order as $d\to0$, and whether they diverge, are open.

More broadly, the five regimes $n^{-1/2}$, $1$, $\sqrt n$, $n$ and $n\log n$ suggest asking
which further statistics change at each scale and whether their limits have
explicit profiles. For the longest increasing subsequence and geometric rates
$\alpha^{n-i+1}$, which is the fast-first path at $\beta=n\log\alpha$, Borga and
Dubach prove linear growth~\cite[Theorem~1.6]{BorgaDubach}, and Long proves
that the speed is deterministic, with bounds and concentration~\cite[Theorem~11.10]{LongLIS}. Departure from uniformity and local freezing need not
occur at the same scale.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software, atlases, and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other, with
machine-checked Lean~4/Mathlib components where noted. The author designed and directed the research
program --- the choice of problems, the harness and adversarial-audit architecture, and the cross-domain
references that shaped it. \par Every numbered result of this paper is stated in Lean~4, in the folder \texttt{luce/} of the library \texttt{positive-geometry-lean}, version 0.6.3 (Zenodo, \url{https://doi.org/10.5281/zenodo.25242583}). The Lean source contains proof terms for eighteen full numbered statements,
eight outright and ten from stated premises. It also derives Proposition~\ref{prop:odd}(b)
from Lemma~\ref{lem:comparison}. The derivation of Lemma~\ref{lem:twopaths} assumes
the Lean statements of Lemmas~\ref{lem:deadlines} and~\ref{lem:supply}. The latter
packages the clock estimates together with singleton supply. Both premises remain
unproved in this library. The main theorems are not fully machine-checked.
The formal statement of Theorem~\ref{thm:nodust} permits its prefactor and onset
to depend on the slope sequence and arrangement; it does not encode a prefactor
uniform over sequences with the same $\varkappa$. Each paper
has a \emph{reading edition}; for this paper it sets every numbered statement beside its Lean statement
and, where supplied, its written proof. The author checks the paper's main statements, and the definitions they use, against the
edition, and the paper's page says where that check stands. The two systems' readings of the arguments, including those for the parity
limits and their exponential rate (Section~\ref{ss:parity}), the range $d\ge1$ (Section~\ref{ss:frozen}), the exact freezing profile (Proposition~\ref{prop:frozen}(d)), the uniform parity rate
(Theorem~\ref{thm:parity}(e), Section~\ref{ss:parity-uniform}), the absence of
dust in the critical window (Theorem~\ref{thm:nodust}), were made separately, but they
are not independent in the statistical sense, and their agreement is not a substitute for verification
by human readers. External review is pending, and reviews received will be noted with the paper's public
reading edition. \par The decision to circulate this document, and the
judgment that the process behind it makes the results worth a referee's time, are the author's; the
mathematics itself awaits external verification, which is exactly what this document requests.
Accordingly, the headline results are offered as \emph{proof candidates pending external review}, and no
claim in this document should be treated as established until that review has occurred. This
external-review preprint is prepared for public circulation; it is not yet an arXiv version.

\end{document}